\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.25in,textheight=9.08in,
  hcentering,top=1in,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={A uniform gap above half entropy and the spectral window transition on hyperbolic surfaces},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Semiclassical measures and the entropy of geodesic flow}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{appthm}{Theorem}[section]
\newtheorem{applemma}{Lemma}[subsection]
\newcommand{\ind}{\mathbf{1}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\paper}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\sect}[1]{Section~\ref{sec:#1}}
\title{\vspace{-1.7em}\Large\bfseries A uniform gap above half entropy and the spectral\\[3pt]
window transition on hyperbolic surfaces}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2026-12-29; revised 2027-01-02}

\begin{document}
\maketitle

\begin{abstract}
On every closed surface of curvature \(-1\), semiclassical limits of
normalized Laplace eigenfunctions and quasimodes with energy residual
\(o(h/|\log h|)\) have time-one entropy at least \(1/2+1/800{,}000\).
This excludes the equal mixture of Liouville measure and a periodic
orbit measure, which has full support and exactly half entropy.
Zero-entropy components have total weight at most \(1/2-1/800{,}000\).
For flow-ergodic limits the entropy bound improves to \(6/11\).
The proof compares two boundary representations of one state by
straightening sums of reciprocals.

Let \(R=1/h\). In the band \([R,R+1]\) we average observations of one
unit vector propagated for time \((s+t)\log R\), with independent
uniform \(s\in[0,S]\), \(t\in[-1,1]\). For fixed \(S>0\) the infimum
of entropy over the limiting measures equals \(1/2\) for \(S\le1\), exceeds
\(1/2\) for \(S>1\), and has excess of order \((S-1)^2\) as \(S\downarrow1\).
In hard windows of radius \(b/\log R\) with fixed \(b\ge0\) and
varying centers \(R\), the excess at \(S=1\) is comparable to \((1+b)^{-2}\).

Without averaging, the entropy infimum stays positive for each fixed
\(b\) and decays exponentially as \(b\to\infty\). All such limits have
full support on connected surfaces, and flow-ergodic limits persist
in windows of radius \(o(1/\log R)\) after recentering.
For \(b=b(R)\to\infty\), arbitrary prescribed centers allow complete
concentration on any prescribed oriented simple closed geodesic.
\end{abstract}

\clearpage
\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

If a quantum limit gave half its mass to a single closed orbit, the
half-entropy bound would force the remaining mass, once normalized,
to have maximal entropy. We prove a uniform gap that rules out this
possibility. How much of the gap survives a spread of frequencies?

On a surface of curvature \(-1\), a unit-speed geodesic expands unstable
displacements by a factor \(R\) in time \(\log R\). A frequency spread
of order \(1/\log R\) produces a phase difference of order one in just
this time. At this scale one must distinguish the entropy of the limit
of a state from that of its observations averaged in time.

Let \(M\) be a closed hyperbolic surface of curvature \(-1\).
Write \(X_0=S^*M\), let \(g^t\) denote its unit-speed geodesic flow, and set
\[
 P=\sqrt{-\Delta_g},\qquad U(t)=e^{-itP},\qquad h=R^{-1},\qquad L=\log R .
\]
We use the Kolmogorov--Sinai entropy of the time-one map, with natural
logarithms. The surface is fixed as \(R\to\infty\). The entropy bounds
are independent of \(M\), though frequency thresholds need not be.

A semiclassical limit of unit vectors \(v_R\in L^2(M;\mathbb C)\) is a
measure \(\mu\) obtained along some sequence of real \(R\to\infty\) by
\[
 \langle v_R,\operatorname{Op}_h(F)v_R\rangle\longrightarrow
 \int_{T^*M} F\,d\mu,\qquad F\in C_c^\infty(T^*M),
\]
in a fixed standard quantization. We write \(\mu(F)=\int F\,d\mu\).
For eigenfunctions we always take \(R\) to be the eigenfrequency,
so \(Pv_R=Rv_R\) and \(hP v_R=v_R\). In the entropy estimates
for spectral windows, \(R\) denotes the center frequency.
For \(v_R\) supported in a frequency interval of radius \(o(1)\) about
\(R\), spectral localization and compactness give probability limits
supported on \(X_0\). For each fixed \(t\), the spectral theorem gives
\(\|U(t)v_R-e^{-itR}v_R\|=o(1)\), so fixed-time Egorov gives invariance.
We impose no arithmetic, reality, orientability or multiplicity condition.

\subsection{Entropy and its distribution among components}

Write \(H(\nu)=h_\nu(g^1)=h_{\rm KS}(\nu,g^1)\). For an invariant
probability \(\mu\) use its ergodic decomposition
\(\mu=\int\eta\,d\lambda(\eta)\) for the \emph{flow}, not just the
time-one map. Put \(z(\mu)=\lambda\{\eta:H(\eta)=0\}\).

\begin{theorem}[Entropy of narrow quasimodes]\label{thm:entropy}
Let \(\|u_h\|_2=1\), \(h\downarrow0\), and suppose
\[
 \|(-h^2\Delta_g-1)u_h\|_2=o(h/|\log h|).
\]
Every semiclassical limit \(\mu\) is an invariant probability and satisfies
\begin{equation*}\tag{E1}\label{eq:E1}
 H(\mu)\ge\frac12+\frac{1}{800{,}000}.
\end{equation*}
For every \(1/2\le a\le2/3\),
\begin{equation*}\tag{E2}\label{eq:E2}
 H(\mu)+\int (H(\eta)-a)_+\,d\lambda(\eta)\ge\frac{6-4a}{7}.
\end{equation*}
In particular, if \(\mu\) is ergodic then \(H(\mu)\ge6/11\). In general
the essential supremum of the component entropies is at least \(6/11\),
and the total mass on all directed periodic orbits satisfies
\[
 \mu\bigl(\textstyle\bigcup_{\gamma}\gamma\bigr)\le z(\mu)
 \le \frac12-\frac{1}{800{,}000}.
\]
All conclusions hold also under the frequency hypothesis
\(\|(P-R)u_h\|_2=o(1/L)\), in particular for eigenfunctions and hard
windows of radius \(o(1/L)\).
\end{theorem}

The two inequalities play different roles. At \(a=6/11\), \eqref{eq:E2}
says that a mean below \(6/11\) requires positive weight \emph{above}
\(6/11\). It need not give this lower bound for each component. Indeed,
the equal mixture in the abstract has ample weight above the threshold;
it is the unconditional gain in \eqref{eq:E1} that excludes it.
Relative to the benchmark \(2^{-238}\) in the moving-center estimate
below, the improvement is a factor of \(2^{238}/800{,}000\), about \(5.52\cdot10^{65}\).

The proof compares the costs of describing the past and future of the
same geodesic. The only incidence theorem we use is the normalized
planar estimate of Ren and Wang~\cite[Theorem~4.1]{RW}; we derive the
sparse bounds needed here. No unrefereed result from 2025 or 2026
enters the proof. A different comparison in
Appendix~\ref{sec:transfer-app} shows that on a connected surface the
Liouville weight is at least \(z(\mu)\) at this width. Equality of the
two weights is consistent with that comparison alone. The appendix
also shows why the comparison can fail at nonzero logarithmic width.

\subsection{The operator and moving centers}

An eigenfunction gives the same reading at every time. A superposition
can instead follow one closed orbit for nearly a logarithmic time.
To detect the difference we move the center of the observation interval
while keeping the vector fixed. Let \(\Pi\) be the spectral projection of \(P\) onto any
subinterval of \([R-1,R+1]\), including the entire interval or
\([R,R+1]\). We call \([R,R+1]\) the unit band. We omit empty bands.
The identity in a compressed operator
will always mean the identity on its indicated space.

A \emph{code} consists of a finite smooth partition of unity
\(p_i\ge0\) on \(X_0\), an integer \(k\ge1\), and a strictly positive
probability law \(\pi\) on the words \(w\) of length \(k\) in the
partition alphabet. For the Sasaki metric require the support diameters
to be less than
\(\operatorname{inj}(X_0)/(4(1+\max_{\pm}\operatorname{Lip}(g^{\pm1})))\).
The expected cost per symbol at \(z\) is
\begin{equation}\label{eq:code}
 a(z)=\frac1k\sum_w \log(1/\pi_w)\prod_{j=0}^{k-1}p_{w_j}(g^jz).
\end{equation}
The diameter restriction lets us follow a name in a single lift.
A code may be chosen after the limiting measure is known and is then
held fixed as the frequency grows.

Let \(0\le\psi\le1\) be smooth, supported in \((1/2,2)\) and equal
to one near \(1\). For \(F\in C^\infty(X_0;\R)\), let \(A_h(F)\) be a
self-adjoint semiclassical quantization of the symbol
\(\psi(|\xi|)^2F(z,\xi/|\xi|)\). On the band define
\begin{equation}\label{eq:average}
 D_R(F)=\Pi\left[\int_{-1}^{1}U(tL)^* A_h(F)U(tL)\,dt-I\right]\Pi .
\end{equation}
The inner integral has mass two. Only the average over centers
below is normalized by its interval length.
We will also use \(H_R(a)\), defined by the two boundary measurements
in \eqref{eq:matrix}. It differs from \(D_R(a)\) by \(o(1)\) in band
norm. Its normalization matters when we exponentiate the operator.

For \(S>0\) denote by \(\Phi_M(S)\) the infimum over fixed codes of
the left side of \eqref{eq:moving} on the unit band with \(K_R=D_R(a)\).
For the moving-center and positive-width estimates we use a separate
universal constant \(G>0\), specified below. For spans just above one write
\begin{equation}\label{eq:constants}
 S=1+q,\qquad G(q)=\frac{2Gq^2}{1+q}\qquad(0<q\le1).
\end{equation}

\begin{theorem}[Moving centers]\label{thm:centers}
Along any sequence of nonempty bands as above, for every fixed code,
every fixed \(q\) as in \eqref{eq:constants}, and
\(K_R=D_R(a)\) or \(H_R(a)\), one has
\begin{equation}\label{eq:moving}
 \liminf_{R\to\infty}\lambda_{\min}\left(
 \frac1S\int_0^S U(sL)^*K_R U(sL)\,ds\right)\ge 2G(q).
\end{equation}
The center interval may be translated by any amount depending on \(R\).
For every fixed \(S>2\) a positive bound follows by subdivision.
On the unit band either choice of \(K_R\) gives the same infimum.
It satisfies
\[
 \Phi_M(S)=0\quad(0<S\le1),\qquad
 \frac{4Gq^2}{1+q}\le\Phi_M(1+q)\le\frac{q^2}{4(1+q)}
       \quad(0<q\le1).
\]
\end{theorem}

To express this minimum in terms of entropy, let \(s\in[0,S]\), \(t\in[-1,1]\)
be independent and uniform. Let
\(\mathcal A_M(S)\) consist of all weak limits of the observations
\[
 F\longmapsto
 \mathbb E_{s,t}\langle U((s+t)L)v_R,A_h(F)U((s+t)L)v_R\rangle
\]
over sequences of unit vectors in the unit band. These are
flow-invariant probabilities, although the original vectors need
have no invariant limit. In \sect{cost} we prove
\begin{equation*}\tag{4a}\label{eq:variational}
 \Phi_M(S)=2\inf_{\nu\in\mathcal A_M(S)}h_\nu(g^1)-1 .
\end{equation*}
The same identity holds for any prescribed sequence of nonempty
bands and spans, taking all subsequential limits along that sequence.
At \(S=0\) take \(s=0\).
Thus the change at \(S=1\) concerns time averages. No such averaging
enters the entropy bound for quasimodes or the window bounds below.

Translation conjugates the average by a unitary on the band. For
\(S>2\), subdivision into \(\lceil S/2\rceil\) equal intervals gives
lengths in \((1,2]\). In particular the choice \(S=2\) gives
\[
 \liminf_{R\to\infty}\lambda_{\min}\left(
 \frac1{2L}\int_L^{3L} U(t)^*H_R(a)U(t)\,dt\right)\ge 2G .
\]
Taking the minimum \emph{after} integration is essential. Over short
spans a whole subspace can have small cost at every center, as
\eqref{eq:short} will show. The code may depend on the tolerance and
the frequency threshold on the code.

Write \(T_R(S)\) for the average in~\eqref{eq:moving}.
On the unit band the same criterion works for varying positive spans \(S_R\). Indeed
\[
 \|T_R(S_R)-T_R(S)\|\le
 2\|K_R\|\,\frac{|S_R-S|}{\max(S_R,S)},\qquad \|K_R\|=O_a(1).
\]
When \(S_R\ge2\), take \(\lfloor S_R/2\rfloor\) full pieces
of length two. They cover at least half the interval. Each contributes
a normalized lower bound \(2G-o(1)\) by translation, and the
remainder has lower bound \(-o(1)\) by~\eqref{eq:trace} and the norm
comparison with \(H_R\). For spans below two with \(\liminf S_R>1\),
pass to a converging subsequence and use the norm comparison in \(S\).
The lower bound \(2G(q)\) stays positive uniformly on compact
subintervals of \(0<q\le1\). This gives a positive lower bound independent of
the code. If \(\liminf S_R\le1\), take a subsequence approaching that
lower limit. The uniform estimate \eqref{eq:short} works on every
shorter span, even one tending to zero, and the norm comparison
handles approach to one from above. Single-center nonnegativity in
the limit follows from \eqref{eq:trace}. Thus even a physical span of \(L+1\)
gives infimum zero on the unit band. On a single eigenspace, by
contrast, conjugation has no effect, and
\eqref{eq:subband} with \(b=0\) gives a lower bound \(2G\) in the
limit inferior for every span.

\subsection{Hard spectral windows}

For comparison, the moving-center argument alone gives, for every
eigenfunction limit,
\begin{equation}\label{eq:entropy}
 h_\mu(g^1)\ge \tfrac12+G.
\end{equation}
The same estimate holds for unit vectors with
\(\|(P-R)v_R\|=o(1/L)\), in particular for hard spectral windows of
radius \(o(1/L)\) about \(R\). For hard windows of radius \(b/L\) with
\(0\le b\le\sqrt G\), the lower bound is at least \(1/2+G/2\).

The constants in this argument are explicit. We may take
\[
 c=2^{-10},\quad \ell_1=c/16,\qquad
 G=\frac{(1-80c)\ell_1 c^{22}}4
   =\frac{59}{16}\,2^{-238}.
\]
Thus \(G>G_0:=2^{-238}\). In particular \(G(q)\ge G_0 q^{24}\),
which dominates the comparison bound
\(q c_q^{22}/(128\lceil2/c_q\rceil)\) with a decreasing slope
parameter \(c_q=q/1024\).
The frequency threshold can depend on the surface, the span and the code.
The stronger gain in \eqref{eq:E1} is not substituted for \(G\) at
positive scaled width.

For \(b\ge0\) let \(\mathcal H_M(b)\) denote the infimum of
\(h_\mu(g^1)\) over all limits of unit vectors satisfying
\[
 \ind_{[R-b/L,R+b/L]}(P)v_R=v_R .
\]
The centers \(R\) may vary along the sequence. In particular \(b=0\)
allows every eigenfunction sequence. The family is nested in \(b\).

\begin{theorem}[Hard spectral windows]\label{thm:windows}
For every finite \(b\ge0\),
\[
 \mathcal H_M(b)\ge
 \max\left\{\tfrac12+G-\tfrac12 b^2,\ \tfrac12-2 b^2/\pi^2,\
               \tfrac14 e^{-8\pi b/5}\right\}.
\]
For \(b\ge2\) one has \(\mathcal H_M(b)\le6\pi e\sqrt{b-1}\,e^{-b}\).
If \(b(R)\to\infty\), then at any prescribed sequence of centers
\(R\to\infty\) there are unit vectors of spectral radius at most
\(b(R)/\log R\) whose limit is the invariant probability on any
prescribed oriented simple closed geodesic. The vectors can be chosen
with actual radii tending to zero.
\end{theorem}

For comparison, these estimates imply the simpler bounds
\[
 \mathcal H_M(b)\ge\max\{1/2+2^{-238}-2b^2/3,\;2^{-135(1+b)}\},
 \qquad
 \mathcal H_M(b)\le3\cdot4^{-\lfloor b/10\rfloor}\quad(b\ge10),
\]
where the lower bound holds for all \(b\ge0\). Indeed \(8\pi/5<135\log2\),
and \(6\pi e\sqrt{b-1}\,e^{-b}4^{b/10}\) is decreasing for \(b\ge10\)
and is less than three at ten. For the upper bound at fixed width
the centers are selected together with the states.
The exponential bounds leave a range of possible rates between \(1\)
and \(8\pi/5\). The next result describes a restriction on the measures
themselves. We use ergodicity for the full flow throughout.

\begin{theorem}[Limits in a fixed hard window]\label{thm:structure}
Let \(b\ge0\) be finite and let \(\mu\) be a limit as in
Theorem~\ref{thm:windows}.
\begin{enumerate}
\item For every \(0\le u<1/2+G\), the flow-ergodic components
\(\nu\) with \(h_\nu(g^1)>u\) have total weight at least
\(c_u e^{-C_u b}\), with positive constants independent of the surface.
\item If \(\mu\) is ergodic, it is a limit in hard windows of radius
\(o(1/\log R)\), allowing a change of centers. In particular
\(h_\mu(g^1)\ge6/11\).
\item If \(M\) is connected, every nonempty open \(O\subset X_0\)
satisfies \(\mu(O)\ge c_O e^{-C_O b}\) for positive constants
depending only on \(M,O\).
\end{enumerate}
\end{theorem}

The last assertion uses the observability theorem of Dyatlov and Jin.
On a disconnected surface it applies after restriction and
normalization on any component of positive mass. For \(b>0\),
the ergodic limits thus form the same class for every fixed \(b\).
This assertion does not identify the class with eigenfunction limits.
The small entropies of Theorem~\ref{thm:windows} at large fixed
\(b\) necessarily come from mixtures.

How does restricting the bandwidth change the transition in
Theorem~\ref{thm:centers}? Define \(\Phi_{M,b}(S)\) just as
\(\Phi_M(S)\), replacing the unit band by \([R-b/L,R+b/L]\)
and omitting empty bands. At \(S=0\) use the single center zero.

\begin{theorem}[Span and bandwidth]\label{thm:joint}
There are absolute constants \(0<A<1<B\) such that for all fixed
\(0\le S\le2\) and \(0\le b<\infty\), with \(x=(S-1)_+\) and
\(y=(1-S)_+\),
\[
 A\left(x^2+\frac{e^{-Bby}}{(1+b)^2}\right)
 \le \Phi_{M,b}(S)\le
 B\left(x^2+\frac{e^{-Aby}}{(1+b)^2}\right).
\]
For each fixed code the same lower bound holds for the limit
inferior along any sequence of nonempty subbands of radius at
most \(b/L\) in \([R-1,R+1]\).
\end{theorem}

Thus even a single center gives a positive bound at fixed scaled
width. At span one the dependence is quadratic in the reciprocal
bandwidth. The upper estimate concerns an infimum with freely
varying frequency centers. We also give an exact zero criterion
for prescribed bands and spans in \sect{joint}.

\subsection{Relation to earlier work}

Anantharaman \cite{An} proved positivity of the entropy of eigenfunction
limits for Anosov geodesic flows. Anantharaman and Nonnenmacher
\cite[Theorem~1.2 and Remark~1.3]{AN} obtained half the maximal entropy
in constant negative curvature, including the regime of residuals
\(o(h/|\log h|)\) for \(-h^2\Delta_g-1\). Dyatlov and Jin \cite{DJ}
proved full support on compact hyperbolic surfaces using the fractal
uncertainty principle of Bourgain and Dyatlov \cite{BD}. To see why a
further estimate is needed, let \(m\) be Liouville probability and
\(\gamma\) a periodic orbit probability. Then
\[
 \nu=\tfrac12(m+\gamma),\qquad
 \operatorname{supp}\nu=X_0,\qquad h_\nu(g^1)=\tfrac12 .
\]
Here we used affinity of entropy and \(h_m(g^1)=1\).
This special case of the mixtures discussed in \cite{DJ} satisfies
both constraints. Theorem~\ref{thm:entropy} rules it out as an
eigenfunction limit. In the terminology of Dyatlov
\cite[Conjecture~4.3 in the preprint]{Dy}, this gives the strict
entropy inequality in dimension two.

Cohen's December 2026 oral announcement of joint work with Dyatlov \cite{talk} states
the qualitative conclusion \(h_\mu(g^1)\ge 1/2+c\) for eigenfunction
limits on compact hyperbolic surfaces, with a universal \(c>0\).
The published abstract specifies neither a value of \(c\) nor a threshold
for moving centers on a frequency band. To our knowledge, no written
proof of the announced entropy result [CD, in preparation] was publicly
posted as of December 29, 2026, or as of this revision on January 2, 2027.
This announcement is distinct from their October preprint on the
nonlinear uncertainty principle \cite{CD}, which concerns oscillatory operators.
Its reduction to an additive energy estimate
\cite[Section~3.2, Proposition~3.2]{CD} motivates our fourth-moment
comparison in \sect{strict}. We prove the estimate needed here
directly, keeping the output interval fixed while sampling the two
inputs.

For the proof of \eqref{eq:E1}--\eqref{eq:E2} we also draw on the
branching viewpoint of Cohen, Li and Tao~\cite{CLT} and on the segment
and patch decompositions of O'Regan, Wu and Yi~\cite{OWY}. These are
methodological credits, not theorem inputs. We derive the needed line
estimate with absolute counting bounds from the relative estimate
of Ren and Wang~\cite{RW}; we do not assume a two-ends inequality
or an incidence theorem for general transversal families.

In our earlier work
\cite[Theorem~1]{finite} we obtained a non-effective
\(\epsilon_M>0\) for exact eigenfunctions on each fixed finite-area
hyperbolic surface, assuming a probability limit. Our Anosov surface
result \cite[display~(1)]{anosov} gives a metric-dependent gain,
including energy residuals \(o(h/L)\). The
dimension-dependent uniform bound of \cite[Theorem~1]{higher}
starts in dimension \(d=3\). From \cite{finite} we retain the word
description of orbit segments and the comparison of two input
intervals with a common output interval. Here a quantitative
one-dimensional projection estimate and the sampling identity
\eqref{eq:sampling} give a numerical gain in dimension two for a
single vector throughout the center average, before any use of
narrow spectral support.

Brooks \cite{Bro} and Eswarathasan and Nonnenmacher \cite{EN}
constructed logarithmic quasimodes with positive mass on a closed
orbit. Eswarathasan \cite[Theorem~1.2.3 in the preprint]{Esw} gave an
entropy lower bound for small logarithmic windows about energy
\(1/2\) for \(-h^2\Delta_g/2\), with a loss linear to leading order
in the width. The two exponential orders in Theorem~\ref{thm:windows}
can already be deduced from \cite{residual,negative}.
In particular \cite[Theorem~B]{negative} gives positive weight
above every fixed threshold below \(1/2\) on our surfaces.
Theorem~\ref{thm:structure} crosses \(1/2\) and transfers the
ergodic limit itself to shrinking scaled widths. We detail the
earlier deductions to distinguish residuals from hard support.

To compare the energy and frequency conventions, write
\(B_b=\ind_{[R-b/L,R+b/L]}(P)\) and
\(D=(L/h)(-h^2\Delta_g-1)=L(P-R)(1+hP)\).
The frequency endpoints correspond to energies
\(1\pm 2bh/L+b^2h^2/L^2\). For fixed \(b\) the range of \(B_b\)
therefore lies in \(|D|\le 2b+1\) for large \(R\).
In curvature \(-1\) and dimension two,
\cite[Theorem~B and the estimate following (8)]{negative} with
\(\kappa=7/8\) gives weight at least \(\delta_{7/8}(2b+1)\)
to ergodic components of entropy greater than \(1/16\), where
\(\log(1/\delta_{7/8}(2b+1))=O(1+b)\). Affinity gives the lower
bound \(\delta_{7/8}(2b+1)/16\) for \(\mathcal H_M(b)\).

For the opposite bound the issue is how much mass survives spectral
projection. Suppose normalized \(u_h\) converge to the probability on an
oriented simple closed geodesic \(\gamma\). Off the window,
\(|D|\ge 2b-hb^2/L\) for large \(R\), by monotonicity of the energy
in the nonnegative frequency. Thus every fixed energy window
\(|D|\le C\) with \(C<2b\) eventually lies in the frequency window.
For \(b>0\) and integers \(k\ge1\) with \(u_h\in\operatorname{Dom}D^k\),
\[
 1-\|B_bu_h\|^2\le
 \frac{\|D^ku_h\|^2}{(2b-hb^2/L)^{2k}} .
\]
Along a subsequence let \(\|B_bu_h\|^2\to p\). If \(p>0\),
we may suppose further that \(v_h=B_bu_h/\|B_bu_h\|\) has limit \(\nu\).
Let \(A_h\) be a positive contraction quantizing a smooth cutoff equal
to one near \(\gamma\) and supported in a tube around it.
Since \(\|(I-A_h)u_h\|=o(1)\), Cauchy--Schwarz gives
\[
 p=\lim|\langle u_h,v_h\rangle|^2
   \le\lim\langle v_h,A_hv_h\rangle .
\]
Shrinking the tube gives \(\nu(\gamma)\ge p\), so
\(h_\nu(g^1)\le1-p\) by affinity and the entropy bound one.
Thus \(\mathcal H_M(b)\le1-p\), which also holds for \(p=0\).

For \(-h^2\Delta_g\) at energy one the Hamiltonian flow has speed
two and unstable exponent two. With prescribed energy one,
\cite[Definition~1.1 and Proposition~1.5]{EN} supplies such \(u_h\) with
\(\limsup\|Du_h\|\le C_\gamma\) for any \(C_\gamma>2\pi\).
For \(b>\pi\), taking \(2\pi<C_\gamma<2b\) gives
\(1-p\le(C_\gamma/(2b))^2\). Letting \(C_\gamma\downarrow2\pi\)
yields \(\mathcal H_M(b)\le(\pi/b)^2\).
For \(b(R)\to\infty\) use \(k=1\) and replace \(b\) by
\(\min\{b(R),\sqrt L\}\). The discarded norm goes to zero and
the actual radius goes to zero, giving the full orbit limit.

The high-moment construction proving \cite[(1.4a)]{residual}
gives, for each fixed \(k\), a sequence with the same orbit limit
and \(\limsup\|D^ku_h\|\le(4\pi k)^k\).
Projecting first and then optimizing over \(k\) gives, for \(b>0\),
\[
 \mathcal H_M(b)\le
 \min\bigl\{1,\inf_{k\ge1,\ k\in\mathbb Z}(2\pi k/b)^{2k}\bigr\}.
\]
Choosing \(k\sim b/(2\pi e)\) gives exponential decay with rate
at least \(1/(\pi e)\). Our entropy bounds are independent of
these comparisons. They use relative entropy on one boundary data
space and a filter applied to the same packets that obstruct a gain
for short center intervals.

\subsection{Two uses of the boundary representations}

The past and future of a geodesic are read at opposite ends of its
lift. Each endpoint gives a distribution of costs for the same vector.
The two observations need not commute, so a comparison of these
distributions alone need not say how one history follows another.

For narrow quasimodes the residual permits shifts of order \(L\)
with vanishing error. We record the cost on successive intervals,
including its excess over a chosen entropy level. Grouping the boundary
intervals by wave mass and branching allows us to compare fourth
moments in both orders on the same two trees. An exact change of
coordinates turns graphs of sums of two simple poles into lines.
The resulting incidence estimate restricts the possible couplings of
the two histories. To compare consecutive blocks we need more: a
short-time identity on the vector itself. It relates a rise and fall
of the centered cost to the excess in the uncertainty estimate. This
is the argument of Sections~\ref{sec:profile-code}--\ref{sec:profile-mass}.

On the unit band a shift can change the state appreciably. Consider
the cost accumulated over \([-L,L]\), divided by \(L\). At a single
center the elementary uncertainty estimate forces a limiting total
of at least one. A trajectory that costs very little for nearly
\(L\) units of time can meet this constraint by paying at rate one
elsewhere. Moving the center exposes two pieces of the cost one unit
apart in scaled time. Complementary angular scales imply that the
limiting capped rate \(m\) satisfies
\[
 \int_0^q m(t)\,dt+\int_1^{1+q}m(t)\,dt\ge q .
\]
Both pieces belong to the span \([0,1+q]\). We sample centers there
against the cost itself. The total sampling mass is at least \(q\),
while the initial growth of each path need only be tested up to
time \(q/8\). This keeps the required slope fixed as \(q\) decreases.
The gain per good start is proportional to \(q\), giving the second
factor of \(q\). Conversely a packet following an orbit for almost
one unit of time loses a triangular area at the two ends of the span.

Why should a good start cost more? The capped cost still controls
angular covering numbers. Near equality would force pairs from two
fixed sets to have small projections in many directions, given by
ratios of mixed derivatives of the logarithmic phase. The projection
estimate in \sect{projection} rules this out when both initial costs
grow at a definite rate.
The sampling identity \eqref{eq:sampling} bounds the exceptional
starts using each sign separately. This yields the excess in
\eqref{eq:gain} without a joint law for noncommuting observations.
Each propagation estimate stops at \(L\), even though the extreme
observations can be \((3+q)L\) apart.

At fixed hard width, the question is how much of the averaged gain
can still be seen at time zero. All the readings in a unit interval
can be made on one data space. A half-plane estimate bounds the
relative entropy of the resulting law under translation. For each
reading we apply the opposite translation, bringing it back to time
zero. Applied instead to the excess in the paired cost, the same
estimate controls the loss at the edges of the center interval.
The upper bounds in Sections~\ref{sec:packets} and~\ref{sec:joint}
come from filtering the very packets that obstruct a gain at short spans.

\section{Measuring the two endpoints}\label{sec:measure}

Two rays with the same endpoint at infinity approach one another
after a bounded shift of time, provided their origins stay in a
compact set. A long average absorbs the shift. We can therefore
propagate each sign separately up to a full logarithmic time and
compare the two signs by a one-dimensional oscillatory operator.
We use ordinary smooth
semiclassical calculus, functional calculus and fixed-time Egorov
as in~\cite{Zw}.

\subsection{Boundary data and transport}

We cover \(M\) by finitely many small patches lifted to the upper half-plane with real cutoffs
\(\sum_i\theta_i^2=1\). Each patch carries smooth boundary charts with
\(\sum_j\eta_{ij}^2=1\). For \(z=(u,y)\) set
\[
 \begin{gathered}
 B_b(z)=\log\frac{y}{(u-b)^2+y^2},\qquad v_\sigma(z,b)=(z,\sigma dB_b(z)),\\
 E_\sigma(z,\lambda,b)=\exp((1/2+i\sigma\lambda/h)B_b(z)),\qquad \sigma=\pm1 .
 \end{gathered}
\]
In the chart where \(b=0\) denotes infinity, replace the denominator
by \((1-bu)^2+b^2y^2\). For an isometry \(G\) in these coordinates
we have \(B_{Gb}(Gz)=B_b(z)-\log|G'(b)|\). The half-density factors
cancel the boundary Jacobian in a product of a wave and its conjugate.
The absolute Jacobian also handles reflections. Starting with
\(B_\infty=\log y\), or differentiating directly, we obtain
\[
 \begin{gathered}
 |dB_b|=1,\qquad \Delta B_b=-1,\qquad
 |d\theta_{\mathrm{angle}}|=2e^{B_b(z)}|db|,\\
 -h^2\Delta E_\sigma=(\lambda^2+h^2/4)E_\sigma .
 \end{gathered}
\]
For \(\lambda>0\) define transforms into the direct sum of \(L^2(d\lambda\,db)\) by
\begin{equation}\label{eq:transform}
 (V_\sigma w)_{ij}=\frac{\sqrt{2\lambda}}{2\pi h}\psi(\lambda)
 \eta_{ij}(b)\int \theta_i(z)\overline{E_\sigma(z,\lambda,b)}w(z)\,dz_g .
\end{equation}
For any fixed smooth real function \(F\) on \(X_0\) write
\begin{equation}\label{eq:paths}
 \begin{aligned}
 C_{\sigma,I} &=\int_I U(\sigma tL)^* A_h(F) U(\sigma tL)\,dt,\\
 p_{\sigma,h}(t,b)&=\frac1L\int_0^{tL} F(g^{\sigma r}v_\sigma(z_i,b))\,dr,\\
 p_{\sigma,h}(I,b)&=p_{\sigma,h}(b_1,b)-p_{\sigma,h}(a_1,b),
    \quad I=[a_1,b_1]\subset[0,1].
 \end{aligned}
\end{equation}
Here \(z_i\) is a fixed point of the lifted patch. We suppress the
chart indices and often \(b\). These paths act by multiplication on
the data, independently of \(\lambda\).

\begin{proposition}[Integrated observations]\label{prop:transport}
For \(0\le\psi\le1\), and uniformly on families with \(\|w\|\le C,\ \|(P-R)w\|\le C\), we have
\begin{equation}\label{eq:transport}
 \begin{aligned}
 V_\sigma^*V_\sigma&=\psi(hP)^2+O(h),\qquad \|V_\sigma\|\le1+O(h),\\
 \|\ind_{|\lambda-1|>hL}V_\sigma w\|&=O(1/L),\\
 V_\sigma C_{\sigma,I}w&=p_{\sigma,h}(I)V_\sigma w+o(1).
 \end{aligned}
\end{equation}
The first identity is an operator norm assertion globally. The last estimate is uniform over
all subintervals. It holds for ordered products of any fixed number of such integrals, all of
the same sign, with the corresponding product of readings. Also, for an ordinary fixed smooth
order-zero test \(W\) cut off radially,
\begin{equation}\label{eq:commute}
 [C_{\sigma,I},W]w=o(1).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Norm and localization.}
We first need a norm bound that involves no endpoint derivatives.
In the kernel of \(V_\sigma V_\sigma^*\), common lifts on overlaps
allow us to remove unit factors depending on the separate endpoints. The spatial
gradient of the phase difference has length comparable to
\(\Delta_0=|\lambda-\lambda'|+\operatorname{dist}(b,b')\)
in common boundary coordinates by the smooth nonsingular polar parametrization. All higher
spatial derivatives are \(O_j(\Delta_0)\). Integration by parts in the spatial variables
bounds the kernel by \(C_N h^{-2}(1+\Delta_0/h)^{-N}\). Schur's test gives a uniform bound
for each transform even with amplitudes having just uniformly bounded spatial derivatives of
sufficiently many orders.

For a kernel formed by composing the adjoint transform with the transform,
the same \(O(1)\) norm bound for an amplitude depending on both spatial variables follows
by Fourier expansion in the second position on a larger compact chart with a cutoff. The two
transforms for each Fourier term have summable norm products.

In \(V_\sigma^* V_\sigma\) there are no stationary points off
the diagonal in a small patch. Indeed, the parameter gradient of
\(\lambda(B_b(z)-B_b(z'))\) is the averaged mixed derivative on the
segment applied to \(z-z'\). Its norm is comparable to \(|z-z'|\)
by the polar Jacobian and compactness. Near the diagonal change the parameters in
\(V_\sigma^* V_\sigma\) to the average of \(\sigma\lambda dB_b\) on the coordinate segment
between positions. At the diagonal the fiber Jacobian in orthonormal coordinates is
\(2\lambda e^{B_b}\). On sufficiently small patches the change is locally
invertible throughout, so the smooth calculus and the two square partitions
give the first assertion.

Integrating \(D_h=(h^2P^2-1)/(2h)\) by parts gives the scalar factor
\((\lambda^2+h^2/4-1)/(2h)\) and bounded transforms from cutoff derivatives. This gives the
tail bound with \(\|D_hw\|\) in place of \(\|(P-R)w\|\). Split at \(P=3R\), using
\(|D_h|\le2|P-R|\) below and the small norm above, to get~\eqref{eq:transport}. In particular
\(V_\sigma^*V_\sigma w=w+o(1)\).

\emph{Propagation before the endpoint time.}
We work up to \(\theta L\), \(\theta<1\), so that a derivative in the
endpoint will still cost less than a full inverse power of the semiclassical
parameter. Replacing \(e^{itR}U(t)\) by \(e^{-itD_h}\) on the stated
vectors costs \(O(\sqrt{h|t|}\|(P-R)w\|)\) since \(D_h=P-R+h(P-R)^2/2\). The same
replacement after \(A_h(F)\) is legitimate since \([P,A_h(F)]\) is bounded. In the small
lifted diagonal kernel use
\begin{equation}\label{eq:kernel}
 \begin{gathered}
 \frac{\chi(z,z')}{(2\pi h)^2}\int 2\lambda\psi(\lambda)^2
 E_\sigma(z,\lambda,b)\overline{E_\sigma(z',\lambda,b)}
 f_t(z,\lambda,b)\,db\,d\lambda,\\
 f_t(z,\lambda,b)=\psi_1(\lambda)F(g^{\sigma\lambda t}v_\sigma(z,b)).
 \end{gathered}
\end{equation}
Here \(\chi=1\) near the diagonal, supported in the uniqueness region, and \(\psi_1=1\) near
1 with \(\lambda\theta<\theta'<1\) on its support. At zero this differs from \(A_h(F)\) by
\(o(1)\) on our vectors and their translates, by smooth calculus and localization.

All spatial derivatives of fixed order of \(f_t\) are bounded with the
endpoint held fixed. Indeed, in coordinates sending it to infinity, the
motion is \((u,e^x)\mapsto(u,e^{x+\lambda t})\) with vertical covector of
the designated sign. The horizontal derivative contracts, whereas the height
shift has bounded derivatives. Each derivative in the boundary parameter costs at most \(C
e^{\lambda t}\) in a unit frame, also after fixed initial spatial derivatives. Indeed
differentiating the inverse isometry inserts the infinitesimal fractional linear fields
\(1,z,z^2\) in complex coordinates, whose coefficients and fixed frame derivatives at bounded
horizontal coordinate and height \(e^{x+\lambda t}\) are \(O(e^{\lambda t})\), including the
angle action. Radial derivatives give powers of \(1+t\). Thus \(j\) parameter derivatives
cost \(O_j(h^{-j\theta''})\) for \(\theta'<\theta''<1\). More precisely,
on the fixed charts and for \(0\le t\le\theta L\),
\[
 \|\partial_z^\alpha\partial_b^j\partial_\lambda^k f_t\|_\infty
 \le C_{\alpha jk}(1+t)^k e^{j\theta' L}.
\]
On the support of derivatives of
\(\chi\) the parameter gradient of the phase is bounded below by the invertible averaged
mixed Jacobian. Repeated parameter integrations give arbitrary powers of \(h\) there.

In the remaining commutator the plane-wave eigenvalues cancel. If \(Q(f_t)\)
denotes~\eqref{eq:kernel}, the cross derivative and \(\partial_t f_t=\lambda\nabla
B_b\cdot\nabla_z f_t\) give
\[
 i\sigma[D_h,Q(f_t)]=Q(\partial_t f_t)+O(h).
\]
For clarity, the spatial operator on the left acts on \(E_\sigma f_t\).
After removing the scalar eigenvalue and the factor \(E_\sigma\), it
contributes
\[
 -\left(i\sigma\lambda+\tfrac h2\right)
 \nabla B_b\cdot\nabla_z f_t-\tfrac h2\Delta_z f_t .
\]
Multiplication by \(i\sigma\) gives the transport term. The remaining
amplitudes are \(O(h)\) in the spatial seminorms used in Schur's
test. Integration by unitary conjugation costs \(O(hL)\).

\emph{Reduction to a fixed initial point.}
To recover the two transforms we restore \(\sum_i\theta_i(z)\theta_i(z')\) in the kernel,
with each product supported where \(\chi=1\). The difference vanishes on the diagonal
and hence is locally a sum of smooth multiples of \(z-z'\). The averaged mixed Jacobian
converts these increments into parameter derivatives of the phase. One integration by
parts then costs
\(O(h^{1-\theta''})\), using the same spatial bounds.

After time integration the initial position can be moved to \(z_i\) for \(O(1/L)\) in
amplitude with its necessary spatial derivatives. In vertical coordinates the horizontal
change has integrable effect, and a bounded change in log height translates the integration
endpoints by bounded amounts. On \(|\lambda-1|\le hL\) change speed to 1 by changing
integration limits, at cost \(O(hL)\). The other radii have negligible data norm
by~\eqref{eq:transport}. We get
\begin{equation}\label{eq:compression}
 C_{\sigma,I}w=V_\sigma^*p_{\sigma,h}(I)V_\sigma w+o(1).
\end{equation}
For an interval reaching past \(\theta\), the same conclusion follows by letting
\(\theta\uparrow1\) after the frequency limit: on both sides the omitted piece
has norm at most \(C_F(1-\theta)\).

\emph{Intertwining and products.}
The commutator of \(V_\sigma V_\sigma^*\) with the reading in~\eqref{eq:compression} has norm
\(O_F(1/L)\). In common coordinates changing reference points at the same endpoint costs
\(O_F(1/L)\) as above. The endpoint derivative is bounded by \(C_F \int_0^L e^t dt/L\). The
same-sign kernel therefore gains \(C_F(1+\Delta_0/h)/L\) in Schur's test. In particular,
writing \(p=p_{\sigma,h}(I)\), we get
\[
 V_\sigma C_{\sigma,I}w
 =V_\sigma V_\sigma^*p V_\sigma w+o(1)
 =p V_\sigma V_\sigma^*V_\sigma w+o(1)
 =p V_\sigma w+o(1).
\]
This proves the intertwining in~\eqref{eq:transport}.

The commutator bound holds for \(V_\sigma W V_\sigma^*\) up to \(O(h)\) as well. In fact
applying \(W^*\) to a cut off plane wave multiplies its amplitude by the principal symbol at
\(\sigma\lambda dB_b\) with a remainder \(O(h)\) in fixed spatial derivatives after factoring
the wave. This follows from ordinary smooth stationary phase in the local pseudodifferential
kernel, whose position-frequency critical point is nondegenerate, uniformly on the fixed
parameter support. Off the patch use rapid decay. The same Schur estimate applies. Inserting
\(V_\sigma^*V_\sigma\) on localized vectors gives
\[
 [C_{\sigma,I},W]w
 =V_\sigma^*[p,V_\sigma W V_\sigma^*]V_\sigma w+o(1),
\]
which proves~\eqref{eq:commute}.

The bound on \((P-R)w\) is preserved with changed constants by each fixed test and each
integral, since the respective commutators with \(P\) are bounded. For example, first
use~\eqref{eq:transport} on \(C_{\sigma,I_2}w\) and then on
\(w\) to obtain
\[
 V_\sigma C_{\sigma,I_1}C_{\sigma,I_2}w
 =p_{\sigma,h}(I_1)p_{\sigma,h}(I_2)V_\sigma w+o(1).
\]
Iteration gives the product assertion.
\end{proof}

\subsection{Comparison of the two signs}

For opposite signs the phase can be stationary along a whole geodesic.
Integration normal to it leaves a logarithmic phase in the endpoints,
while integration along it localizes the two radial parameters to one another.

\begin{lemma}[Boundary phase]\label{lem:phase}
Set \(T=V_+V_-^*\). Restrict the input and output by measurable sets of their respective
boundary variables, independently of \(\lambda\). Up to \(O(h^N)\)
for every fixed \(N\), the norm is bounded by a constant times a
finite sum of suprema of \(L^2(dy)\to L^2(dx)\) norms of operators
\begin{equation}\label{eq:phase}
 \ind_X(x)\,h^{-1/2}\int_Y e^{i\Phi(x,y)/h}f(y)\,dy,\qquad
 \Phi(x,y)=\kappa_h\log|x-y|,
\end{equation}
in separated bounded real intervals, with \(1\le\kappa_h\le4\). The sets \(X,Y\) are the transformed endpoint restrictions.
The supremum in each rectangle is over the two radial parameters,
with \(\kappa_h=\lambda+\lambda'\). We can change the sign of the phase by conjugation.
The coordinate changes and their inverses have bounded derivatives on these boxes.
\end{lemma}

\begin{proof}
In a common lift the spatial phase is \(-\lambda B_x-\lambda'B_y\).
Away from a neighborhood of opposite directions, integration by parts gives
rapid decay. The remaining endpoints are uniformly separated on the circle,
so finitely many chart rectangles suffice. We parametrize the axis from
\(y\) toward \(x\) by arclength \(l\) from the apex and denote signed normal distance by \(w\).
The values of the two Busemann functions on the axis are \(\pm l-\log|x-y|\). Each decreases
off the axis by \(\log\cosh w\), as one sees on the imaginary axis using the normal point
\((Y\tanh w,Y/\cosh w)\). The phase becomes
\[
 (\lambda+\lambda')\log|x-y|+(\lambda+\lambda')\log\cosh w
    +(\lambda'-\lambda)l .
\]
A one-dimensional second derivative estimate in \(w\) and integration by parts in \(l\)
leave, after factoring out the first phase, a kernel with bounds
\(C_j h^{-3/2}(1+|\lambda-\lambda'|/h)^{-2}\)
also for fixed endpoint derivatives of the amplitude. The point here is that in the \((l,w)\)
coordinates the remaining
phase contains neither \(x\) nor \(y\). Differentiating in either
endpoint therefore differentiates only a smooth amplitude on a fixed
compact set. The prefactor is \(O(h^{-2})\) and the normal integral
gains \(h^{1/2}\). On slightly larger rectangles the smooth angular amplitude,
with cutoffs, has a Fourier expansion with summable bounds. Each separated
term acts by isometric modulations on the two sides of the phase operator.
The extra radial factor \(h^{-1}(1+|\lambda-\lambda'|/h)^{-2}\) has bounded Schur
integrals. This proves the reduction and also the pointwise \(C h^{-3/2}\) cross-kernel
bound. The argument differentiates only the smooth amplitude. The endpoint
sets may have arbitrary measurable boundaries.
\end{proof}

\section{Coding orbit segments at bounded cost}\label{sec:cost}

The cost must serve two purposes. Its mean should approximate entropy,
while its integral over a single orbit segment should count possible
endpoints. The latter property must survive truncation, since we shall
sample time with a weight bounded by one in the limit.

\subsection{Approximation of entropy and truncation of the cost}

For an invariant probability \(\mu\) and any \(\varepsilon>0\), one can choose a
code~\eqref{eq:code} such that
\begin{equation}\label{eq:approx}
 \mu(a)<h_\mu(g^1)+\varepsilon.
\end{equation}
We start with a small measurable partition with null boundaries, obtained for
instance by successive differences of balls with null spheres. By subadditivity its length-\(k\) word entropy
divided by \(k\) is below the right side with room for error for sufficiently large \(k\).
Disjoint compact cores, bump functions and a subordinate partition on the
remainder give a smooth approximation to the indicators in \(L^1(\mu)\)
with slightly enlarged supports. Indeed, if \(q_w=\int\prod_{j<k}p_{w_j}(g^jz)\,d\mu(z)\), then
\[
 \mu(a)=k^{-1}\sum_w q_w\log(1/\pi_w).
\]
For fixed \(k\), telescoping the products and using invariance shows
that the word laws converge as the partition is smoothed. Entropy is continuous on this
finite simplex. Using the resulting law mixed with a small positive uniform component for
\(\pi\) gives~\eqref{eq:approx}.

Conversely, \(\mu(a)\ge h_\mu(g^1)\) for every code, even though the
partition assigns letters at random. Given \(z\)
of law \(\mu\), draw independent letters with probabilities
\(p_i(g^jz)\) at times \(j=0,\ldots,n-1\), conditionally on \(z\).
Write \(W_n\) for the resulting word. Nonnegativity of relative
entropy gives \(k\mu(a)\ge H(W_k)\), where \(H\) is Shannon
entropy. Stationarity and subadditivity give
\(H(W_k)/k\ge\lim_n H(W_n)/n\).

We explain why these random letters retain the entropy of the flow.
For each word, the orbit segments realizing it with positive
conditional probability have lifts that stay within the support
diameter bound relative to a reference segment at all integer sample times.
Indeed, if we lift the other segments close to it at time zero, the
diameter restriction ensures at each step that the propagated lift is
the unique close lift at the next sample. For \(n\ge2\) the initial and final
base points thus lie in two balls of fixed radius in the hyperbolic
plane. Record also which cells of diameter \(\delta\) contain these
two points, using at most \(C_\delta\) pairs per word, uniformly
in \(n\). These choices can be made measurably using half-open
partitions of the two balls. Two segments with the same records are
within base distance \(\delta\) throughout by convexity of distance
along geodesics. Their phase points at each integer time are within
\(C\delta\), by recovering the unit tangent from two successive base
points one unit apart, using the previous point at the last sample.
This estimate is uniform by homogeneity.

Now let \(\mathcal P\) be a finite partition with \(\mu\)-null boundaries.
A representative of each nonempty record predicts the partition
name with error probability at most
\(e_\delta=\mu\{d(z,\partial\mathcal P)\le C\delta\}\) at each
time, by invariance. Recording the error indicators and the correct
symbols at errors gives, for small \(\delta\),
\[
 H_\mu\Big(\bigvee_{j=0}^{n-1}g^{-j}\mathcal P\Big)
 \le H(W_n)+\log C_\delta+
 n\big(H_2(e_\delta)+e_\delta\log|\mathcal P|\big),
\]
where \(H_2\) is binary entropy. Divide by \(n\), let \(n\to\infty\)
and then \(\delta\downarrow0\). Refining such partitions to zero
mesh proves the converse.

For the averages in~\eqref{eq:variational}, localization and
positivity give probability limits on \(X_0\). Fixed-time Egorov
and a shift of the inner interval by \(O(1/L)\) give invariance,
uniformly in the outer span. For a fixed code the limit inferior of
the least eigenvalue is the infimum of \(2\nu(a)-1\) over these
limits. Indeed minimizing vectors on a subsequence attain that
value after extraction, and every other sequence has limiting cost
at least as large. Interchange the two infima and apply the converse
and~\eqref{eq:approx}. This proves~\eqref{eq:variational} without
interchanging entropy with a weak limit.

The raw cost can be large at individual points. Rather than truncate
it pointwise, we first average over a fixed block. For integer \(T_0\to\infty\)
the smooth truncation we use is
\begin{equation}\label{eq:cap}
 F(z)=F_{T_0}(z)=\frac1{T_0}
   \log\frac{1+2e^{-T_0}}{e^{-T_0}+\exp(-\int_0^{T_0}a(g^t z)\,dt)} .
\end{equation}
It is strictly positive, at most \(1+\epsilon_T\) and at most the forward \(T_0\)-average of
\(a\) plus \(\epsilon_T=\log(1+2e^{-T_0})/T_0\). Thus, for any interval \(I\subset[-B,B]\)
with \(B\) fixed and any band unit vector \(v\),
\begin{equation}\label{eq:compare}
 \begin{aligned}
 &\int_I\langle U(tL)v,A_h(F)U(tL)v\rangle\,dt\\
 &\quad\le\int_I\langle U(tL)v,A_h(a)U(tL)v\rangle\,dt
    + |I|\epsilon_T+o_{T_0}(1).
 \end{aligned}
\end{equation}
The error tends to zero as \(h\to0\) with the block length fixed. Indeed, smooth symbol
positivity up to \(o(1)\) and fixed-time Egorov on \(0\le t\le T_0\) reduce the
comparison to translating the integration interval, at a loss of \(O_a(T_0/L)\).
Positivity here follows also by smooth square
roots after adding an arbitrarily small constant. All estimates are uniform in the center
vector.

\subsection{Local angular covering numbers}

The endpoints in a short arc already agree to bounded accuracy for an
initial stretch of time upstairs. Only the cost of the remaining stretch
should enter the count of finer arcs.

\begin{lemma}[Angular covering]\label{lem:count}
Take \(F\) from~\eqref{eq:cap}. Suppose \(T_0\to\infty\) sufficiently slowly as \(h\to0\). On
a subset \(Y\) of a boundary chart where the paths~\eqref{eq:paths} approach \(f\) uniformly,
one has
\begin{equation}\label{eq:count}
 N_{h^v}(Y\cap B(x,h^u))\ \le
    h^{-[f(v)-f(u)]-o(1)},\qquad 0\le u\le v\le1.
\end{equation}
Here \(N_r\) counts occupied half-open grid intervals of mesh \(r\) and \(B(x,r)\) is an
interval of radius \(r\). Constant changes in radii or grids are harmless. All limiting
profiles start at zero and are nondecreasing and 1-Lipschitz by~\eqref{eq:cap}. The loss
\(o(1)\) is uniform in \(x,u,v\).
\end{lemma}

\begin{proof}
We first count the names of individual orbit segments. Write \(z_b(t)=g^{\sigma
t}v_\sigma(z_i,b)\). For \(r,D\ge0\) in physical time and \(b\) in an interval of length
\(O(e^{-r})\), there is a constant independent of \(r,D\) such that
\begin{equation}\label{eq:kraft}
 \sum_{b\in B_0}\exp\left(-\int_r^{r+D} a(z_b(t))\,dt\right)\le C_a
\end{equation}
for any \(e^{-(r+D)}\)-separated family \(B_0\) there. For the negative sign read the segment
from its earlier flow endpoint. Set \(n=\lfloor D/k\rfloor\). Since \(a\ge0\), the total cost dominates the
average over \(0\le t<k\) of the sum of \(k a\) at the \(n\) starts \(t+jk,\ 0\le j<n\),
measured in increasing flow time. Jensen twice bounds the exponential by the offset average
of the products of the \(n\) functions \(\sum_w \pi_w\prod_{l=0}^{k-1}p_{w_l}(g^l z)\) at
these starts. More explicitly, let \(z(t)\) be the ray on this segment in
increasing flow time, parametrized from \(0\) to \(D\), with a bounded
extension if needed. Writing \(q_w(z)=\prod_{l<k}p_{w_l}(g^lz)\),
the estimate is
\[
 \exp\left(-\int_0^D a(z(t))\,dt\right)
 \le\frac1k\int_0^k\prod_{j=0}^{n-1}
 \left(\sum_w\pi_w q_w(z(t+jk))\right)dt .
\]
The product of the \(\pi_w\)'s sums to one over lists of words.

A given word list has just \(O_a(1)\) separated witnesses. In fact the integer samples are
consecutive and come within \(O(k+1)\) of both ends. The initial lifted rays at time \(r\)
have bounded diameter by the cosine law. At the first sample in the direction away from time
zero there are boundedly many possible lifts of a given small support, including a bounded
overshoot of the segment. The support diameter is small enough that one unit of propagation in
either direction keeps two close lifts within the uniqueness radius for comparison at the
next sample: the diameter times \(1+\max_\pm\operatorname{Lip}(g^{\pm1})\) is less than
a quarter of the injectivity radius on the unit bundle. Within each initial choice the lifts
remain close at successive samples. At distance \(r+D-O(k+1)\) the lifted points therefore
have bounded diameter. The cosine law at the fixed origin bounds their angular diameter by
\(C_k e^{-r-D}\). This proves~\eqref{eq:kraft}, using direct packing for bounded \(D\).

\emph{Passing to the truncated cost.}
For a full block of length \(T_0\) the sum at its child scale of the suprema of
\(\exp(-T_0 F(z_b(r)))\) for \(\sigma=+\), or \(\exp(-T_0 F(z_b(r+T_0)))\) for \(\sigma=-\),
is bounded by a constant \(C'_a\ge1\) independent of \(T_0,r\). In~\eqref{eq:cap}
the exponential term is controlled by \eqref{eq:kraft}, while the constant term
is summed over \(O(e^{T_0})\) cells. Near-maximizers
in alternate cells have the separation required in the sum.

For a segment \([r,r+D]\), apply offset Jensen now to \(T_0F\) in increasing flow time, using
\(n'=\max(0,\lfloor D/T_0\rfloor-1)\) whole blocks and offset in \([0,T_0]\). The blocks lie
inside the segment, and the average sampled sum is at most \(\int_r^{r+D}F(z_b(t))dt\).

At each fixed offset read the blocks away from the origin. Subdivide into child intervals at
each successive mesh \(e^{-r'}\), where \(r'\) is the end of that block in this direction.
The bound on the sum of suprema multiplies down the resulting tree. The uncovered ends have
total length at most \(2T_0\) and cost at most \(C e^{2T_0}\) by subdivision. Taking
separated witnesses and then averaging offsets bounds the left side of~\eqref{eq:kraft} for
\(F\) by
\[
 C e^{2T_0}(C'_a)^{D/T_0}.
\]
This estimate includes the case of no whole block. Set \(r=uL,\ D=(v-u)L\). If the paths are
within \(\rho_h\) of \(f\), each witness
contributes at least \(\exp(-L(f(v)-f(u)+2\rho_h))\).
A maximal separated family covers \(Y\) in the given ball up to
a bounded change of grid. Thus the error in the exponent is at most
\[
 2\rho_h+\frac{2T_0+O_a(1)}{L}+\frac{\log C'_a}{T_0}.
\]
Taking \(T_0/L\to0\), \(T_0\to\infty\) proves~\eqref{eq:count}. The argument also works after
the bounded changes of coordinates in~\eqref{eq:phase}. We can always require \(T_0/L\to0\)
and all fixed-stage errors in~\eqref{eq:transport}--\eqref{eq:compression},
\eqref{eq:compare} to tend to zero on a diagonal subsequence. No uniform bound on the smooth
seminorms as \(T_0\) increases is required.
\end{proof}

For later use with the raw cost, \eqref{eq:kraft} also gives
\begin{equation}\label{eq:angular}
 \int \exp\left(-\int_0^L a(z_b(t))\,dt\right)db\le C_a h .
\end{equation}
Indeed the same alternate-cell bound applies before integration on cells of length \(h\).

\section{A projection estimate for dense sets of pairs}\label{sec:projection}

The restricted phase operator will give two finite sets and a probability
law on slopes. For each slope only a dense subset of pairs will have
small projection, and that subset may depend on the slope. We need
a quantitative form of the discretized projection argument of Bourgain
\cite{B}. We give the argument, including the dependence of the losses
on the nonconcentration exponent \(c\).

\begin{lemma}[Projection estimate]\label{lem:projection}
Fix \(0<c\le2^{-10}\). Let \(0<\delta<1,\ K=\delta^{-c^{21}}\), and \(1\le
N\le\delta^{-1+c}\). Let \(U,V\) be subsets of \(\delta\mathbb Z\) in bounded intervals with
\(|U|,|V|\le KN\), and let \(\lambda\) have a probability law with finite support
in a fixed compact subset of \(\mathbb R\setminus\{0\}\). Suppose
\begin{equation}\label{eq:slopes}
 |U\cap B(x,r)|\le K r^c N,\qquad
       \mathbb P(\lambda\in B(x,r))\le K r^c
    \qquad(\delta\le r\le1).
\end{equation}
For all sufficiently small \(\delta\) there is a slope in the support
such that every collection of at most \(KN\) cells of mesh \(\delta\)
contains \(u-\lambda v\) for fewer than \(N^2/K\) pairs
\((u,v)\in U\times V\). The threshold for \(\delta\) depends only on
\(c\) and the fixed bounds on the sets and slopes.
\end{lemma}

If the lemma fails, the dense graphs for different slopes need not
share any edges. Three-edge walks enlarge each graph to a rectangle
without much growth of its projection. Overlaps between these rectangles
then give a common set with small additive growth under many dilations.
Polynomial combinations of the dilations still have controlled growth;
ratios need not. We shall keep track of a common denominator until we
have built a sum with too many separated points.

\subsection{From graphs to a common set}

Write \([E]=N_\delta(E)\). We need the grid form of the Ruzsa triangle inequality
\begin{equation}\label{eq:triangle}
 [A-C]\le16[A-B][B-C]/[B]
\end{equation}
for nonempty finite sets. For a fixed witness in each occupied difference
cell we insert a representative from every cell of \(B\) and record the cells of
the two new differences. Their sum locates the original difference cell within three choices
and the first entry then locates the middle cell within three choices. Exact finite
cardinalities satisfy the same inequality with constant one. Bounded scalar dilation enlarges
a grid count by only a bounded factor.

Suppose the conclusion fails. For each slope choose a collection of
at most \(KN\) cells capturing at least \(N^2/K\) pairs. Fix one
slope and use its captured pairs as edges of a bipartite graph with
rows \(U\) and columns \(V\). Delete rows of degree below \(N/(2K^2)\), retaining at least
\(N^2/(2K)\) edges. The neighbors \(A'\) of a uniform column have expected number at least
\(N/(2K^2)\).

Call a row pair bad when it has fewer than \(N/K^{32}\) common columns. The expected number
of ordered bad pairs inside \(A'\) is at most \(N^2/K^{28}\), using \(|V|\ge N/K^2\) before
row deletion. The event \(|A'|\ge N/K^3\) has probability at least \(1/(4K^3)\) for large
\(K\). Some such neighborhood therefore has at most \(N^2/K^{18}\) bad pairs.

Let \(A_\lambda\) consist of its rows with at most \(N/K^9\) bad partners in \(A'\), and let
\(B_\lambda\) be the columns having at least \(N/K^7\) neighbors in \(A'\). At most \(N/K^9\)
rows were removed from \(A'\).
Write \(m'=|A'|\ge N/K^3\). Summing the degrees of these \(m'\)
rows gives at least \(m'N/(2K^2)\) edges. At most
\(|V|N/K^7\le N^2/K^6\) end outside \(B_\lambda\), and each column
receives at most \(m'\) edges from \(A'\). Hence
\[
 m'|B_\lambda|\ge\frac{m'N}{2K^2}-\frac{N^2}{K^6},\qquad
 |B_\lambda|\ge\frac{N}{2K^2}-\frac{N}{K^3}\ge\frac{N}{K^6}
 \quad(K\ge4).
\]
Also \(|A_\lambda|\ge m'-N/K^9\ge N/K^4\).

Every pair of these endpoints has at least \(N^2/K^{40}\) three-edge walks \(a,v,u,b\).
Indeed there are at least \(N/K^7-N/K^9\) good choices of \(u\), each giving at least
\(N/K^{32}\) choices of \(v\). Record the three cells of \(a-\lambda v,u-\lambda v,u-\lambda
b\). The alternating sum determines the target cell up to bounded choice. For a fixed witness
per target cell the interior vertices are determined up to bounded multiplicity by the grid
and the slope bounds. The at most \((KN)^3\) records give
\[
 [A_\lambda-\lambda B_\lambda]\le K^{48}N.
\]
Two independent rectangles \(A_\lambda\times B_\lambda\) have expected intersection at least
\(N^2/K^{22}\), by squaring inclusion probabilities and Cauchy--Schwarz. Fix a pivot
\(\lambda_0\) so sections of intersection size at least \(N^2/K^{23}\) have slope mass at
least \(K^{-26}\), using the upper bound \(K^2N^2\). Both coordinate intersections then have
size at least \(N/K^{40}\).

Put \(A=A_{\lambda_0}, B=B_{\lambda_0}\). Formula~\eqref{eq:triangle} first gives
\([A-A],[B-B]\le K^{120}N\).

For a retained slope, interpolate between \(A\) and \(\lambda B\) through \(A\cap A_\lambda\)
and \(\lambda(B\cap B_\lambda)\) in~\eqref{eq:triangle}. The numerators use the last two
difference bounds and the three-edge estimate, giving \([A-\lambda B]\le K^{400}N\).
Inserting \(\lambda B\) between \(A\) and \((\lambda/\lambda_0)A\) yields
\begin{equation}\label{eq:growth}
 |A|\ge N/K^4,\quad |A-A|\le K^{124}|A|,\qquad
    [A+z A]\le K^{600}N\quad(z\in Z).
\end{equation}
Here \(Z\) consists of \(-\lambda/\lambda_0\) with the transported conditional law. Both that
law and the uniform law on \(A\) give a ball of radius \(r\in[\delta,1]\) mass at most
\(K^{40}r^c\) by~\eqref{eq:slopes}. The equality of grid and exact counts for \(A-A\) uses
\(A\subset\delta\mathbb Z\).

\subsection{A bound for polynomial combinations of directions}

For nonnegative integers \(m,n\) write \(mA-nA\) for a difference of repeated sums, with
\(0A=\{0\}\). We have
\begin{equation}\label{eq:sums}
 |mA-nA|\le K^{124(m+n)}|A|.
\end{equation}
Following Petridis~\cite{P}, let \(W\subset A\) be a nonempty set
minimizing \(k'=|W-A|/|W|\). For any finite \(C\), insert translates \(W+t,\ t\in C\), one by
one. If \(D\subset W\) consists of elements already covered after translation, then \(D-A+t\)
is already covered in the enlarged union and has size at least \(k'|D|\). Thus \(|W-A+C|\le
k'|W+C|\). Iterate and use the exact triangle inequality with middle set \(W\). This
proves~\eqref{eq:sums}.

Say a bounded scalar \(t\) admits exponent \(E\) if \(tA\) is covered by at most \(K^E\)
translates of \(A-A+[-C\delta,C\delta]\), with fixed \(C\). From a bound \([A+tA]\le K^E
|A|\) obtain such a cover by taking a maximal subcollection of \(A+x,\ x\in tA\), with
disjoint occupied cell lists. Thus \(Z,0,1,-1\) admit \(E=10^4\). If \(s,t\) have exponents
\(E_s,E_t\), admissible exponents for their sum or difference and for their product are
respectively
\begin{equation}\label{eq:algebra}
 E_s+E_t+1000,\qquad E_s+E_t+\min(E_s,E_t)+1000.
\end{equation}
For sums the two covers suffice. For a product, dilating the cover of \(tA\) by \(s\)
leaves two copies of \(sA\) to cover. Reversing the roles gives the minimum in the
second exponent. In either case we obtain translates of \(2A-2A\) up to a fixed
multiple of the mesh. Adding \(A\) lets us apply~\eqref{eq:sums} and cover again. All expressions below
have complexity bounded in terms of fixed \(c\). The constants multiplying the mesh can be
absorbed in the spare powers of \(K\) for small enough mesh.

\subsection{Obtaining dense ratios without discarding small denominators}

The point of forming ratios is that a gap in their range forces a
squaring of the packing number. A lower bound on the denominator
specifies the scale at which this growth is visible.

Let \(H=\lceil2\log_2(1/c)\rceil,\ b=c^6,\ \beta=\delta^b,\ l_j=\beta^{2(j+1)}\). Start with
\(Z_0=Z\). For the current bounded set form
\[
 \mathcal R_j=\{(x-y)/(v-w)\in[0,1]: x,y,v,w\in Z_j,\ |v-w|\ge l_j\}.
\]
At \(j=0\) the ball bound gives at least \(\beta^{-c}\) mutually \(l_0\)-separated points by
maximal packing. If \(\mathcal R_j\) is not \(2\beta\)-dense in \([0,1]\), there is
\(t=(r+e)/2\) with \(r\in\mathcal R_j,\ e\in\{0,1\}\) at distance \(>\beta\) from it.
Otherwise the maximum distance to the set is at most half itself plus \(\beta\), by the two
inverse branches of doubling. Put \(Z_{j+1}=(Z_j+t Z_j)/2\). If \(Z_j\) contains \(m\) points
at separation \(l_j\), they give \(m^2\) points in \(Z_{j+1}\) at separation \(l_{j+1}\).
When the second entries differ, the ratio that would cancel their difference either belongs
to the set of ratios or lies outside \([0,1]\), whose endpoints are already ratios. The gap
after division by two is at least \(\beta l_j/2\). For equal second entries the separation is
at least \(l_j/2\). The sets stay bounded. Since \(2^H c>2(H+1)\), the lower count
\(\beta^{-c2^H}\) would exceed
the packing bound \(O(\beta^{-2(H+1)})\) after \(H\) squarings.

At every step keep a common denominator \(D_j\), starting at 1, for \(Z_j\). Write the chosen
ratio as \((P_1-P_2)/Q\) with \(Q=P_3-P_4\) in terms of current numerators. For \((x+ty)/2\)
the new numerator and common denominator can be taken to be
\[
 2Q P_x+(P_1-P_2+eQ)P_y,\qquad 4Q D_j .
\]
Thus \(|D_{j+1}|\ge l_j|D_j|^2\). If the numerators and denominator admit exponent
\(E\ge10^4\), \eqref{eq:algebra} gives exponent \(16E\) at the next step, by forming the
factors 2 and 4 by addition. For example the two numerator summands each cost at most
\(6E+4000\). Solving the denominator recurrence gives
\[
 |D_j|\ge\delta^{2b(2^{j+1}-j-2)} .
\]
Consequently every ratio in the dense set at some \(j<H\) is \(p/q'\) with
\begin{equation}\label{eq:ratios}
 |q'|\ge\delta^{2^{H+2}b},\qquad p,q'\text{ admitting exponent }
    3\cdot10^4\,16^H\le c^{-10}.
\end{equation}
This last step uses \(2^H<2c^{-2}\) and \(c\le2^{-10}\). No bound for expansion by a
reciprocal has been assumed.

\subsection{Amplifying one separated sum}

We first look for a sum occupying many cells at the coarser mesh.
Let \(m=\lceil2/c\rceil\), and let \(a_i,a'_i\) be two independent lists of
independent uniform points of \(A\). For \(Z_*=\max_i|a_i-a'_i|\) the ball bound gives
\(\mathbb P(Z_*\le r)\le K^{40m} r^{mc}\) for \(\delta\le r\le1\). With independent uniform
\(t_i\in[0,1]\),
\[
 \mathbb P\left(\left|\sum_i t_i(a_i-a'_i)\right|\le C\beta\right)
    \le C' K^{40m}\beta .
\]
Indeed, conditional on the samples, integration in the coefficient of the largest
difference gives \(O_C(\beta/r)\) on shells with \(Z_*\asymp r\), summable against
the ball bound since \(mc\ge2\). With \(C\) large enough to allow each coefficient to
move by \(2\beta\), we fix coefficients attaining this bound and round them to the
dense ratios \(r_i=p_i/q_i\). A collision in one \(\beta\)-cell for the rounded sums
implies the preceding event. Cauchy--Schwarz and thinning the occupied cells
give
\[
 W_0\subset\sum_i r_i A,\qquad |W_0|\ge C_0 K^{-40m}\beta^{-1},
 \qquad |w-w'|\ge C_1\beta\quad(w\ne w').
\]
We fix \(C_1>10(1+m\operatorname{diam} A)\) so that the first differing digit
will dominate the tail: the diameter of \(W_0\) is at most \(m\operatorname{diam} A\).

There is a positive difference \(a_*\) of two elements of \(Z\) between \(\delta^{bc/16}\)
and \(\delta^{bc^2/32}\). Some interval of the larger length carries at least a fixed
multiple of its length in mass. The mass bound \(K^{40}\delta^{bc^2/16}\) at the smaller
radius is strictly smaller for small \(\delta\).

Let \(p\) be the least positive integer with \(w=a_*^p\le\beta\). Then
\(p\le33/c^2,\ w\ge\delta^{b(1+c/16)}\). Put
\begin{equation}\label{eq:digits}
 J=\lceil(1-c/2)/b\rceil,\quad D_*=\prod_i q_i,\qquad
    \mathcal W=D_*\sum_{j=0}^{J-1} w^j W_0.
\end{equation}
Distinct digit strings have separation at least \(|D_*|\beta w^{J-1}\) by the first different
term. Indeed, after factoring out its power
of \(w\), the remaining tail has diameter at most
\(m\operatorname{diam}(A)w/(1-w)\), less than \((C_1-1)\beta\). The separation \(|D_*|\beta w^{J-1}\)
exceeds \(\delta\), since
\[
 m2^{H+2}b+b+b(1+c/16)(J-1)<1
\]
by \(m\le3/c,\ 2^H<2c^{-2}\). Thus \([\mathcal W]\ge |W_0|^J\).

On the other hand all \(mJ\) coefficients \(D_* r_i a_*^{pj}\) are products, with the
denominator \(q_i\) replaced by \(p_i\) and no divisions left. Each admits exponent at most
\(10c^{-11}\). Indeed appending factors one at a time in~\eqref{eq:algebra} costs at most
\(3m c^{-10}+10^5 pJ\le10c^{-11}\), using~\eqref{eq:ratios}, \(J\le c^{-6}\) and the
difference bound in~\eqref{eq:algebra}. Add the covers, use~\eqref{eq:sums} with \(mJ\)
copies of each sign and absorb the fixed mesh factors. Since \(mJ\le3c^{-7}\), the result is
\[
 [\mathcal W]\le K^{c^{-19}} N\le\delta^{-(1-c+c^2)} .
\]
But \(bJ-40mJ c^{21}>1-c+c^2\) by \(bJ\ge1-c/2\). This contradicts the lower count and proves
Lemma~\ref{lem:projection}.\hfill\(\square\)

\section{Strict uncertainty for the logarithmic phase}\label{sec:strict}

At complementary resolutions the elementary norm estimate sees only
how many intervals occur. To obtain a strict inequality we look inside
a pair of intervals. The mixed derivative is nearly constant there,
but its variation from one pair to another supplies the directions
needed for the projection estimate.

\subsection{Complementary scales}

Suppose \(Y,X\) in the input and output boxes of~\eqref{eq:phase} satisfy~\eqref{eq:count}
with profiles \(f,g\), respectively, and that the restricted norm is at least \(h^{o(1)}\)
along a sequence. This means at least \(h^{e_h}\) for some \(e_h\to0\). Write
\[
 R_0=f(1)+g(1)-1,\qquad
    S_f(t)=f(t)+g(1)-g(1-t)-t .
\]
Then
\begin{equation}\label{eq:complement}
 0\le S_f(t)\le R_0,\quad 0\le S_g(t)\le R_0.
\end{equation}
For the lower bound, thicken the input to smooth bumps of width \(r=h^t\) majorizing its
indicator in a sum, one per occupied cell, and use the product of the operator with its
adjoint. In quadratic-form order the input multiplier can only increase. The integral over
each bump in the resulting kernel is bounded by \(C_N r(1+r|x-x'|/h)^{-N}/h\), by integration
by parts since the mixed derivative has one sign and is bounded away from zero on enlarged
separated boxes. The number of bumps is at most \(h^{-f(t)-o(1)}\). In any interval of length
\(h/r\) the output length is at most \(h^{1-g(1)+g(1-t)-o(1)}\), by~\eqref{eq:count}. Schur
summation in these intervals bounds the squared norm by \(h^{-S_f(t)-o(1)}\) for \(0<t<1\).
The adjoint gives the other lower bound. The upper bounds and the endpoints
in~\eqref{eq:complement} now follow from \(S_f(t)+S_g(1-t)=R_0\) and continuity.

Put
\[
 \tau=q/8,\qquad \ell=q\ell_1=c\tau/2,\qquad d_*=\ell c^{22}.
\]
These are lengths in the scale variable or in normalized time. In
particular \(c\) stays fixed as \(q\downarrow0\).

\begin{proposition}[Strict uncertainty at short initial scales]\label{prop:strict}
Under the preceding hypotheses, for \(0<q\le1\),
\begin{equation}\label{eq:strict}
 \min(f(z),g(z))\ge16c z\quad(0\le z\le\tau)
    \quad\Longrightarrow\quad R_0>d_* .
\end{equation}
\end{proposition}

Assume \(R_0\le d_*\). We will choose two input intervals and let
the output interval vary. On each resulting rectangle the phase is
bilinear up to an error tending to zero. The ratio of the two bilinear
coefficients gives a slope for Lemma~\ref{lem:projection}. The point of
the following choice is to get both enough slopes and enough input
points for that lemma.

\paragraph{Two adjacent scales.}
We consider the full grid steps of length \(\ell\), starting at \(8\ell\)
and ending at or before \(1-8\ell\). Some step in \([0,\tau]\)
has slope at least \(8c\). Indeed \(f(\tau)\ge16c\tau\),
and the parts outside the full steps have length at most \(10\ell=5c\tau\).
Some step in \([1-\tau,1]\) has slope at most \(1-8c\).
Here the total deficit from slope one is at least
\[
 \tau-f(1)+f(1-\tau)\ge g(\tau)-R_0
 \ge16c\tau-d_*
\]
by~\eqref{eq:complement}. Again the uncovered length is at most
\(10\ell\), allowing for either endpoint of the grid, and \(d_*<c\tau\).

The first step of slope at most \(1-8c\) strictly after the selected early step
has a predecessor of slope at least \(8c\). We minimize \(f(t)-ct\) on this pair
of adjacent steps to obtain a lower bound on every initial increment.

A minimizer \(a\) lies in the first step before its right endpoint, since on the second the
excess over the leftmost value is at least \((8c-2c)\ell>0\). Let \(a+d=b_1\) be the
rightmost endpoint and set \(b_2=1-b_1\). Then
\begin{equation}\label{eq:scale}
 \begin{gathered}
 \ell\le d\le2\ell,\qquad \min(a,b_2)\ge4d,\\
 f(a+z)-f(a)\ge cz\quad(0\le z\le d),\\
 D=f(b_1)-f(a)\le(1-c)d,\qquad E=g(1-a)-g(b_2),\\
 |D+E-d|\le R_0 .
 \end{gathered}
\end{equation}
For the upper bound on \(D\), the last step loses at least
\(8c\ell\) from slope one, and \(d\le2\ell\).
The last inequality subtracts the values of \(S_f\) at \(b_1\) and \(a\). All these choices
are fixed on the limiting profiles. In the rest of this section set
\[
 \delta=h^d,\qquad B=\delta^{-c^{22}},\qquad N=h^{-D},\qquad
    h^{-R_0}\le B,\quad \delta^{-1}h^E\le BN .
\]
All covering losses \(h^{-o(1)}\) at the fixed scales, and the reciprocal of the assumed
norm, can be bounded by \(B\) eventually. In fact \(B\to\infty\) and any such loss is
\(B^{o(1)}\).

\subsection{Conditional measures on input and output intervals}

We need lower bounds on the masses of the intervals that carry the norm.
First, the total Lebesgue lengths satisfy
\begin{equation}\label{eq:lengths}
 B^{-4}h^{1-f(1)}\le |Y|\le B h^{1-f(1)},\qquad
 B^{-4}h^{1-g(1)}\le |X|\le B h^{1-g(1)} .
\end{equation}
The Hilbert--Schmidt bound \(|X||Y|/h\ge B^{-2}\) and the upper bound on
either side give the lower bound on the other. With normalized length measures the
kernel \(e^{i\Phi/h}\) has norm at least \(B^{-3}\), since \(|X||Y|/h\le B^3\).

We split \(Y\) into parents \(P\) of mesh \(h^a\) with centers \(y_P\), and \(X\) into parents
\(Q\) of mesh \(h^{b_2}\) with centers \(x_Q\). We discard parents of mass below
\(B^{-15}h^{f(a)}\) or \(B^{-15}h^{g(b_2)}\), respectively, losing at most
\(B^{-14}\) mass on each side. We renormalize the parent laws and use local
coordinates \(u=(y-y_P)/h^a,\ v=(x-x_Q)/h^{b_2}\) with conditional laws \(\mu_P,\nu_Q\).
Equations~\eqref{eq:count}, \eqref{eq:scale} and~\eqref{eq:lengths} give the following
bounds.
\begin{equation}\label{eq:laws}
 \begin{aligned}
 \max\{\mathbb P(y_P\in B(x,r)),\mathbb P(x_Q\in B(x,r))\}
       &\le B^6 r^{16c},\\
 \mu_P(B(u,\delta))&\le B^{20}/N,\\
 \nu_Q(B(v,\delta))&\le B^{20}h^E,\\
 N_\delta(Y_P\cap B(u,r))&\le B^2 N r^c .
 \end{aligned}
\end{equation}
Here \(\delta\le r\le1\), \(B(x,r)\) denotes a ball and \(Y_P\) is the rescaled input set in
its parent. For instance at radius \(h^z\) the original \(Y\)-length in a ball is at most \(B
h^{1-f(1)+f(z)}\). Divide by the lower length and, for a child, by the minimum parent mass,
at \(z=b_1\). For the parent center laws \(z\le d\le 2\ell=c\tau\), so the
initial growth assumption applies and the parent width is much smaller. For
the last line count from \(a+z\) to \(a+d\) when \(r=h^z\) and use~\eqref{eq:scale}. One may
use~\eqref{eq:count} with fixed enlargements throughout.

Remove the separate phases in \(x\) and \(y\) on each rectangle. Integrating the mixed
derivative gives
\[
 \frac{k_{PQ}uv}{\delta}+O(\delta^3),\qquad
    k_{PQ}=\frac{\kappa_h}{(x_Q-y_P)^2}
\]
for the remaining phase divided by \(h\), by \(\min(a,b_2)\ge4d\). Explicitly, write
\[
 T_{PQ}f(v)=\int e^{ik_{PQ}uv/\delta}f(u)\,d\mu_P(u)
 \quad\text{in }L^2(\nu_Q).
\]
Then
\begin{equation}\label{eq:blocks}
 \mathbb E_{P,Q}\|T_{PQ}\|^2\ge B^{-7}.
\end{equation}
Before discarding, the squared norm of the original probability operator is bounded above by
the weighted sum of squared block norms. Indeed, if the original block operators are
\(K_{PQ}\), the parent
probabilities are \(p_P,q_Q\), and \(\sum_Pp_P\|f_P\|^2=1\), then
\[
 \sum_Qq_Q\left\|\sum_P p_P K_{PQ}f_P\right\|^2
 \le \sum_{P,Q}p_Pq_Q\|K_{PQ}\|^2
\]
by Cauchy--Schwarz. The discarded contribution is at most \(2B^{-14}\) since each probability
block has norm at most one. Separate phases cost no block norm and the Taylor error is
negligible.

\subsection{Producing many directions from the same two sets}

Write \(\widehat\nu(t)=\int e^{itv}d\nu(v)\). The squared Hilbert--Schmidt norm of
\(T_{PQ}^*T_{PQ}\) is at least \(\|T_{PQ}\|^4\). Its integral is
\(\mathbb E_{u,\tilde u\sim\mu_P}|\widehat\nu_Q(k_{PQ}(u-\tilde u)/\delta)|^2\).
For fixed \(Q\), let \(P\) have the retained parent law, with
\(u,\tilde u\) drawn independently from \(\mu_P\), and set \(\xi=k_{PQ}(u-\tilde u)\).
Comparing with an independent copy \(\xi'\) conditional on \emph{the same} \(Q\) gives
\begin{equation}\label{eq:moment}
 \mathbb E_{Q,\xi,\xi'}\left|\widehat\nu_Q((\xi-\xi')/\delta)\right|^2
    \ge B^{-28}.
\end{equation}
In fact the conditional expectation on the left is the integral of
\(\left|\mathbb E_\xi e^{i\xi(v-v')/\delta}\right|^2\)
against \(\nu_Q\otimes\nu_Q\). Bound it below by the squared modulus of the integral, then
apply Jensen in \(Q\). In detail, the average of the squared Fourier
modulus for a single \(\xi\) is at least
\(\mathbb E_{P,Q}\|T_{PQ}\|^4\ge B^{-14}\) by~\eqref{eq:blocks}.
The comparison with an independent \(\xi'\) squares this lower bound.

The order of these choices matters. Conditional on \(Q\), the two
input parents are independent draws from a law that does not depend
on \(Q\). We can therefore fix both parents before selecting a subset
of output intervals.

The event \(|y_P-y_{P'}|\le B^{-100/c}\) has probability at most \(B^{6-1600}\) by~\eqref{eq:laws},
since \(B^{-100/c}\ge\delta\). Fix two parents outside this event whose conditional average
in~\eqref{eq:moment}, integrating \(Q\) and the child variables, is at least \(B^{-30}\).
There is a family of \(Q\)'s of mass at least \(B^{-32}\) where the average over the child
variables is at least \(B^{-32}\). For each such \(Q\), fix anchors \(\tilde u,\tilde u'\) by
averaging. A set of pairs \((u,u')\) of product probability at least \(B^{-50}\) has Fourier
modulus at least \(B^{-50}\), since all moduli are at most one.

On a fixed bounded interval the \(z\)'s for which \(|\widehat\nu_Q(z/\delta)|\ge B^{-50}\)
occupy at most \(B^{180}\delta^{-1}h^E\) mesh cells. Indeed
\[
 \begin{aligned}
 \int e^{-z^2}|\widehat\nu_Q(z/\delta)|^2\,dz
 &=\sqrt\pi\iint e^{-(v-v')^2/(4\delta^2)}\,d\nu_Q(v)d\nu_Q(v')\\
 &\le C B^{20}h^E
 \end{aligned}
\]
by summing the \(\delta\)-cell masses in~\eqref{eq:laws}. The Lipschitz constant is
\(O(\delta^{-1})\). One high point in every third occupied cell gives disjoint neighborhoods
of radius a fixed multiple of \(B^{-50}\delta\) retaining half the threshold. This proves the
count.

Round the rescaled sets in the two fixed parents down to \(\delta\mathbb Z\), obtaining
\(U,V\). Each product cell has probability at most \(B^{40}/N^2\). There are at least
\(B^{-91}N^2\) pairs for which
\begin{equation}\label{eq:directions}
 \begin{gathered}
 u-\lambda_Q u'\ \text{lies in a collection of at most }B^{184}N
 \text{ cells},\\
 \lambda_Q=\left(\frac{x_Q-y_P}{x_Q-y_{P'}}\right)^2 .
 \end{gathered}
\end{equation}
Here \(u,u'\) now denote rounded variables. The anchor translation, division by \(k_{PQ}\),
and rounding enlarge the frequency count by just a fixed factor, and \(\delta^{-1}h^E\le
BN\). Both cardinality bounds and the input ball bound in~\eqref{eq:slopes} follow
from~\eqref{eq:laws} with at most \(B^4\) as loss.

The derivative of the ratio in~\eqref{eq:directions} with respect to
\(x_Q\) is
\[
 \frac{2(x_Q-y_P)(y_P-y_{P'})}{(x_Q-y_{P'})^3}.
\]
It has constant sign on the output interval and absolute value at
least a fixed multiple of \(B^{-100/c}\).

Condition the law of \(Q\) on the retained family and push it forward by \(Q\mapsto\lambda_Q\). This slope law gives a ball of radius \(r\ge\delta\) mass at most \(B^{150} r^c\)
for \(r\le1\). Indeed the first line of~\eqref{eq:laws}, weakened to exponent \(c\),
applies on a preimage of radius at most \(C B^{100/c}r\), and conditioning costs
\(B^{32}\). The bound
is trivial if that radius exceeds one. The slope range stays in a fixed positive compact
interval. Since \(N\le\delta^{-1+c}\) and the \(K\) in \sect{projection} equals \(B^{1/c}\),
\eqref{eq:directions} contradicts the finite lemma. This proves
Proposition~\ref{prop:strict}.\hfill\(\square\)

The mixed derivative ratio is essential in this argument. A constant mixed derivative would
give just one direction and would fail the slope hypothesis of \sect{projection}.

\section{From endpoint distributions to weighted centers}\label{sec:paths}

The two endpoint transforms are not simultaneous diagonalizations of
the quantum observations. We compare the probabilities of two
separate scalar sublevel events. Then a single weight at the center
will let us estimate the exceptional events on either side.

To prove~\eqref{eq:moving}, consider any sequence \(v=v_h\) of band
unit vectors. Along a subsequence their averaged costs converge to the
lower limit. We use the capped tests \(F=F_{T_0}\) of \sect{cost} with
\(T_0\to\infty\) sufficiently slowly that the errors
in~\eqref{eq:transport}--\eqref{eq:compression} and \eqref{eq:compare} tend
to zero for any fixed number of products and the weights below. Such a diagonal
exists by using at stage \(n\) the first \(n\) bounds and \(T_0=n\), with \(h\) small enough
for those bounds and \(T_0/L\le1/n\). Constants involving \([P,W]\) and fixed-stage symbol
seminorms are allowed to depend on \(n\). In~\eqref{eq:transport} take the vector bound large
enough at that stage for each application. All translations of band vectors have the same
spectral localization.

Write \(v_s=U(sL)v\) and \(m_h(s)=\langle v_s,A_h(F)v_s\rangle\). The smooth symbol bound
and~\eqref{eq:cap} give \(-o(1)\le m_h\le1+o(1)\). Pass to a weak-\(*\) limit \(0\le m\le1\)
on \([-2,S+2]\). Integrals converge on every fixed subinterval. For every fixed
\(s\in[0,S]\),
\begin{equation}\label{eq:baseline}
 \int_{s-1}^{s+1}m(t)\,dt\ \ge\ 1 .
\end{equation}
Indeed the unweighted laws of the two paths for \(v_s\) are obtained by pushing forward
\(|V_\pm v_s|^2d\lambda\,db\), summing over charts. They have masses tending to one and first
moments at time 1 summing in the limit to the left side by~\eqref{eq:transport}. The
elementary cutoff argument just below uses only~\eqref{eq:complement}
for~\eqref{eq:baseline}. It can take a further subsequence for each \(s\) without changing
the given \(m\).

\subsection{Why only separate path laws are needed}

The paths lie in the compact space of nondecreasing 2-Lipschitz functions
starting at zero on \([0,1]\), with the uniform norm. The limiting laws are
supported on the 1-Lipschitz paths. We call a start bad if the initial
growth condition fails:
\begin{equation}\label{eq:bad}
 f\in\mathcal B\ \Longleftrightarrow
    f(z)<16cz\ \text{for some }0<z\le\tau .
\end{equation}
This set is open. For the two signs we use the following costs and
thresholds. In the middle row \(0\le u\le1\).
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Observation & \(C_+(f)\) & \(C_-(g)\) & \(D\)\\
\midrule
Full & \(f(1)\) & \(g(1)\) & \(1\)\\
Complementary & \(f(u)\) & \(g(1)-g(1-u)\) & \(u\)\\
Charged & \(f(1)+d_*\ind_{\mathcal B}(f)\) &
\(g(1)+d_*\ind_{\mathcal B}(g)\) & \(1+d_*\)\\
\bottomrule
\end{tabular}
\end{center}
All costs are nonnegative and lower semicontinuous. For any compact path sets
\(K_+,K_-\) on whose 1-Lipschitz members \(C_+(f)+C_-(g)<D\) for every pair, the restricted norm
\begin{equation}\label{eq:cutoff}
 \|\ind_{K_+}(p_{+,h})\,T\,\ind_{K_-}(p_{-,h})\|\to0 .
\end{equation}
Otherwise the norm stays bounded away from zero along a subsequence. Subdividing
each compact set into finitely many pieces of diameter at most \(1/n\) for fixed
\(n\), we find by the triangle inequality a pair whose norm along a further
subsequence is bounded below by a positive number depending on \(n\).
For \(h\) sufficiently small these bounds give a lower bound \(h^{o(1)}\) on a
diagonal along which representative paths converge in the two compact sets. All data
in the selected pieces have paths converging uniformly to these limiting paths, which are
1-Lipschitz since the pieces used are nonempty on actual data. Reduction~\eqref{eq:phase}
supplies scalar sets with the same lower-bound convention. Apply~\eqref{eq:count},
\eqref{eq:complement} and~\eqref{eq:strict}.

For the middle row, with the input and output interchanged in
\eqref{eq:complement} if necessary, the inequality is \(S_f(u)\ge0\).
For the last row a bad start on either side already pays the added
\(d_*\), and two good starts force~\eqref{eq:strict}. In every case
the limiting cost sum is at least \(D\), a contradiction.

\begin{lemma}[Scalar cost inequality]\label{lem:scalar}
Let \(w_s\) be a bounded vector family with the localization and errors
of~\eqref{eq:transport}, and use either a single center or integration over a bounded
finite union of intervals of centers. Write \(\alpha_\pm\) for subsequential weak limits of its two data laws,
with the same integration over \(s\). Their common mass is \(M_0=\lim\int\|w_s\|^2ds\), with
the obvious single-vector interpretation. Then
\begin{equation}\label{eq:scalar}
 \int C_+\,d\alpha_++\int C_-\,d\alpha_-
    \ \ge\ D M_0 .
\end{equation}
\end{lemma}

\begin{proof}
To pass to weak limits we need the cutoff estimate on open sets.
For \(r+t<D\) the compact sublevels \(C_+\le r,\ C_-\le t\) satisfy~\eqref{eq:cutoff}. Their
product has a neighborhood covered by finitely many open rectangles of vanishing restricted
norm. Indeed for any pair of limiting 1-Lipschitz paths in these sublevels, failure for every
shrinking pair of neighborhoods would give the same diagonal contradiction
as~\eqref{eq:cutoff}, now at that very pair. A path outside the closed 1-Lipschitz subset has
an empty data neighborhood eventually. By compactness choose open neighborhoods of the two
sublevels whose product lies in the finite union. Refine the rectangles into finitely many
disjoint coordinate pieces to get vanishing norm on that product.

For these open neighborhoods \(O_+,O_-\), reconstruct \(V_+w_s=T V_- w_s+o(1)\)
by~\eqref{eq:transport}. Restrict on the left to \(O_+\), discard the \(O_-\) component by
the norm bound just proved and use \(\|T\|\le1+o(1)\). Squaring, integrating and using the
weak-limit lower bound for open sets gives
\(\alpha_+(C_+\le r)+\alpha_-(C_-\le t)\le M_0\).
Let \(t\uparrow D-r\). Except at the countably many atoms one can use the closed sublevel at
\(D-r\) as well. Integrating in \(0<r<D\) gives~\eqref{eq:scalar} by the layer-cake formula,
first for costs truncated at \(D\). More explicitly, the integrals of
the two sublevel probabilities add to at most \(D M_0\), whereas
their sum equals
\[
 2D M_0-\sum_{\sigma=\pm}\int\min(C_\sigma,D)\,d\alpha_\sigma .
\]
The assertion follows since \(C_\sigma\ge\min(C_\sigma,D)\).
\end{proof}

The first row with \(w=v_s\) gives~\eqref{eq:baseline}.
The middle row gives the more local inequality
\begin{equation*}\tag{37a}\label{eq:paired}
 \int_s^{s+u}m(t)\,dt+\int_{s-1}^{s-1+u}m(t)\,dt\ge u .
\end{equation*}
Indeed the last \(u\) units on the backward path run from
\(s-1+u\) to \(s-1\). Both inequalities use only~\eqref{eq:complement}.
Taking \(s=1\) and \(u=q\) singles out the two pieces we will sample.

\subsection{A common weight and the time-translation identity}

We want both profiles to grow from the origin. Consider a path
that is constant on most of the center interval and rises on one
short subinterval. Sampling uniformly in time may give predominantly
constant initial segments. Sampling against the increment of the
path gives that constant part zero weight. The issue is to implement
this sampling with the same quantum weight for the two signs.

Let \(J_q=[0,q]\cup[1,1+q]\) and \(a_T=1+2\epsilon_T\).
The two symbols \(\sqrt{F/a_T}\) and \(\sqrt{1-F/a_T}\) near the shell give
self-adjoint tests \(W_1,W_2\) after radial cutoff and quantization.
Both roots are smooth at each fixed stage by~\eqref{eq:cap}.
Their squares sum to the identity up to \(o(1)\) on localized vectors
and \(W_1^2=A_h(F)/a_T+o(1)\) there. We apply the lemma to \(w_s=W_i v_s\),
integrating on \(J_q\) with ordinary length measure, and denote by
\(\alpha_\sigma^i\) weak limits of the four laws along one subsequence.
For each sign their masses sum to \(2q\), including at \(q=1\)
where the two intervals share just an endpoint. Since \(a_T\to1\),
\begin{equation}\label{eq:weights}
 \begin{aligned}
 M_1:=\alpha_\sigma^1(\mathrm{all})&=\int_{J_q} m(s)\,ds,\\
 \sum_{\sigma,i}\int f(1)d\alpha_\sigma^i(f)
    &=\int_{J_q}\int_{s-1}^{s+1}m(t)\,dt\,ds .
 \end{aligned}
\end{equation}
The first identity follows from the squares. The second uses~\eqref{eq:transport}
and~\eqref{eq:commute} to commute one weight past the integral and sum the squares.
Interchanging the two time integrals tests weak-\(*\) convergence against an integrable
function.

The advantage of using the same weight at both endpoints is
\begin{equation}\label{eq:exceptional}
 \alpha_\sigma^1(\mathcal B)\le40cq
    \qquad(\sigma=+,-).
\end{equation}
Here the sampling identity has no invariance error, even for an arbitrary band vector.
Divide the two intervals of \(J_q\) into four halves of length \(r=q/2\). For the positive sign
let \(s_0\) be the left endpoint of one such interval and for the negative sign its right
endpoint. With the parametrization \(s=s_0+\sigma t,\ 0\le t\le r\), let
\(\gamma_\sigma\) be an unweighted limiting path law of \(v_{s_0}\) at this sign. We may take the finitely
many additional subsequences needed for these laws and the weighted laws on the subintervals.
For a continuous test \(P_1\) on paths restricted to \([0,\tau]\), the contribution of this
subinterval to \(\int P_1\,d\alpha_\sigma^1\) is
\begin{equation}\label{eq:sampling}
 \int\left[\int_0^r
        P_1\big(f(t+\cdot)-f(t)\big)\,df(t)\right]d\gamma_\sigma(f).
\end{equation}

\emph{Proof of~\eqref{eq:sampling}.}
It suffices first to consider a polynomial in finitely many initial evaluations.
By~\eqref{eq:transport} the
weighted test is evaluated on \(W_1 v_s\) by the corresponding ordered polynomial in
\(C_{\sigma,[0,z]}\). By~\eqref{eq:commute} we can move one weight across this
polynomial, leaving \(A_h(F)/a_T\) on the left. Upon conjugating the whole test
back to \(v_{s_0}\), the polynomial involves
\(C_{\sigma,[t,t+z]}\), and the leftmost factor is \(U(\sigma tL)^*A_h(F)U(\sigma tL)/a_T\).
This is exact time translation.

The leftmost factor need not converge pointwise. On a partition of \([0,r]\)
we therefore freeze \emph{only the polynomial} at the left endpoints and
integrate the leftmost factor. The error is bounded by \(C_{P_1}\) times the
mesh, since moving an integration endpoint by \(\Delta t\) costs at most \(\|A_h(F)\||\Delta
t|\), uniformly bounded on the diagonal. At fixed mesh, \eqref{eq:transport} now converts
every integrated factor to the corresponding path increment on \(v_{s_0}\). All shifted
evaluations end by \(r+\tau\le5/8\), and \(a_T^{-1}\to1\). Let the mesh decrease. The Stieltjes sums converge uniformly on
the Lipschitz path space. Polynomial approximation on this compact space
proves~\eqref{eq:sampling} for continuous tests and thus identifies the two measures on
initial paths. This order of integration needs no pointwise derivative limit of the paths.

\emph{The exceptional starts.}
Fix a path \(f\), put \(T=r+\tau\), and subtract the threshold slope.
For \(0\le t\le T\) set
\[
 H(t)=f(t)-16ct,\qquad j(t)=\min_{t\le u\le T}H(u).
\]
Every bad start in \([0,r]\) belongs to \(E=\{H>j\}\), since its
witness in~\eqref{eq:bad} lies at or before \(T\).
Uniform continuity of \(H\) gives continuity of \(j\).
On \(E\) the minimum is attained strictly to the right and remains
unchanged under small shifts of the left endpoint. Thus \(j\) is
constant on each component of \(E\). At its right endpoint \(v\)
one has \(H(v)=j(v)\), since \(T\notin E\). At the left endpoint
\(u\), possibly zero, \(H(u)\ge j(u)=j(v)\). Consequently
\(f(v)-f(u)\le16c(v-u)\). Summing and using that \(df\) has no
atoms gives \(df(E)\le16cT\).
The four intervals in~\eqref{eq:sampling} therefore contribute at
most \(4\cdot16c(q/2+q/8)=40cq\) for each sign.

\section{Proof of the moving-center bound}\label{sec:centers}

There are two contributions to the quadratic gain. The sampling
measure has mass at least proportional to the extra span, and each
good start gives a gain of the same order.
The paired estimate~\eqref{eq:paired} gives
\begin{equation}\label{eq:middle}
 M_1=\int_{J_q}m(t)\,dt\ge q .
\end{equation}
Write \(e(s)=\int_{s-1}^{s+1}m(t)\,dt-1\). It is nonnegative
everywhere on \([0,S]\) by~\eqref{eq:baseline}. Only the first weight
samples the cost itself, so we apply the charged row of Lemma~\ref{lem:scalar}
to \(W_1\) and the full row to \(W_2\). Adding the bounds and using
\eqref{eq:weights}--\eqref{eq:middle} gives
\begin{equation}\label{eq:gain}
 \begin{aligned}
 \int_0^S e(s)\,ds
 &\ge\int_{J_q} e(s)\,ds\\
 &\ge d_*\big(M_1-\alpha_+^1(\mathcal B)-\alpha_-^1(\mathcal B)\big)\\
 &\ge d_*(1-80c)q=4Gq^2.
 \end{aligned}
\end{equation}
Dividing by \(S\) gives \(2G(q)\). Inequality~\eqref{eq:compare}
transfers this bound to the original fixed code. This proves
\eqref{eq:moving} for \(D_R\). At every center we used a translate
of the same vector. The passage to \(H_R\) is in \sect{spectral},
and the matching upper order is proved in \sect{packets}.

\section{Narrow windows and the band operator}\label{sec:spectral}

For a narrow window the translates of a vector differ little up to
phase. To bound the entropy it suffices to exploit this at a vector
of least cost. A trace estimate is more sensitive: there we must
keep the normalization of the boundary transforms before exponentiating.

\subsection{Eigenfunctions and a quadratic loss in the width}

For \(Pv_R=Rv_R\) we have \(U(t)v_R=e^{-itR}v_R\).
Thus~\eqref{eq:moving} at \(q=1\)
gives \(2\mu(a)-1\ge2G\) along any converging sequence. By~\eqref{eq:approx},
letting \(\varepsilon\downarrow0\) gives~\eqref{eq:entropy}. Energy localization and fixed-time
Egorov give invariant probability limits by compactness. The same invariance holds for all
the following fixed scaled widths since their radii tend to zero.

For fixed \(b\ge0\) assume \emph{hard spectral support}
\(|P-R|\le b/L\). A vector of least cost can increase its cost only
through the component of its translate orthogonal to it. This gives
a quadratic loss in the width.

For a fixed code take a slow diagonal as in \sect{paths}. Compress
\(A_h(F)\) to this spectral subspace and call the compression \(A\).
It satisfies \(-o(1)I\le A\le(1+o(1))I\). Write
\(B=L(P-R)\) on the same subspace, so \(\|B\|\le b\).
Let \(v\) be a unit eigenvector of \(A\) for its least eigenvalue
\(\lambda_h\). Along a subsequence we have \(\lambda_h\to\lambda\)
and locally uniform convergence of its readings \(m_h\) to \(m\),
since \(\|B\|\le b\). Splitting \(e^{-itB}v\) along \(v\) and
its orthogonal complement gives
\[
 1-m_h(t)\ge (1-\lambda_h)|\langle v,e^{-itB}v\rangle|^2-o(1).
\]
By the spectral theorem the real part of this inner product is at
least \(\cos(bt)\) for \(b|t|\le\pi/2\). Consequently
\[
 1-m(t)\ge(1-\lambda)\cos^2(\min(b|t|,\pi/2))
             \ge(1-\lambda)(1-b^2t^2).
\]
For \(S=1+q\) take \(s,t\) independent uniform on \([-S/2,S/2]\)
and \([-1,1]\). Translating the starting vector in~\eqref{eq:gain}
gives \(\mathbb E m(s+t)\ge1/2+G(q)\). In particular
\begin{equation}\label{eq:quadratic}
 (1-\lambda)\big(1-(1/3+S^2/12)b^2\big)\le 1/2-G(q).
\end{equation}
At \(S=2,\ b\le\pi/4\) the cosine estimate gives the sharper
factor \((1+(\sin(2b)/(2b))^2)/2\) on the left, interpreted by
continuity at zero.

There is also a useful estimate without the strict gain.
Let \(u\downarrow0\) at \(s=1/2\) in~\eqref{eq:paired}.
Then \(m(-1/2)+m(1/2)\ge1\), hence
\[
 \lambda\ge 1-\frac1{1+\cos b}
       =\tfrac12-\tfrac12\tan^2(b/2)
       \ge\tfrac12-2b^2/\pi^2\qquad(0\le b\le\pi/2)
\]
by convexity of the tangent on \([0,\pi/4]\). The last bound
holds for all \(b\) by nonnegativity. For \(b^2\le1/2\),
\eqref{eq:quadratic} at \(S=2\) gives
\[
 \lambda\ge1-\frac{1/2-G}{1-2b^2/3}\ge\tfrac12+G-b^2/2 .
\]
For \(b^2>1/2\) the bound \(1/2-2b^2/\pi^2\) is stronger.

The original states realizing \(\mu\) have readings at zero at
least \(\lambda_h\). At each fixed stage their readings converge to
\(\mu(F_{T_0})\le\mu(a)+\epsilon_T\) by invariance. Include this
convergence in the diagonal conditions. Thus \(\mu(a)\ge\lambda\),
and~\eqref{eq:approx} transfers both lower bounds to the entropy.
In particular \(b\le\sqrt G\) suffices for the gain \(G/2\).
A radius \(o(1/L)\) fits each fixed \(b>0\) eventually, so let
\(b\downarrow0\).

\paragraph{Spectral tails of quasimodes.}
For \(\epsilon_R=L\|(P-R)v_R\|\to0\) take
\(b_R=\sqrt{\epsilon_R}+1/L\). The spectral theorem gives
\[
 \|(I-B_{b_R})v_R\|\le\epsilon_R/b_R=o(1).
\]
Normalizing \(B_{b_R}v_R\) changes the vector by \(o(1)\) in norm,
so all semiclassical limits are unchanged. This also applies to
\(\|(-h^2\Delta_g-1)v_R\|=o(h/L)\) since
\(-h^2\Delta_g-1=h(P-R)(1+hP)\) and \(1+hP\ge I\).
This proves \eqref{eq:entropy} by the moving-center method. Conversely,
on the range of \(B_{b_R}\) the energy residual is at most
\(h(2+hb_R/L)b_R/L=o(h/L)\). Thus the same truncation transfers
\eqref{eq:E1} and \eqref{eq:E2} from the energy to the frequency
hypothesis of Theorem~\ref{thm:entropy}.

The weaker assumption \(\epsilon_R\le C\) gives a bound \(C^2/b^2\)
on the squared norm discarded at a fixed \(b>0\). It gives no
uniform higher moment estimates. For instance, a spectral law for
\(L(P-R)\) with masses \(1-t^{-2}\) at zero and \(t^{-2}\) at
\(t>1\) has second moment one and \(2k\)-th moment \(t^{2k-2}\).
This is why the interpolation argument in \sect{interpolation}
requires a separate support hypothesis.

\subsection{The boundary matrix and its trace normalization}

In~\eqref{eq:transform} put \(r=\ind_{|\lambda-1|\le hL},\ n_h=\max(1,\|V_+\|,\|V_-\|)\),
\(T_\sigma=r V_\sigma/n_h\). Now take the \emph{raw} code \(a\) in~\eqref{eq:paths}, write
\(p_\sigma=p_{\sigma,h}(1)\), and put
\begin{equation}\label{eq:matrix}
 \begin{aligned}
 M_\sigma &= T_\sigma^* p_\sigma T_\sigma+3(I-T_\sigma^*T_\sigma),\\
 H_R &=\Pi(M_++M_-)\Pi-I+\tfrac{3\log L}{L}I,\qquad
 Z_R=R^{-H_R}.
 \end{aligned}
\end{equation}
The last two operators act on the band. The term with coefficient \(3\) assigns a fixed cost
to the part of a vector omitted by the truncated transform. The scalar shift will
absorb the logarithmic factors in the trace estimate. Equations~\eqref{eq:transport}
and~\eqref{eq:compression} give \(H_R=D_R(a)+o(1)\) in band norm by the uniform
quadratic-form estimate. In particular~\eqref{eq:moving} holds for \(H_R\).

We need a trace estimate in addition to the norm comparison.
An \(o(1)\) change in the exponent \(H_R\) can change \(R^{-H_R}\)
by an unbounded factor. We therefore work with~\eqref{eq:matrix} directly. Set
\(Q_\sigma=T_\sigma^*R^{-p_\sigma}T_\sigma\). Formula~\eqref{eq:angular}, the \(O(h^{-1})\)
kernel bound in~\eqref{eq:transform} and the \(O(h^{-3/2})\) cross bound proved
after~\eqref{eq:phase} give
\[
 \Tr Q_\sigma=O_a(L),\qquad
 \Tr(Q_+Q_-)=O_a(hL^2).
\]
The second estimate is the squared Hilbert--Schmidt norm of the weighted cross kernel, with
\(O(hL)\) for each radial length and \(O_a(h)\) for each angular weight integral. No band
projection is inserted between the two transforms.

Put \(\tau=R^{-3}\), and let \(E\) project onto the span of the band and the eigenvectors of
either \(Q_\sigma\) of eigenvalue \(>\tau\). The rank is \(O_a(R^3 L)\) by the trace
estimates and the elementary Weyl upper bound \(O(R^2)\) for the band. On this finite space
take \(X_\sigma=EQ_\sigma E+\tau I\). Then
\(-L E M_\sigma E\le\log X_\sigma\).
Indeed, the isometry \(z\mapsto(T_\sigma z,(I-T_\sigma^*T_\sigma)^{1/2}z)\) realizes
the left side as the compression of the logarithm of \(\operatorname{diag}(R^{-p_\sigma},\tau I)\). The logarithm of
the compression dominates the compressed logarithm and is at most \(\log X_\sigma\). Both
inequalities follow by integrating the inverse order and inverse compression inequalities
against the usual resolvent formula for the logarithm. The latter inverse inequality follows
by taking the supremum of \(2\Re\langle x,y\rangle-\langle y,Ay\rangle\), \(A>0\), over the
smaller and larger spaces.

Scalar Jensen on an eigenbasis of the band compression of \(M_++M_-\), followed by the finite
Golden--Thompson inequality~\cite{G,T}, gives
\[
 \Tr_{\Pi} e^{-L\Pi(M_++M_-)\Pi}
   \le\Tr_{E} e^{\log X_++\log X_-}
   \le\Tr_{E}X_+X_- .
\]
The main term on the right is \(\|Q_+^{1/2} E Q_-^{1/2}\|_{\HS}^2\). Replacing \(E\) by \(I\)
changes the norm by at most \(\sqrt{\tau\Tr Q_-}\), since \(\|Q_+^{1/2}(I-E)\|\le\sqrt\tau\).
The scalar shifts contribute \(O_a(\tau L+\tau^2R^3L)\). Multiplying by \(R/L^3\) gives
\begin{equation}\label{eq:trace}
 \Tr Z_R\le C_a/L,\quad H_R\ge0
    \quad\text{eventually}.
\end{equation}
In fact each eigenvalue of \(Z_R\) is then bounded by \(C_a/L<1\).

\subsection{Compression before exponentiation}

Let \(J_R\) be any nonempty spectral subinterval of the band, of radius at most \(b/L\) about
an arbitrary center, and let \(B_J\) project onto it. Uniformly over such intervals,
\begin{equation}\label{eq:subband}
 \liminf_R\inf_{J_R}\lambda_{\min}
       \big((B_J H_R B_J)|_{\operatorname{ran}B_J}\big)
    \ \ge\ 2G-\tfrac12 b^2 .
\end{equation}
Indeed by~\eqref{eq:compare} we can replace \(H_R\) from below
by the capped \(D_R(F)\) up to \(o(1)\). Its compression to
\(\operatorname{ran}B_J\) has norm at most \(1+o(1)\) and
limiting lower bound zero by~\eqref{eq:baseline}. The average of
its translates over \([-1,1]\) has lower bound \(2G-o(1)\)
by~\eqref{eq:gain}. Subtracting the center frequency in the generator
on \(\operatorname{ran}B_J\) allows us to repeat the least eigenvector
argument for this compression. Every limit \(\lambda\) of its least
eigenvalue satisfies
\[
 (1-\lambda)(1-b^2/3)\le1-2G .
\]
For \(b\le1\) this gives~\eqref{eq:subband}, and for larger \(b\)
nonnegativity suffices. This argument applies to any sequence of
the indicated subbands.

For \(b\le\sqrt{2G}\), form
\[
 \begin{gathered}
 Z_J=\exp[-L(B_J H_R B_J)|_{\operatorname{ran}B_J}],\\
 \overline H=\tfrac12\int_{-1}^1 U(sL)^*H_R U(sL)\,ds,\qquad
 \overline Z=R^{-\overline H}.
 \end{gathered}
\]
Each of \(Z'=Z_J,\overline Z\) on its own invariant space satisfies, for all large \(R\),
\begin{equation}\label{eq:exponential}
 \begin{gathered}
 \|Z'\|\le R^{-G},\qquad \Tr Z'\le C_a/L,\\
 \sup_{t\in\R}\Tr(Z'U(t)Z'U(-t))\le (C_a/L)R^{-G}.
 \end{gathered}
\end{equation}
For \(Z_J\) retain the estimate before rounding in~\eqref{eq:subband}.
For \(b^2\le 2G\) it gives
\(\lambda\ge(2G-b^2/3)/(1-b^2/3)\ge4G/3>G\), including at the
endpoint. For \(\overline Z\) use~\eqref{eq:moving}.
For the trace use scalar Jensen in
an eigenbasis of the compressed or averaged \(H\), then~\eqref{eq:trace}. The final
inequality uses positivity. Exponentiating the compression and compressing the exponential
are different operations. In particular~\eqref{eq:exponential} is not an estimate of the
unmodified single-time trace.

\subsection{Repeated projections at finitely many propagation times}

The integral estimate also gives a finite set of observation times.
Discretizing the capped cost rather than the spectral projection
keeps the grid independent of the code.

\begin{proposition}[Repeated observations]\label{prop:returns}
Let \(G_q=G(q)\), \(x=G_q/2\), \(F_x=\ind_{(-\infty,x]}(H_R)\) on the band. Choose any fixed
integer \(n\ge 8S/G_q\), and use the grid
\(s_j=1+(j+1/2)S/n,\ 0\le j<n\).
It lies between 1 and 3. For every fixed code, for all sufficiently large \(R\),
\begin{equation}\label{eq:grid}
 \left\|\frac1n\sum_j U(s_jL)^* F_x U(s_jL)\right\|
    \le 1-G_q/4 .
\end{equation}
The grid and the loss are independent of the code.
\end{proposition}

\begin{proof}
Along a sufficiently slow diagonal the capped operator \(D_R(F)\) has
norm at most \(1+o(1)\). It is bounded below by \(-o(1)I\) by~\eqref{eq:baseline}, and \(D_R(F)\le H_R+o(1)I\)
by~\eqref{eq:compare}. Its integral average is at least \((2G_q-o(1))I\) by~\eqref{eq:gain}.
All four assertions hold in quadratic-form order uniformly on the band. Otherwise choose
violating vectors along a subsequence of this diagonal and apply the same proof to them. The
diagonal estimates in Sections~\ref{sec:measure} and~\ref{sec:cost} are uniform on band
vectors. A common shift of the integration interval just changes the initial vector.

Add \(o(1)I\) to make \(D_R(F)\) positive, calling the result \(B_0\). Then
\[
 B_0\le 2F_x B_0 F_x+2(I-F_x)B_0(I-F_x)
    \le 2xI+2(I-F_x)+o(1)I.
\]
The first inequality is the squared triangle estimate after applying \(B_0^{1/2}\), and the
second uses the band comparison with \(H_R\) on \(F_x\). The readings of \(B_0\) are
\((2+o(1))\)-Lipschitz in \(s\) by moving the integration limits. Midpoint discretization
costs at most \(G_q/8+o(1)\) in the average. Averaging the displayed upper bound and
comparing gives a deficit of at least \(7G_q/16-o(1)\), which implies~\eqref{eq:grid}.
\end{proof}

For the Hilbert--Schmidt estimate we keep the intermediate
projections and take the unnormalized trace. For independent
uniform grid indices \(j_i\), put
\[
 C_0=F_x,\qquad C_m=F_xU(s_{j_m}L)C_{m-1}\quad(m\ge1).
\]
Then
\begin{equation*}\tag{48a}\label{eq:survival}
 \mathbb E\Tr(C_m^*C_m)
 \le (1-G_q/4)^m \operatorname{rank}F_x
 \le e^{-mG_q/4}R^x.
\end{equation*}
Indeed, \(F_x^2=F_x\) and \(F_x C_{m-1}=C_{m-1}\).
Conditioning on the first \(m-1\) indices gives
\[
 \mathbb E(C_m^*C_m\mid j_1,\ldots,j_{m-1})
 \le (1-G_q/4) C_{m-1}^*C_{m-1}
\]
by~\eqref{eq:grid}. Iterate and use
\(R^{-x}\operatorname{rank}F_x\le\Tr Z_R\le1\)
from~\eqref{eq:trace}.

For any fixed \(A>0\), some word of length \(\lceil4(A+x)L/G_q\rceil\) satisfies
\(\|C_m\|_{\HS}^2\le R^{-A}\). Each propagation step is between \(L\) and \(3L\). The total
propagation length here is of order \(L^2\), with projections after every step. This is a
survival estimate with repeated measurements. Formula~\eqref{eq:grid} by itself permits the
best center to depend on the input vector. Neither formula gives a small unmeasured two-time
return.

\section{Translation inside a hard spectral window}\label{sec:interpolation}

Once the width is too large for the quadratic estimate, comparison
in norm tells us little about rare events. Relative entropy gives a
different comparison: positive mass seen on average in time forces
positive mass at the original time, even when the latter is small.

Fix \(0\le b<\infty\). On the spectral subspace \(|P-R|\le b/L\)
write
\[
 B=L(P-R),\qquad w_h(t)=e^{-itB}v_R .
\]
Thus \(\|B\|\le b\) on this invariant subspace, and \(w_h(t)\) is a translate of \(v_R\) up to
a scalar phase. Suppose \(v_R\) has limit \(\mu=\mu_0\).
On a further subsequence \(w_h(t)\) has limit \(\mu_t\) for all real
\(t\), with convergence on each fixed smooth test uniform on compact
time intervals. Indeed \(\|w_h'(t)\|\le b\), so a countable dense
family of tests and compactness suffice. Each \(\mu_t\) is an invariant
probability. The estimate
\[
 |\mu_t(F)-\mu_s(F)|\le 2b|t-s|\|F\|_\infty
\]
holds first for smooth \(F\) by the symbol norm bound, then for bounded
Borel \(F\) by regularity. This continuity in total variation will let
us test sets defined by ergodic components.

\subsection{Relative entropy of translated observations}

For probability vectors put
\[
 D(p\Vert q)=\sum_{i:p_i>0} p_i\log(p_i/q_i),\qquad
 d(x\Vert y)=D((x,1-x)\Vert(y,1-y)).
\]
A positive mass divided by zero gives \(+\infty\). Grouping outcomes
decreases \(D\), by convexity of \(x\log x\). The same convexity
gives joint convexity, and both functions are lower semicontinuous.

\begin{lemma}[Translation of a fixed measurement]\label{lem:poisson}
Let \(B\) be self-adjoint of norm at most \(b\) on a Hilbert space,
\(v\) a unit vector, and \(T_i\) a finite family of bounded linear maps to Hilbert
spaces with \(\sum_iT_i^*T_i=I\). For \(p_i(r)=\|T_i e^{-irB}v\|^2\),
\begin{equation}\label{eq:poisson}
 \int_{\R} D(p(0)\Vert p(r))\,\frac{dr}{r^2}\le 2\pi b .
\end{equation}
\end{lemma}

\begin{proof}
In the two half-planes the first derivatives of the logarithmic
modulus enter with opposite signs. For \(p_i=p_i(0)>0\), a norm-one linear functional attaining
the norm at \(T_i v\), applied to \(T_i e^{-izB}v/\sqrt{p_i}\), gives
an entire function \(f_i\) with \(f_i(0)=1\) and
\(|f_i(r)|^2\le p_i(r)/p_i\) on the real axis. The function
\(e^{ibz}f_i(z)\) is bounded in the upper half-plane, and
\(e^{-ibz}f_i(z)\) is bounded in the lower one. For small \(y>0\),
the logarithmic mean inequality at \(\pm iy\) gives
\[
 \log|f_i(\pm iy)|-by
 \le \int_\R \log |f_i(r)|\,\frac{y\,dr}{\pi(r^2+y^2)} .
\]
This follows from the circle mean inequality after mapping the disk
center to the evaluation point. Fatou's lemma applied to a constant
minus the logarithm justifies passage to the boundary. Adding the
two inequalities gives
\[
 \int_\R \log\frac{p_i}{p_i(r)}\,\frac{y\,dr}{\pi(r^2+y^2)}
 \le 2by-\log|f_i(iy)f_i(-iy)|=2by+O_i(y^2).
\]
After multiplication by \(p_i\), summation and division by \(y/\pi\),
the integrand is nonnegative. Monotone convergence as \(y\downarrow0\)
proves~\eqref{eq:poisson}. The family is fixed during this limit.
\end{proof}

\begin{proposition}[One interval of readings]\label{prop:info}
For every Borel function \(0\le F\le1\) on \(X_0\), put
\(m_F(t)=\mu_t(F)\). On every interval \(I\) of length one we have
\begin{equation}\label{eq:info}
 \int_I d\big(m_F(t)\Vert m_F(0)\big)\,\frac{dt}{t^2}\le 2\pi b .
\end{equation}
The same bound holds with \(D(\mu_t\Vert\mu_0)\) in the integrand,
where relative entropy is the supremum over finite Borel partitions.
In particular all the \(\mu_t\) are mutually absolutely continuous.
\end{proposition}

\begin{proof}
Suppose first that \(F\) is smooth and \(I=[a,a+1]\). The lemma applies
to one fixed measurement, whereas the reading that we want to translate
depends on time. We include all the readings in a single string of outcomes.
We divide \([0,1]\) into \(N\) equal cells and let
\[
 p_j=N p_{+,h}([(j-1)/N,j/N])
\]
be the mean reading in the \(j\)-th cell, as in~\eqref{eq:paths}.
These multipliers take values in \([0,1]\). For a binary string
\(\omega\) of length \(N\) set
\[
 T_\omega=
 \left(\prod_{\omega_j=1}p_j\prod_{\omega_j=0}(1-p_j)\right)^{1/2}
       V_+ U(aL)/n_h .
\]
Here \(n_h\) is as in~\eqref{eq:matrix}. Restrict the domain to the
hard spectral subspace and complete the family by
\((I-\sum_\omega T_\omega^*T_\omega)^{1/2}\), a separate outcome with
no hits. This is possible because the multipliers before the square
root sum to one.

For the event \(\omega_j=1\) the other bits sum out. By
\eqref{eq:compression} its probability is
\begin{equation}\label{eq:outcomes}
 \sum_{\omega_j=1}\|T_\omega w_h(r)\|^2
  =N\int_{a+(j-1)/N}^{a+j/N}
   \langle w_h(r+t),A_h(F)w_h(r+t)\rangle\,dt+o(1)
\end{equation}
uniformly for \(r\) in compact sets, at each fixed \(N\). The phase
of \(U(aL)\) cancels. We use no propagation estimate across the
distance from zero to \(a\). All forward readings start at \(a\).
We let \(N\to\infty\) sufficiently slowly that on the cell
containing \(t\) this probability differs from \(m_F(r+t)\) by
\(o(1)\), uniformly for \(t\in I\), \(r\in\{0\}\cup(-I)\).

We apply Lemma~\ref{lem:poisson} before passing to the limit. At \(r=-t\)
we group the outcomes according to the bit for the cell containing \(t\).
The grouping may depend on \(t\) since the divergence of the whole
fixed measurement bounds every such binary divergence pointwise.
The two probabilities converge to \(m_F(t)\) and \(m_F(0)\).
Fatou's lemma gives~\eqref{eq:info}.

For a Borel test, approximate in \(L^1(\mu_0+\int_I\mu_t\,dt)\)
by smooth functions in \([0,1]\). Pass to a subsequence giving
convergence of the readings almost everywhere in \(I\), and use
Fatou again.

To obtain the measure version, use a smooth partition of unity
\(F_1,\ldots,F_m\) in place of \(F,1-F\). With \(p_{j,i}\) the
cell reading for \(F_i\), use strings on \(m\) letters and the
multiplier \((\prod_j p_{j,\omega_j})^{1/2}\).
The extra outcome has mass \(o(1)\) uniformly on band vectors by
\eqref{eq:transport}, so assign it to the last letter. Grouping by
one letter gives convergence of the two probability vectors.
Lower semicontinuity bounds their limiting divergence from above
by the limit inferior of the grouped divergences. Apply Fatou,
then approximate any finite Borel partition
in the same \(L^1\) space by smooth partitions of unity, using
disjoint compact cores as in \sect{cost}. Finally take refining
finite partitions generating the Borel sets. Their divergences
increase to the supremum for each \(t\), since every finite partition
can be approximated in \(\mu_t+\mu_0\) measure by unions of their
atoms and divergence is lower semicontinuous. Monotone convergence
proves the assertion.

If \(\mu_0(E)=0\), taking \(F=\ind_E\) forces
\(\mu_t(E)=0\) almost everywhere, hence everywhere by continuity.
Starting instead at any fixed \(t_0\), with vectors \(w_h(t_0)\),
gives the reverse absolute continuity.
\end{proof}

\subsection{Entropy and the weight of high-entropy components}

To apply the translation estimate to entropy we need a test independent
of the invariant measure. We use the Borel function \(H:X_0\to[0,1]\) defined as follows. Where
\(N^{-1}\sum_{j=0}^{N-1}\delta_{g^jz}\) converges, take \(H(z)\)
to be the time-one entropy of its limit. Put zero elsewhere.
The limit map is Borel on its domain by a countable dense family
of tests. Entropy is Borel by computing it along refining finite
Borel partitions of vanishing mesh. The upper bound one follows
from the net estimate in \sect{packets}. Time-one ergodic
decomposition and its entropy formula give
\(\nu(H)=h_\nu(g^1)\) for every time-one invariant probability
\(\nu\). Moreover \(H\) is invariant under the entire flow, since
\(g^t\) transports empirical limits and commutes with \(g^1\).
Thus \(H=h_\nu(g^1)\) almost everywhere for every flow-ergodic
\(\nu\), even if \(g^1\) is not ergodic for \(\nu\).

Write \(y(t)=\mu_t(H)\). The complementary observations give
\[
 y(t)+y(t+1)\ge1\qquad(t\in\R).
\]
Indeed average \(\mu_s\) on \([t,t+u]\) and \([t+1,t+1+u]\)
with density \(1/(2u)\), \(0<u\le1\). For each fixed code,
\eqref{eq:paired} at \(s=t+1\) and~\eqref{eq:compare} give
mean cost at least \(1/2\). One may translate the initial vector
and take a separate capped diagonal for each code, leaving the
raw limits unchanged. Apply~\eqref{eq:approx} to this invariant
average and let \(u\downarrow0\), using total variation continuity.
In particular the mean of \(y\) is at least \(1/2\) on one of
\([0,1]\), \([-1,0]\).

We now weight the intervals of~\eqref{eq:info} so that each reading
near zero is paired with its two complementary readings. Put
\(z(t)=(y(t)+y(-t))/2\), \(x=y(0)\).
Average~\eqref{eq:info} for \(H\) on \([a,1+a]\) and its
reflection. Convexity gives
\[
 \int_a^{1+a}d(z(t)\Vert x)\,\frac{dt}{t^2}\le2\pi b .
\]
Mix these inequalities over \(0\le a\le1/2\) with distribution
function
\[
 F(t)=1-\frac{1-(t/(1-t))^2}{1+(t/(1+t))^2}
 \qquad(0\le t\le1/2).
\]
The quotient decreases from one to zero. The resulting weight
\(W\) is supported on \([0,3/2]\) and satisfies, for \(0<t<1/2\),
\[
 W(t)=\frac{F(t)}{t^2}
 =\frac1{(1-t)^2}+\frac{1-F(t)}{(1+t)^2}
 =W(1-t)+W(1+t).
\]
Its total mass is \(2\mathfrak p\), where
\[
 \mathfrak p=\int_0^{1/2} W(t)\,dt
 =1+\int_0^{1/2}\frac{1-2t}{(1-t)^2(1+2t+2t^2)}\,dt>\frac54 .
\]
Indeed the denominator is \(1-t^2-2t^3+2t^4<1\) in the interior.
Since \(z(t)+z(1\pm t)\ge1\), the weighted mean of \(z\) is at
least \(1/2\). For \(x<1/2\) Jensen's inequality therefore gives
\[
 2\pi b\ge2\mathfrak p\, d(1/2\Vert x)
 =\mathfrak p\log\frac{1}{4x(1-x)} .
\]
The resulting lower bound for \(x\) holds also for \(x\ge1/2\).
Together with \sect{spectral} we obtain
\begin{equation}\label{eq:allwidths}
 \mathcal H_M(b)\ge
 \max\left\{\tfrac12+G-\tfrac12 b^2,\ \tfrac12-2b^2/\pi^2,\
                \tfrac14 e^{-2\pi b/\mathfrak p}\right\}.
\end{equation}
The exponential term uses only the complementary observations.

Now use the strict gain. The average with density
\(\rho(t)=(2-|t|)_+/4\) has entropy at least \(1/2+G\), by
\eqref{eq:moving} at \(S=2\) centered at zero and~\eqref{eq:approx}.
Indeed its code cost is one fourth of the double integral on
\([-1,1]^2\). For \(E=\{H>u\}\), put
\[
 p=\int \rho(t)\mu_t(E)\,dt,\qquad
 p_0=\frac{1/2+G-u}{1-u}>0 .
\]
Then \(p\ge p_0\) since \(H\le1\). More generally, for any probability
density \(\rho\) and any Borel \(0\le F\le1\), Jensen and
\eqref{eq:info} imply
\begin{equation}\label{eq:transfer}
 d\left(\int\rho(t)m_F(t)\,dt\,\Big\Vert\,m_F(0)\right)
 \le 2\pi b\sum_{j\in\mathbb Z}
       \sup_{j\le t\le j+1}t^2\rho(t)
\end{equation}
when the sum is finite. For the triangular density the sum is
\(2(1/4+8/27)=59/54\). Since
\(d(p\Vert x)\ge p\log(p/x)-p\), we get
\[
 \mu_0(E)\ge p_0\exp\left(-1-\frac{59\pi b}{27p_0}\right).
\]
By the definition of \(H\) this is the claimed weight in
Theorem~\ref{thm:structure}. In particular, letting \(u\) increase
to \(1/2+G\) gives that entropy bound for an ergodic limit.

\subsection{Narrowing the window and testing open sets}

An ergodic limit cannot change under the translations just considered:
the translated limits are invariant and absolutely continuous with
respect to it. Frequency filtering lets us exploit this rigidity on
arbitrarily narrow subwindows.

For any fixed \(d>0\) take a nonzero real even
\(\chi\in C_c^\infty((-d,d))\). Filter \(v_R\) by
\(z_E=\chi(L(P-E))v_R\) and let
\[
 \rho_\chi(t)=\frac{|\widehat\chi(t)|^2}{\int_\R|\widehat\chi(s)|^2\,ds},
 \qquad \widehat\chi(t)=\int_\R e^{-itx}\chi(x)\,dx .
\]
The barycenter of the normalized filtered observations, with weights
proportional to \(\|z_E\|^2\,dE\), converges to
\(\bar\mu_\chi=\int\rho_\chi(t)\mu_t\,dt\). Indeed for any bounded
operator \(A\), vector-valued Plancherel in \(E\) gives
\begin{equation}\label{eq:plancherel}
 \frac{\int_\R\langle z_E,A z_E\rangle\,dE}
      {\int_\R\|z_E\|^2\,dE}
 =\int_\R\rho_\chi(t)\langle w_h(t),A w_h(t)\rangle\,dt .
\end{equation}
Each eigenfrequency contributes its translation phase. For a real
filter \(|\widehat\chi(-t)|=|\widehat\chi(t)|\).
The denominator on the left equals
\(\|\chi\|_2^2/L\). Apply dominated convergence on the right for
\(A=A_h(F)\). The identity holds for any normalized finite spectral sum, any
positive scaling in place of \(L\), and any nonzero real
\(L^2\) filter, by the same calculation (use the corresponding
translated vector on the right).

If \(\mu_0\) is ergodic, invariance and absolute continuity force
\(\mu_t=\mu_0\) for all \(t\), since the Radon--Nikodym derivative
is flow-invariant. For each fixed \(d\), choose a finite set of shifts \(\lambda_j\)
so that \(\sum_j|\chi(x-\lambda_j)|^2\) is bounded away from zero
on \([-b,b]\). On a subsequence some fixed
\(z=\chi(B-\lambda_j)v_R\) has norm bounded below. For any fixed
nonnegative smooth test \(F\) with smooth square root take
\(A=\operatorname{Op}_h(\psi\sqrt F)\), using the homogeneous
extension of \(F\). Fourier inversion and the triangle inequality give
\[
 \limsup_h\|Az\|
 \le (2\pi)^{-1}\int|\widehat\chi(t)|\sqrt{\mu_t(F)}\,dt
 = (2\pi)^{-1}\|\widehat\chi\|_1\sqrt{\mu_0(F)} .
\]
Here \(\|Aw_h(t)\|^2\to\mu_t(F)\), and we use dominated
convergence. Thus any normalized limit of these filtered vectors
is dominated by a constant times \(\mu_0\), by approximation of
nonnegative continuous functions by smooth squares. It is invariant,
so equals \(\mu_0\). The center is \(E=R+\lambda_j/L\).
For \(d\downarrow0\) choose a diagonal sequence. Its new centers
satisfy \(|E-R|\le(b+d)/L\), and its radii are at most
\(d/L=o(1/\log E)\). The change from \(1/R\) to \(1/E\) preserves
the limits by smooth calculus. Applying Theorem~\ref{thm:entropy}
to this sequence gives \(H(\mu_0)\ge6/11\) by ergodicity.
Conversely every such narrow sequence
eventually fits each fixed positive scaled width.

For the support assertion let \(M\) be connected and choose a nonzero
smooth symbol \(a\) near the shell whose restriction is supported
in \(O\), with \(|a|\le1\) and \(a|_{X_0}\not\equiv0\).
By \cite[Theorem~2]{DJ} there is a constant \(C\) such that
\[
 \|z\|\le C\|\operatorname{Op}_h(a)z\|
     +C(L/h)\|(-h^2\Delta_g-1)z\| .
\]
We take \(a\) compactly supported away from the zero section.
For a nonorientable surface one can also apply the estimate to the
normalized lift and the pulled-back symbol on the orientation double
cover, using a lifted quantization up to an absorbable \(O(h)\) error.
We apply the estimate at \(h=1/E\), with \(L=\log E\), to each \(z_E\). Its scaled residual
is at most \((2+o(1))d\|z_E\|\), uniformly for the contributing
centers as \(R\to\infty\) at fixed \(b\).
Thus a choice of \(d>0\) with \(3Cd<1/2\) absorbs the residual independently of \(b\).
Replacing \(1/E\) by \(1/R\) in the test costs \(o(1)\) in operator
norm uniformly. The principal symbol of the adjoint product on
the shell is \(F=|a|^2|_{X_0}\le\ind_O\). Consequently
\(\bar\mu_\chi(F)\ge(2C)^{-2}\) by~\eqref{eq:plancherel}.
The sum in~\eqref{eq:transfer} is finite for \(\rho_\chi\) by rapid
decay. The same binary inequality as above proves
\(\mu_0(O)\ge c_O e^{-C_O b}\). This completes
Theorem~\ref{thm:structure}.

\subsection{A finite interpolation alternative}

For comparison, there is an elementary way to use the same joint
readings without the half-plane estimate. It gives a finite bound
in terms of the number of samples. Suppose \(m_F\) has mean at
least \(1/2\) on one of \([0,1]\), \([-1,0]\). On that interval
choose \(N\) equally spaced points, one per cell, with a common
interior offset giving mean at least \(1/2\) on the grid. Such an
offset exists by averaging. In \eqref{eq:outcomes} take shrinking
intervals about these points, normalizing by their lengths, and
let \(h\to0\) before shrinking them. Thus the limiting probabilities
at \(r=0,-t_j\) are \(m_F(t_j),m_F(0)\), respectively. The same
conclusion for a Borel \(F\) follows by smooth approximation in
\(L^1\) of the sum of these finitely many measures, using the original
grid. In the next estimates it suffices to allow vanishing errors
in these probabilities.

For \(1\le n<N/2\), strings with at least \(n\) hits have limiting
lower mass at least \(1/2-n/N\). For each such string interpolate
\(T_\omega w_h\) at the negatives of its first \(n\) hit times.
The coefficient of the \(k\)-th node is bounded by
\(N^{n-1}/((k-1)!(n-k)!)\) since the distances to zero are at most
one and the spacings are at least \(1/N\). For fixed \(k\), grouping
strings by that node bounds the sum of the squared norms there by
\(N(m_F(0)+o(1))\), by the hit marginals. The remainder at zero is
bounded by \(\sup_r\|T_\omega w_h^{(n)}(r)\|/n!\) on the interval
joining the opposite nodes to zero, by testing against a norming
real functional. On this common unit interval use
\(\sup\|z\|^2\le2\|z(0)\|^2+2\int\|z'\|^2\).
Sum over strings using completeness and \(\|B\|\le b\). The direct
sum triangle inequality gives
\begin{equation}\label{eq:interpolation}
 \sqrt{1/2-n/N}
 \le A\sqrt{Nm_F(0)}+\sqrt{2(1+b^2)}\,b^n/n!,
 \qquad A=\frac{(2N)^{n-1}}{(n-1)!}.
\end{equation}
For \(F=H\), take \(n=\lceil4(1+b)\rceil,\ N=8n\).
The remainder is at most
\(\sqrt2(n/4)(e/4)^n e^{-4}\le\sqrt2/256\) by
\(n!\ge(n/e)^n\) and \(b\le(n-4)/4\).
This gives \(h_{\mu_0}(g^1)\ge1/(4NA^2)\).
Here \(A\le64^{n-1}\) and \(N\le2^{n+1}\), so this already implies
the lower bound \(2^{-57(1+b)}\). Estimate~\eqref{eq:allwidths}
is stronger. All these estimates use hard support. A bounded
scaled first-order residual alone gives neither the exponential type in
Lemma~\ref{lem:poisson} nor the higher derivatives used in
\eqref{eq:interpolation}.

\section{Orbit packets and the two sharp thresholds}\label{sec:packets}

We construct many orthogonal states that follow one orbit for slightly
less than one logarithmic time, with the estimate uniform on their span.
The same states serve two purposes. Translating their observation interval
gives the obstruction for Theorem~\ref{thm:centers}. Filtering them and
selecting the frequency center proves the upper bound in
Theorem~\ref{thm:windows}.

\subsection{A code of small cost along one orbit}

Let \(\gamma\) be an oriented simple closed geodesic of primitive length \(l_0\), writing
\(\gamma\) also for its invariant probability. One can use a shortest noncontractible closed
geodesic. A self-intersection would split off a shorter noncontractible loop. An embedded
one-sided geodesic is allowed.

On the part of a packet's trajectory that follows the orbit we want to
pay almost nothing. Elsewhere we can afford the full entropy rate, but
no more. For any \(\epsilon>0\) there is a \emph{single fixed} code of the form~\eqref{eq:code} with
\begin{equation*}\tag{O1}\label{eq:orbitcost}
 \begin{aligned}
 \int_J a(g^t z)\,dt&\le(1+\epsilon)|J|+C &&(z\in X_0),\\
 \int_J a(g^t z)\,dt&\le\epsilon |J|+C &&(z\in\gamma).
 \end{aligned}
\end{equation*}
These are estimates for every physical interval \(J\), with \(C\) independent of it.

To see this, partition the base by successive differences of small balls with radii below the
injectivity radius. Refine on \(X_0\) by the two base positions at times 0 and a fixed
\(0<t_0<\operatorname{inj}(M)\). The two positions determine the unit vector continuously on
their compact image, so the resulting partition has arbitrarily small diameter. Every ray
spends zero Lebesgue time on its boundaries, since a geodesic cannot follow a small circle
and a fixed lifted circle meets a geodesic in at most two points. During any unit time the
occupation of shrinking neighborhoods of the boundary tends uniformly to zero. Otherwise take
a converging subsequence of initial points and use dominated convergence away from the
limiting null set. Retaining disjoint closed cores gives smooth probabilities \(p_i\)
subordinate to small enlargements of these cells and agreeing with their indicators
outside such a neighborhood. For \(e(z)=-\sum p_i(z)\log p_i(z)\), with
\(0\log0=0\), we can therefore arrange
\(\sup_z\int_0^1e(g^t z)dt<\epsilon/4\)
since the number of symbols \(m\) was fixed before the neighborhood was chosen.

For sufficiently small fixed \(\rho\), a net tracing every orbit for \(0\le t\le k\) within
\(\rho\) has size at most \(C_\rho e^k\). In finitely many lifted charts use initial point
mesh \(c\rho\) and forward endpoint mesh \(c\rho e^{-k}\). At fixed endpoint initial position
errors stay bounded multiples of their original size, as seen by sending that endpoint to
infinity. Endpoint derivatives are \(O(e^t)\) in the unit frame. On the closed orbit a net of
bounded size suffices by phase shift. We first fix \(\zeta>0\) with \(\log(1+m\zeta)<\epsilon/4\),
then make \(\rho\) small enough that each \(p_i\) varies by at most \(\zeta\) at that distance.
For each net point \(y\) use the word probability
\[
 \pi_w(y)=\prod_{j=0}^{k-1}
    \frac{p_{w_j}(g^j y)+\zeta}{1+m\zeta}.
\]
Giving the two nets equal weight and averaging uniformly within each
produces one law for both estimates. For a ray traced by a point of the net of
size \(N\) this law dominates its word probability under the actual \(p_i\)'s divided by
\(2N(1+m\zeta)^k\). Taking cross entropy gives
\[
 a(z)\le k^{-1}\log(2N)+\log(1+m\zeta)
    +k^{-1}\sum_{j=0}^{k-1}e(g^j z).
\]
For large \(k\), integration on \(J\) gives~\eqref{eq:orbitcost} by the
unit-interval bound, with a bounded remainder. In particular \(\gamma(a)\le\epsilon\). The
first net has size \(O_\rho(e^k)\) for each
fixed small \(\rho\), giving topological entropy at most one.
The variational principle for the continuous time-one map on the
compact unit bundle therefore bounds each invariant entropy by one.

\subsection{Uniform localization on a packet subspace}

\begin{proposition}[Packet subspaces]\label{prop:packets}
Let
\[
 \beta>1/2,\qquad \alpha>0,\qquad w=\alpha+\beta<1,\qquad
    J_*=[-\beta,\alpha].
\]
Let \([p_R-d_R,p_R+d_R]\subset[R-1,R+1]\) with
\(Ld_R\to\infty\). For all large \(R\) there is a subspace
\(\mathcal V_R\) of this exact band of dimension \(\gtrsim R^{1-w}\) such that, uniformly for its unit vectors
\(v\) and intervals \(I\subset J_*\),
\begin{equation*}\tag{O2}\label{eq:localization}
 \left\|\int_I U(sL)^*A_h(F)U(sL)v\,ds-|I|\gamma(F)v\right\|
    \longrightarrow0
\end{equation*}
for each fixed smooth test \(F\). Every sequence of such unit vectors
has semiclassical limit \(\gamma\) at time zero.
\end{proposition}

\begin{proof}
The transverse spacing and the longitudinal length play different
roles. The spacing gives enough disjoint translates for a growing
subspace. A longitudinal cutoff of length \(o(L)\)
can still resolve the prescribed band. Write
\[
 T=\sqrt{L/d_R},\qquad T/L\to0,\qquad Td_R\to\infty .
\]
Lift \(\gamma\) to the downward vertical axis, with horizontal
coordinate \(u\) and log height \(x\). Write \(p=p_R\),
\(\widetilde h=1/p\), \(\omega=h^{1-\beta}\). For real unit
\(L^2\) functions \(g,\varphi\in C_c^\infty((-1,1))\) put
\(g_T(x)=T^{-1/2}g(x/T)\). In the transverse interval
\([h^\alpha,(1+\rho)h^\alpha]\) with fixed \(1+\rho<e^{l_0}\), centers \(u_i\)
at spacing \(3\omega\) with a margin \(\omega\) give \(\asymp R^{1-w}\) packets.
They are the projections to the surface of the functions
\begin{equation*}\tag{O3}\label{eq:packet}
 w_i(u,e^x)=e^{x/2-ipx}g_T(x)\omega^{-1/2}
    \varphi((u-u_i)/\omega).
\end{equation*}
Their support union projects injectively for large \(R\).
Indeed the distance to the axis is at most
\(C h^\alpha e^T=o(1)\), by the horizontal path at fixed height.
An embedded tubular neighborhood of the simple geodesic separates
different lifted axes. The only possible overlaps therefore come
from the stabilizer of this axis. Its nonidentity elements scale
\(u\) by a factor of absolute value \(e^{ml_0}\) for some nonzero
integer \(m\), possibly with reflection. An isometry reversing
the axis direction would fix a point of it. The chosen transverse
interval misses all these images, also for a one-sided orbit.
Thus~\eqref{eq:packet} are orthonormal since \(dz_g=e^{-x}du\,dx\).

For \(\widetilde D=(\widetilde h^2P^2-1)/(2\widetilde h)\), conjugation by \(e^{x/2-ipx}\) gives
\[
 i\partial_x-\tfrac{\widetilde h}{2}\partial_x^2+
    \tfrac{\widetilde h}{8}-\tfrac{\widetilde h}{2}e^{2x}\partial_u^2 .
\]
The last term has norm \(O(h^{2\beta-1}e^{2T})\) on each
packet. By disjointness of the residuals, for every raw unit
combination \(w'\),
\[
 \|(P-p)w'\|\le2\|\widetilde D w'\|
 \le C(T^{-1}+h+h^{2\beta-1}e^{2T})=o(d_R).
\]
Here \(e^T=h^{-o(1)}\), \(2\beta>1\) and \(Ld_R\to\infty\).
In particular \(\|(P-R)w'\|\) is bounded.

For time zero the raw limits are invariant since the frequency
residual about \(p\) tends to zero. They lie over the closed geodesic
and have the specified orientation. Indeed \(\partial_x\) at fixed
\(u\) is a unit vector field invariant under the stabilizer, hence
defined in the tube. There
\(\|(-ih\partial_x+hp)w'\|=O(h)\) uniformly by differentiation.
On the unit shell the equation \(\xi(\partial_x)=-1\) determines
the downward covector. The only flow-invariant probability there
over the axis is \(\gamma\).

For integrated observations, first restrict the data of the entire
combination to \(|\lambda-1|\le hL\) by~\eqref{eq:transport}.
Subdivide in \(x\) with a bounded-overlap smooth partition into
\(O(1+T)\) pieces with \(x-ml_0\) in a fixed compact interval,
using translates of one partition function. Move each piece back
by the axial deck transformation, so the new coordinates are
\(x-ml_0\) and \(\pm e^{-ml_0}u\). The new widths
\(\omega_m=e^{-ml_0}\omega=h^{1-\beta+o(1)}\) and centers of
size \(h^{\alpha+o(1)}\) obey these estimates uniformly since
\(|m|=O(1+T)\). The oscillation in log height changes only by
a constant phase, and \(e^{ml_0/2}\omega^{-1/2}=\omega_m^{-1/2}\)
gives the transverse normalization. In this compact region use a
fixed finite set of overlapping lifts of the patches in
\eqref{eq:transform}. We claim concentration of the forward data
within \(h^{\alpha-\eta}\) of zero and of the backward data within
\(h^{\beta-\eta}\) of infinity in the respective axial charts,
for \(0<\eta<\min(\alpha,\beta)\). In each data chart take the
union of the corresponding neighborhoods from these finitely
many lifts.

At an excluded forward endpoint in the chart near zero the absolute horizontal phase
derivative in the integral~\eqref{eq:transform} is comparable to \(|u-b|\asymp|b|\), by the
explicit \(B_b\). At an excluded backward endpoint in the infinity chart it is comparable to
\(|b|\), and higher horizontal derivatives of \(B_b\) there are \(O_j(|b|)\). After rescaling
by \(\omega_m\), integration by parts gains a factor bounded by
\[
 C\frac{h}{\omega_m|b|}
 \le\begin{cases}
    h^{\beta-\alpha+\eta+o(1)} &\text{forward},\\
    h^{\eta+o(1)} &\text{backward}.
 \end{cases}
\]
In the finite chart \(\omega_m/|e^{-ml_0}u_i|=O(h^{1-w})\to0\).
The infinity chart uses the derivative bounds just given. Away from
the appropriate chart the full spatial gradient is separated from
zero by uniqueness of the endpoint for the limiting vertical
covector, giving \(O(h/\omega_m)\) per step. The fixed cutoffs and
translated \(g_T\) have bounded derivatives. Taking enough steps
absorbs the transform prefactor, the transverse normalization,
\(O(1+T)\) pieces and the factor \(\sqrt{\#\{i\}}\) from a unit
combination. This gives an \(o(1)\) error in data norm.

Shorten \(J_*\) at both ends by \(\sigma>\eta\). The
deviations from the axis for geodesics issued from a fixed point on it are
\(O(h^{\alpha-\eta}e^{sL})\) forward and \(O(h^{\beta-\eta}e^{|s|L})\) backward. Changing
base point at fixed endpoint costs \(O(1/L)\) for the normalized integrated tests by the
vertical-coordinate argument in \sect{measure}. By periodicity the integrated reading of
\(F\) on the retained data is \(|I|\gamma(F)+O(h^{\sigma-\eta}+1/L)\)
uniformly. Split at zero and apply~\eqref{eq:transport}
and~\eqref{eq:compression}. The transform preserves the norm up to
\(o(1)\) on the resulting vectors, so the scalar estimate on data
gives~\eqref{eq:localization} in vector norm on the raw span after
letting the deleted end lengths tend to zero.

Finally the spectral projection onto the prescribed band changes
each raw unit vector by at most \(\|(P-p)w'\|/d_R=o(1)\).
Its image therefore has the same dimension and retains all the
uniform conclusions by boundedness of the tests.
\end{proof}

\subsection{The obstruction for short center spans}

Let \(s_*=(\alpha-\beta)/2\), the midpoint of \(J_*\). Translate the entire packet subspace
by \(U(s_* L)\), obtaining \(\mathcal W_R\). Here we take
\([R,R+1]\), though the argument works on every band in
Proposition~\ref{prop:packets}. For every \(|s|\le1/2\), the interval
\([s_*+s-1,s_*+s+1]\) contains \(J_*\). Apply~\eqref{eq:localization}
with~\eqref{eq:orbitcost} there. On the portions outside \(J_*\), the upper bound per unit of
scaled length is \(1+\epsilon\) up to an \(o(1)\) integrated error. To see this for any
interval of length at most one translate the vector to its initial time and
use~\eqref{eq:transport}, \eqref{eq:compression} and~\eqref{eq:orbitcost} on each ray. Divide
longer intervals into a bounded number of such pieces. Thus
\begin{equation*}\tag{O4}\label{eq:short}
 \begin{aligned}
 &\sup_{\substack{v\in\mathcal W_R,\ \|v\|=1\\ |s|\le1/2}}
 \langle U(sL)v,H_R(a)U(sL)v\rangle\\
 &\qquad\le \epsilon w+(1+\epsilon)(2-w)-1+o(1)
 =1-w+2\epsilon+o(1).
 \end{aligned}
\end{equation*}
For every \(\eta>0\) we may first take \(w<1\) close enough to 1 and then fix \(\epsilon\)
and the code so this is \(<\eta\) eventually. On \([R,R+1]\), for
each fixed \(0<S\le1\) the infimum over fixed codes of the limit
inferior in~\eqref{eq:moving} is therefore zero, by~\eqref{eq:trace}
and translation. The code may depend on \(\eta\), and
\(\dim\mathcal W_R\gtrsim R^{1-w}\).
This proves the zero assertion of Theorem~\ref{thm:centers}.

To bound \(\Phi_M(S)\) when \(1<S\le2\), take \(|s|\le S/2\).
The portion of \(J_*\) missed by the observation has length
\((|s|-1+w/2)_+\). Apply~\eqref{eq:localization} on the intersection.
Since the two upper rates differ by one, the bound in
\eqref{eq:short} increases by just the missed length. Averaging gives
\[
 \Phi_M(S)\le 1-w+2\epsilon+\frac{(S-2+w)_+^2}{4S}.
\]
Taking \(w\uparrow1\) and \(\epsilon\downarrow0\) after the frequency
limit gives the upper bound in Theorem~\ref{thm:centers}.

\paragraph{A lower bound for the two-factor trace.}
The same packet obstructs a small return at any single time of
absolute value at most \(L\). For any unitary \(V\) on the band, let
\(b_0=\|Z_R^{1/2}VZ_R^{1/2}\|\). Then \(V^*Z_R V\le b_0^2 Z_R^{-1}\). Taking the
operator-monotone logarithm and evaluating at a unit vector \(v\) gives
\begin{equation*}\tag{O5}\label{eq:return}
 \|Z_R^{1/2}VZ_R^{1/2}\|_{\HS}^2
 \ \ge\ b_0^2\ \ge
 R^{-\langle v,H_Rv\rangle-\langle Vv,H_RVv\rangle}.
\end{equation*}
For \(|t|\le L\) use the same packet at centers \(-t/(2L)\) and \(t/(2L)\)
in~\eqref{eq:short}. For any \(\eta>0\) a fixed code gives
\[
 \Tr(Z_R U(t)Z_R U(-t))\ge R^{-\eta}
    \qquad(|t|\le L)
\]
for all large \(R\), choosing the bound in~\eqref{eq:short} below \(\eta/2\).

In particular a power saving for this trace at \(|t|\le L\) cannot
hold uniformly over codes. For an eigenfunction limit of entropy at
most \(1/2+\delta\), \eqref{eq:approx} gives a code with mean \(H_R\) at most
\(2\delta+2\varepsilon+o(1)\) on the defining subsequence. The
corresponding exponent loss in~\eqref{eq:return} is at most \(4\delta+4\varepsilon+o(1)\),
since the same expectation occurs twice.

\subsection{Filtering the packet and choosing the window}

Fix \(b>0\) and a bounded real nonzero \(L^2\) filter \(\chi\)
supported in \([-b,b]\). In \eqref{eq:plancherel} we now average
the frequency center of a filtered packet. We claim that some
limiting probability satisfies
\begin{equation}\label{eq:upper}
 \mathcal H_M(b)\le h_\mu(g^1)\le1-\mu(\gamma)\le
 \frac{\int_{|s|\ge1/2}|\widehat\chi(s)|^2\,ds}
      {\int_{\R}|\widehat\chi(s)|^2\,ds}.
\end{equation}
The choice of center comes after filtering, so we use \(L'=\log(R+1)\).
For \(0<T<1/2\) the choices \(\beta=3/5\) and
\(\max(2T,\beta)<w<1\) in Proposition~\ref{prop:packets} place the
whole test interval inside the time of localization.
Let \(z_R\) be any unit vector in the centered packet space
\(\mathcal W_R\). Since \(L'/L\to1\), for every fixed smooth \(F\)
vanishing on the oriented orbit, \eqref{eq:localization} gives
\begin{equation*}\tag{O6}\label{eq:inside}
 \int_{-T}^{T}\langle U(sL')z_R,A_h(F)U(sL')z_R\rangle\,ds\to0 .
\end{equation*}
To estimate mass off the orbit, let smooth \(0\le F_j\le1\) increase to
\(\ind_{X_0\setminus\gamma}\), each vanishing near \(\gamma\). We use a positive
quantization \(A_j\) with \(0\le A_j\le I\),
equal to \(A_h(F_j)+o(1)\) in norm for fixed \(j\). For example use squared smooth cutoffs of
the distance in an embedded tube with a smooth constant extension. Quantize their square
roots with radial cutoff \(\psi\), take adjoint products and divide by the larger of one and
their norm. The smooth calculus gives the desired principal symbol and norm comparison. The
same comparisons hold if the central frequency is changed by a bounded amount.

Put \(z_E=\chi(L'(P-E))z_R\). Formula~\eqref{eq:plancherel}
with \(A=A_j\) bounds the mean normalized reading by
\(\int_{|s|\ge T}\rho_\chi(s)\,ds+o(1)\). The inner contribution
tends to zero by positivity, \eqref{eq:inside} and boundedness of
\(\widehat\chi\), since \(\chi\in L^1\). Some nonzero output therefore
has reading at most this bound up to an arbitrarily small tolerance.
We project its center \(E\) onto \([R,R+1]\) without changing the vector.
All its frequencies belong to this band, so their distances to the
new center \(E'\) can only decrease. They are at most
\(b/L'\le b/\log E'\).

We let \(T\uparrow1/2\) and \(j\to\infty\) on a diagonal, taking \(R\)
large enough at each step that the error tends to zero and
\(A_i\le A_j+o(1)\) for the first \(j\) tests by smooth symbol
comparison. The change of scale to \(1/E'\) is harmless for each
fixed test. In any subsequential limit, monotone convergence gives
the asserted bound for \(1-\mu(\gamma)\). Entropy affinity gives
\(h_\mu(g^1)\le1-\mu(\gamma)\), since the orbit has entropy zero
and the remaining invariant probability, when present, has entropy
at most one. This proves~\eqref{eq:upper}.

Optimizing~\eqref{eq:upper} is the classical concentration problem
of Slepian and Pollak~\cite{SP}. Let \(\Lambda(c)\) be the largest
eigenvalue on \(L^2([-1,1])\) of the kernel
\(\sin(c(u-v))/(\pi(u-v))\), defined by continuity on the diagonal.
Plancherel and \(x=bu\) identify the fraction of the Fourier mass
in \([-1/2,1/2]\) with its Rayleigh quotient at \(c=b/2\).
This positive compact operator has a real continuous top eigenfunction.
Thus \(\mathcal H_M(b)\le1-\Lambda(b/2)\). We give elementary
bounds without using eigenvalue asymptotics.

For example, the convolution of \(n=\lfloor b/5\rfloor\) uniform
densities on \([-5,5]\), \(b\ge5\), has Fourier transform
\((\sin(5s)/(5s))^n\). The unnormalized tail even for \(|s|\ge2/5\)
is at most \(4\cdot4^{-n}/(5(2n-1))\) by direct integration.
On \(|5s|\le1/\sqrt n\) the squared transform is at least
\((1-1/(6n))^{2n}\ge2/3\), giving
\begin{equation*}\tag{O7}\label{eq:tail}
 1-\mu(\gamma)\le \frac{3\sqrt n}{2n-1}\,4^{-n}\le3\cdot4^{-n}.
\end{equation*}

For \(b(R)\to\infty\) we can prescribe the centers from the outset.
With \(p_R=R\) and \(d_R=\min(b(R),\sqrt L)/L\), the time-zero assertion
of Proposition~\ref{prop:packets} applies directly.
This also gives a subspace of dimension \(\gtrsim R^{1-w}\)
with the same limit and with radii tending to zero.

\paragraph{A filter with a smaller tail.}
The logarithmic loss from estimating the tail of a single
Kaiser--Bessel window can be removed by taking a difference.
For any \(b>0\) write
\[
 \chi_b(x)=\frac{1}{2\pi}\int_0^{2\pi}
 \exp\!\bigl(\tfrac12\sqrt{b^2-x^2}\cos\theta\bigr)\,d\theta
 \quad (|x|\le b),
\]
extended by zero. On the sphere of radius \(b\) in \(\mathbb R^3\),
the first coordinate \(x\) and polar angle about that axis give
area element \(b\,dx\,d\theta\). For real \(v\), rotation of the
axis gives \(\int e^{v\cdot X}\,dS(X)=4\pi b\sinh(b|v|)/|v|\).
The power series in \(v\cdot v\) extends the formula to complex
vectors. Taking \(v=(-is,1/2,0)\) and dividing by \(2\pi b\) gives
\[
 \widehat\chi_b(s)=2\sinh(bk)/k,\qquad k^2=1/4-s^2 ,
\]
with the continuous value at \(k=0\).
For \(b\ge2\) take \(\chi=(\chi_b-\chi_{b-2})/4\), with \(\chi_0=0\) almost
everywhere. Its transform is
\[
 \widehat\chi(s)=\cosh((b-1)k)\,\frac{\sinh k}{k}.
\]
For \(|s|\ge1/2\) put \(u=\sqrt{s^2-1/4}\). The tail integral is at most
\(2\int_0^\infty(\sin u/u)^2\,du=\pi\), since \(ds/du\le1\)
on the positive half and the cosine factor is bounded by one.
For \(|s|\le1/(2\sqrt{b-1})\), take \(k\ge0\). Then
\(k\ge1/2-2s^2\), so
\[
 |\widehat\chi(s)|^2\ge\tfrac14 e^{b-1}
                    (1-4(b-1)s^2).
\]
Integration gives a denominator of at least
\(e^{b-1}/(6\sqrt{b-1})\). This proves the upper bound
\(6\pi e\sqrt{b-1}\,e^{-b}\) and completes
Theorem~\ref{thm:windows}. In particular, for any nonempty open set disjoint
from the chosen orbit, exponential dependence on \(b\) in the
support estimate is necessary up to constants in the exponent.

\section{The joint dependence on span and bandwidth}\label{sec:joint}

A packet in the unit band can hide the excess cost just outside the
observation interval. In a narrow band the excess cannot rise arbitrarily
fast at the edge. To quantify this restriction we apply the translation
estimate to the excess itself rather than to the two readings separately.

\subsection{Positive measurements of the excess}

The lower bound works on any band \(J_R\subset[R-1,R+1]\) of
radius at most \(b/L\) about \(p_R\). Fix the code and use a slow
diagonal of capped tests \(F\) as in \sect{paths}, with errors
uniform over the entire unit sphere of the subband. For a sequence
of unit vectors in \(J_R\) take a locally uniform limit \(m\) of
\(m_h\) on the line. This is possible since the compression of
\(A_h(F)\) has norm at most \(1+o(1)\) and the generator \(L(P-p_R)\)
on this subspace has norm at most \(b\). For
\[
 f(t)=m(t-1/2)+m(t+1/2)-1
\]
we have \(0\le f\le1\). For the lower bound we apply~\eqref{eq:paired} at
\(s=t+1/2\), translating the starting vector if necessary. After division by
\(u>0\), continuity gives the assertion as \(u\downarrow0\).

On the subband consider the compression of
\[
 \sum_{\pm}U(\pm L/2)^* A_h(F) U(\pm L/2)-I .
\]
A negative eigenvalue bounded away from zero would give a sequence
of eigenvectors on this same diagonal contradicting \(f(0)\ge0\). The upper bound is
\(1+o(1)\). Clip the spectrum of the compression to \([0,1]\),
obtaining \(Q_h\) at norm cost \(o(1)\). Its expectation on a
translate tends to \(f(t)\). Apply~\eqref{eq:poisson} to
\(Q_h^{1/2},(I-Q_h)^{1/2}\) on the subband with initial translate
\(t_0\). Fatou gives, for each \(t_0\),
\begin{equation}\label{eq:excessinfo}
 \int_\R d(f(t_0)\Vert f(t))\,\frac{dt}{(t-t_0)^2}\le2\pi b .
\end{equation}

Center the span at zero by conjugation. The limiting capped excess is
\[
 Z(S)=\int k_S(t)f(t)\,dt,\qquad
 k_S(t)=\min\left(1,\frac1S,\frac{((1+S)/2-|t|)_+}{S}\right)
\]
for \(S>0\), with \(k_0=\ind_{[-1/2,1/2]}\).
Indeed the inner excess at \(s\) equals
\(\int_{s-1/2}^{s+1/2}f(t)\,dt\), so \(k_S\) is the convolution
of the two uniform densities. By~\eqref{eq:compare}, \(Z(S)\) is a
lower bound for the corresponding limiting raw excess.

Suppose \(0\le S\le1\) and put \(r=\max(1-S,(1+b)^{-1})\).
By~\eqref{eq:gain}, \(Z(1+r)\ge2Gr^2\). On \(|t|\le1-r\)
we have \(k_{1+r}\le3k_S\), since \(k_S\ge (1-|t|)/2\) there.
If \(Z(S)<Gr^2/3\), the remaining strips
\(1-r\le |t|\le1+r/2\) contribute at least \(Gr^2\).
They have total length \(3r\) and \(k_{1+r}\le3r/2\) on them.
Some point \(t_0\) there has \(f(t_0)\ge p_*=G/6\).

On the same side of zero take the interval \(J\) with
\(1-r\le |t|\le1-3r/4\), choosing either side if \(t_0=0\). Here \(k_S\ge r/4\),
\(|J|=r/4\), and \(|t-t_0|\le2r\).
By~\eqref{eq:excessinfo} and Jensen, the divergence from
\(f(t_0)\) to the mean of \(f\) on \(J\) is at most \(32\pi br\).
As in~\eqref{eq:transfer} this gives
\[
 Z(S)\ge \frac{r^2 p_*}{16}\exp(-1-32\pi br/p_*).
\]
This bound also holds when \(Z(S)\ge Gr^2/3\).
The desired dependence below the transition follows from \(br\le1+b(1-S)\).
For \(1\le S\le2\), the comparison \(k_S\ge k_1/2\) retains the gain at
span one, while the moving-center estimate supplies the quadratic gain.
Taking minimizing sequences proves the lower estimate. In particular
if \(c_b>0\) is the bound at \(S=0\), then~\eqref{eq:exponential}
holds for \(Z_J\) at every fixed \(b\) with exponent \(c_b/2\)
in place of \(G\). The compression still precedes exponentiation.

\subsection{Averaging filtered packets}

For \(b>0\) use the centered unit-band packets and the code of
\eqref{eq:orbitcost}. For any real \(s\), their raw excess at center
\(s\) is bounded above by
\[
 1-w+2\epsilon+(|s|-1/2)_++o(1).
\]
Indeed, the missed length of \(J_*\) is at most
\((|s|-1+w/2)_+\) even when the intervals are disjoint. The
estimate outside \(J_*\) is uniform under translation as in
\eqref{eq:short}. Average over the span translated by \(t\).
For a uniform \(s\) on \([-S/2,S/2]\), interpreted as zero at \(S=0\),
\[
 \mathbb E_s (|s+t|-1/2)_+
 \le 4\big(x^2+t^2\big)\ind_{\{|t|\ge y/2\}} .
\]
For \(S\ge1/2\) integrate the two positive parts, bounding their
sum by \(\sum_\pm((S-1)/2\pm t)_+^2/(2S)\).
For \(S<1/2\) a nonzero contribution requires \(|t|\ge1/4\)
and is at most \(|t|\).

Apply~\eqref{eq:plancherel} to the span average of \(D_R(a)\)
on the unit band, with the filter and center selection of
\sect{packets}. The translation variable in the bound above is
\(tL'/L\), which tends to \(t\). The readings are uniformly
bounded for each code. On replacing \(R\) by the selected center
\(E'\in[R,R+1]\), the smooth observable changes by \(o(1)\) in norm.
The change of logarithmic time is \(o(1)\) on bounded scaled
intervals, and \(P-R\) has norm at most one on the original band,
so the conjugations also change the readings by \(o(1)\).
Compression to the new band preserves the quadratic form on the
selected vector. Letting \(w\uparrow1\) and \(\epsilon\downarrow0\)
after the frequency limit gives
\[
 \Phi_{M,b}(S)\le4x^2+4\int_{|t|\ge y/2}t^2\rho_\chi(t)\,dt .
\]

At and above the transition one can keep the leading coefficient
from the unit band. The positive-part estimate before integration
in \(t\) gives, for \(1\le S\le2\),
\[
 \mathbb E_s (|s+t|-1/2)_+
 \le \frac{(S-1)^2}{4S}+\frac{t^2}{S},
\]
and at \(S=1\) the upper bound improves to \(t^2/2\).
The filter \(\chi(u)=\cos(\pi u/(2b))\) on \([-b,b]\), extended by zero,
vanishes at both endpoints, so Plancherel gives
\(\int t^2\rho_\chi(t)\,dt=\|\chi'\|_2^2/\|\chi\|_2^2=\pi^2/(4b^2)\).
Consequently
\[
 \Phi_{M,b}(1)\le\frac{\pi^2}{8b^2},\qquad
 \Phi_{M,b}(S)\le\frac{(S-1)^2}{4S}+\frac{\pi^2}{4Sb^2}
       \quad(1<S\le2).
\]

For \(b\ge1\) use the convolution of two uniform probability densities
on \([-b/4,b/4]\) and, if \(n=\lfloor by/8\rfloor\ge1\), a further
\(n\) uniform densities on \([-b/(2n),b/(2n)]\). The support lies
in \([-b,b]\). With \(\operatorname{sinc} u=\sin(u)/u\) extended at
zero, this gives
\[
 \widehat\chi(t)=\operatorname{sinc}^2(bt/4)
                  \operatorname{sinc}^n(bt/(2n)),
\]
omitting the last factor at \(n=0\).
On \(|t|\le1/b\) both factors are bounded below by positive absolute
constants by \(\operatorname{sinc} u\ge1-u^2/6\) there and
Bernoulli's inequality. On the tail the squared last factor is at
most \(4^{-n}\), since \(by/(4n)\ge2\) when \(n>0\).
As \(\int t^2\operatorname{sinc}^4(bt/4)\,dt=O(b^{-3})\),
the normalized tail moment is \(O(b^{-2}4^{-n})\).
For \(0\le b<1\) the uniform upper bound one follows from
\eqref{eq:orbitcost} with \(\epsilon\downarrow0\), using any sequence
of eigenfrequencies. This proves Theorem~\ref{thm:joint}.

\paragraph{Arbitrary subbands.}
For nonempty bands \([p_R-d_R,p_R+d_R]\subset[R-1,R+1]\)
and positive spans \(S_R\), the infimum over codes of the limit
inferior is zero exactly when some subsequence satisfies
\[
 d_R L\longrightarrow\infty,\qquad (S_R-1)_+\longrightarrow0.
\]
Indeed such a subsequence admits the packet obstruction
\eqref{eq:short} by Proposition~\ref{prop:packets}, using the norm
comparison in \sect{intro} if \(S_R\) approaches one from above.
Otherwise for
some \(\eta>0\) eventually either \(S_R\ge1+\eta\) or
\(d_R L\le1/\eta\). In the first case use Theorem~\ref{thm:centers}
and subdivision as in \sect{intro}. In the second use the lower
bound just proved at \(S=0\), which holds on every such subband.
Unitary conjugation preserves that lower bound at every center.

\section{Coding the entropy distribution of a quasimode}\label{sec:profile-code}

For a narrow quasimode a shift by a logarithmic time changes the state
only by a phase and a vanishing error. We can therefore ask where along
an orbit the cost is incurred, rather than just how much a moving
interval collects. The proof of Theorem~\ref{thm:entropy} that follows
is independent of the moving-center inequality. We use the energy
formulation; the truncation in \sect{spectral} gives the frequency formulation.

It suffices to work on a connected surface. Indeed, after passing to a
subsequence the squared norms on the finitely many connected components
converge. Normalize each restriction of positive limiting mass. Its
residual is still \(o(h/L)\). Both sides of the entropy inequalities
average with these masses, by the decomposition argument below.

In Sections~\ref{sec:profile-code}--\ref{sec:profile-mass} and the
appendices write \(X=X_0=S^*M\), \(G^t=g^t\) and let \(m\) denote
Liouville probability. Our operator and time conventions are
\[
 A=-\Delta_g,\qquad P_h=h^2A-1,\qquad L=\log(1/h).
\]
Thus \(P_h\) denotes the energy error operator, not the frequency
operator \(P\). Fix a sequence of unit vectors in the domain of \(A\)
with \(\|P_hu_h\|_2=o(h/L)\) and limit \(\mu\). For an eigenvalue
\(\Lambda\) take \(h=\Lambda^{-1/2}\). The grid, coding data and
positive tolerances will be fixed before \(h\) tends to zero.
We use ergodic decomposition, mean ergodicity and the standard symbol
calculus with derivative loss \(\rho<1/2\) (see \cite[Chapter~4]{Zw}).

\subsection{The cost and its excess above a threshold}

The same mean cost can arise from constant expenditure or from a mixture
of very different rates. To distinguish these possibilities we shall
control the positive part of the excess as well as the mean.

For a finite Borel partition \(\mathcal P\), use the rate
\[
 H_\nu(\mathcal P)=\lim_{k\to\infty}\frac1k
 H_{\rm Sh}\left(\bigvee_{j=0}^{k-1}G^{-j}\mathcal P,\nu\right),\qquad
 H_{\rm Sh}(p)=-\sum p_i\log p_i .
\]
The limit equals the infimum by subadditivity. The supremum of rates is \(H(\nu)\). For
a partition and the flow decomposition above,
\[
 H_\mu(\mathcal P)=\int H_\eta(\mathcal P)\,d\lambda.
\]
Indeed concavity gives the lower bound. For the upper bound fix a block length \(k\),
group components by finitely many sufficiently small cells of their \(k\)-word
probability vectors, and use the conditional mixtures in these groups. For a finite
mixture the rates average, since recording the label costs at most its entropy per
entire name. Each group's rate is at most its \(k\)-block entropy divided by \(k\), and
by continuity this entropy is within any prescribed tolerance of the group's average
\(k\)-block entropy. Let the tolerance decrease to zero and then \(k\to\infty\). The
full entropies likewise average, by taking increasing joins from a countable generating
algebra of Borel sets. For each probability, approximation in measure of any finite
labeling by such joins suffices, since an error of probability \(\epsilon\) for \(l\)
labels costs at most \(H_2(\epsilon)+\epsilon\log l\) per step, with \(H_2\) binary
entropy. This argument avoids assuming that the flow components are ergodic for time
one.

Fix \(a\) as in \eqref{eq:E2}, write \(q_a=\int(H(\eta)-a)_+\,d\lambda\), and fix a
small accuracy \(\epsilon>0\). There is a nonnegative smooth function \(f\) on \(X\)
with
\[
                 \mu(f)\le H(\mu)+\epsilon,\qquad
                 \mu((f-a)_+)\le q_a+\epsilon . \tag{E3}\label{eq:E3}
\]
It has a coding property. From an origin in the hyperbolic plane consider outgoing unit
rays, and evaluate their frames or their momentum reversals on the quotient, writing
\(v(t)\) for either choice. In a boundary interval of length \(O(h^s)\), the endpoints
with
\(L^{-1}\int_{sL}^{tL} f(v(r))\,dr\le c\)
are covered by \(O(h^{-c})\) intervals of length \(h^t\), \(0\le s<t\le1\). Constants
are uniform over the compact sets of origins used here.

Successive differences of small balls give a partition \(\mathcal P\)
of small diameter with \(\mu\)-null boundaries. Mixing the \(k\)-word law of \(\mu\)
equally with the uniform law gives probabilities \(p'_w>0\). The cost of a word is \(-k^{-1}\log
p'_w\). Its mean is bounded by the original block entropy divided by \(k\) plus \((\log
2)/k\). Majorize by a smooth nonnegative \(f_0\) with arbitrarily small excess in mean,
using cutoffs equal to one on the word closures with supports of arbitrarily close
measure. For each invariant component the integral of \(f_0\) is at least
\(H_\eta(\mathcal P)\) by the nonnegativity of relative entropy for the \(k\)-word
distribution against \(p'\). Thus by the identity for rates, with \(k\) large, the
nonnegative excess of \(\eta(f_0)\) over \(H_\eta(\mathcal P)\) is arbitrarily small in
\(L^1(\lambda)\). To pass from component means to a pointwise cost we replace
\(f_0\) by its average under \(G^r\) over a sufficiently long \emph{fixed} interval
\([0,B]\). By mean ergodicity this approaches the invariant
conditional mean in \(L^1(\mu)\), proving \eqref{eq:E3} since the positive-part function
is 1-Lipschitz. For either choice of frames the replacement changes any unnormalized
integral over a ray segment by at most \(2B\|f_0\|_\infty\).

In a time interval of length \(T\) use \(N=\max(0,\lfloor T/k\rfloor-1)\) consecutive
blocks of \(k\) observations with starting offset in \([0,k]\). For reversed frames read
from the other end, so the names are always for \(G^1\). Averaging the sum of the \(k
f_0\)'s at the block starts over the offset gives at most the integral of \(f_0\). Some
offset thus has total word cost (now without division by \(k\)) at most \(cL+O(1)\). At
most \(O(e^{cL})\) lists of words can do this since their product probabilities sum to
one.

For clarity about the variable offset, subdivide its range into a fixed finite number of
sufficiently short intervals. For one list and one interval, all rays in it are close at
common sample times up to a small increase of the partition diameter, by the unit speed
property in the frame metric. Lifts that are close at the first sample remain the close
lifts at every sample. Indeed the flow and its inverse for one unit have bounded
Lipschitz constants and the injectivity radius is positive. For sufficiently small
diameters, continuation and the next close lift must agree. In the given boundary interval the base
points at \(sL\) lie in a bounded ball upstairs by the polar metric \(dr^2+\sinh^2
r\,d\phi^2\). Even when the list is read backwards, there is a sample within \(O(k)\) of
\(sL\). Only boundedly many deck choices at this sample are needed to compare the given
lifts with one chosen lift, by uniform packing in bounded balls. Group by this choice.
Within a group the given lifts are boundedly close at \(tL\), allowing the fixed
\(O(k)\) end losses. The hyperbolic cosine rule for points of common radius \(tL\) gives
endpoint diameter \(O(e^{-tL})\). Bounded lengths with \(N=0\) are covered by increasing
the constant. This proves the property.

Below the letters \(a,b\) are also used as local resolution exponents in \eqref{eq:E4}
and as boundary coordinates in \eqref{eq:E6}--\eqref{eq:E7}. The parameter in
\eqref{eq:E2} is always the entropy level. We use grid spacing \(d=1/n\), \(0<\theta<d\). A
profile \(y\) starts at zero, is piecewise linear with slopes in \([0,1]\), and has
increments \(y[s,t]=y_t-y_s\). Write \(y_*=y_1\). We use \(y\) for forward frames and
\(x\) for reversed frames moving away from the origin.

For each ray define step costs by integrating \(f/L\) over the step in physical time and
taking the minimum with \(d\). In the last step stop at \((1-\theta)L\) and add
\(\theta\) before capping. These define the forward or backward profile. In a class
where the step costs are bounded above by specified increments of a profile \(y\), the
resulting endpoint set \(E\) satisfies
\[
 \sup_{|I|\le C_0 h^a} N_{h^b}(I\cap E)
                      \le C h^{-y[a,b]}\qquad (a\le b\text{ grid points}). \tag{E4}\label{eq:E4}
\]
Here \(N_r\) is the least number of intervals of length \(r\) covering the set.
The preceding property applies at each uncapped step, whereas the geometric
bound suffices on capped steps. If the last step is uncapped, the added cost
pays for refining its cover by \(O(h^{-\theta})\). All grids and constants are
finite. Smooth changes of boundary coordinate on compact arcs preserve \eqref{eq:E4}
with adjusted constants. In particular \(|E|\le C h^{1-y_*}\), with length measured in
either coordinate.

\section{Two boundary descriptions of one state}\label{sec:profile-boundary}

In the moving-center argument it sufficed to compare two separate
distributions. Here we also need the law of adjacent short intervals
on opposite sides of the time origin. For this purpose we use the exact
unitary change of boundary data. In the disk model let \(b\) be an
angular boundary coordinate with arc length \(db\), and put
\[
 B_b(z)=\log\frac{1-|z|^2}{|z-b|^2}.
\]
Then \(|dB_b|=1,\ \Delta B_b=-1\), and \(dB_b\) points towards \(b\). The angular
Jacobian at \(z\) is \(e^{B_b(z)}\), by differentiating the disk isometry taking \(z\)
to 0. For a compactly supported local field \(v\) use
\[
 T_\pm v(\kappa,b)=\frac{\sqrt\kappa}{2\pi h}
  \int e^{\mp i\kappa B_b(z)/h}e^{B_b(z)/2}v(z)\,d{\rm vol}(z). \tag{E5}\label{eq:E5}
\]
The variable \(\kappa\) ranges over a compact subinterval of \((0,\infty)\) about 1, with a common
smooth cutoff \(\chi(\kappa)\) equal to one near 1. Write \(T_\pm[c]\) when a further
amplitude \(c(z,\kappa,b)\) is inserted. The target measure is \(d\kappa\,db\), and the
\(L^2\) inner product is linear in its second argument. For \(\sigma=+1,-1\) write
\(E_\sigma=e^{(1/2-\sigma i\kappa/h)B_b(z)}\), and let \(D_b\) be the directional
derivative in \(z\) towards \(b\) with endpoint fixed. The identities for \(B_b\) give
the exact formula
\[
 P_h(E_\sigma q)=E_\sigma\big((\kappa^2+h^2/4-1)q+
          2\sigma i h\kappa D_bq-h^2(D_bq+\Delta q)\big).
\]
The notation \(T_\pm\) alone leaves the cutoff \(\chi\) outside the operator.

\subsection{The unitary change of boundary data}

At each \(\kappa\) we have \(T_- v=S T_+ v\) with unitary \(S\) on the circle.
We need unitarity on the whole circle but an explicit kernel only
on separated arcs. Off the diagonal the kernel is
\[
       C_s^{-1}|b-a|^{-2s},\qquad s=\tfrac12+i\kappa/h,\qquad
       |C_s^{-1}|\le C h^{-1/2}, \tag{E6}\label{eq:E6}
\]
using Euclidean chord distance. Indeed first for \(0<{\rm Re}\,s<1/2\) take \(C_s=\int
|1-a|^{-2s}\,da\). Under a disk automorphism the squared chord gains the product of the
angular derivatives at the two ends. The Poisson factor transforms by division by the
angular derivative. Applying the map taking \(z\) to zero proves
\[
 \int |b-a|^{-2s} e^{(1-s)B_a(z)}\,da=C_s e^{sB_b(z)} .
\]
The kernel continues to \({\rm Re}\,s<1\) away from \(s=1/2\) by subtracting the value
of a test at the singularity with a cutoff, integrating the leading power explicitly.
The beta integral gives
\(C_s=2^{1-2s}\sqrt\pi\,\Gamma(1/2-s)/\Gamma(1-s)\).
The elementary gamma reflection and recurrence identities give
\(|C_s|^2=\pi\coth(\pi\kappa/h)/(\kappa/h)\).
For the Fourier integrals \(c_j\) of the kernel without normalization, \(c_{-j}=c_j,\
c_0=C_s\) and
\((j+1-s)c_{j+1}=(j+s)c_j\) for \(j\ge0\). This follows by integrating the derivative of
\((2\sin(t/2))^{1-2s}\exp(i(j+1/2)t)\) on \((0,2\pi)\) before continuation. The
normalized multipliers have modulus one. This proves \eqref{eq:E6} and the relation,
first on smooth functions and then by local \(L^2\) boundedness. In a real projective
coordinate on two separated compact arcs the chord is \(2|b-a|/\sqrt{(1+b^2)(1+a^2)}\).
Thus up to separate unitary phases and smooth weights the kernel is
\[
             h^{-1/2} e^{-2i\kappa\log|b-a|/h}\,c(b,a;\kappa,h) \tag{E7}\label{eq:E7}
\]
with uniformly bounded derivatives in the two spatial variables on those arcs. We choose
small disjoint coordinate intervals with room to enlarge them.

\subsection{Local calculus and gluing}

Long observations lose derivatives in the endpoint but not in the base
point. For short observations we can afford a loss in both variables,
which will allow us to multiply symbols from the two descriptions.
We start with \eqref{eq:E5} for fixed smooth compact amplitudes:
\[
 T_\pm[c_1]^*\,\chi^2 T_\pm[c_2]
   ={\rm Op}_h\!\left(\chi^2\bar c_1 c_2\big|_{\xi=\pm\kappa dB_b(z)}\right)+O(h) . \tag{E8}\label{eq:E8}
\]
Interior cutoffs on the base are understood. For fixed-symbol quantization use the local
kernel \((2\pi h)^{-2}\int e^{i(z-z')\xi/h}a(z,\xi)\,d\xi\) in volume half-densities
with a squared partition of unity. Absolute kernel moments of order \(j\) on either side
are \(O(h^j)\) by integration by parts in \(\xi\). Thus freezing a second base variable
costs \(O(h)\), also giving the adjoint and product rules by freezing and Fourier
inversion. Factoring coordinate differences by the average derivative gives coordinate
covariance with the same error. Commuting \(h^2 A\) gives \((h/i)\) times the Hamilton
derivative of the symbol, with \(O(h^2)\) error, by differentiating the left kernel and
Taylor expanding the right coefficients to first order followed by integration by parts
in \(\xi\). These estimates give positivity of limiting tests by testing squares and
approximating nonnegative symbols. Localizing the energy equation gives the unit shell
and the commutator gives invariance. The \(L^2\) mass at local scaled frequencies above
\(C\) is \(O(C^{-2})\) by Plancherel and the gradient bound. These arguments also give
the norm limit for a fixed compactly supported symbol applied to the sequence.

For \eqref{eq:E8} the difference of the two phases near the diagonal is linear in the
base difference with the averaged covector. Change \((\kappa,b)\) to this covector. On
the diagonal the Jacobian is precisely accounted for by \(\kappa e^{B_b}\) and the
volume densities. Away from the diagonal there is no critical point in \((\kappa,b)\),
since \(z\mapsto (B_b(z),\partial_b B_b(z))\) is injective and nonsingular. For example
in upper half-plane coordinates the first entry up to a boundary constant is
\(\log(y/((x-b)^2+y^2))\), and the second up to a boundary term is
\(2(x-b)/((x-b)^2+y^2)\). These determine \((x,y)\). Integration by parts gives
negligible kernels off the diagonal. This proves \eqref{eq:E8}.

Two bounds for varying amplitudes will be useful. In all derivative bounds we include
mixed derivatives, with the costs multiplied.

\begin{enumerate}
\item If derivatives in the base are bounded to every fixed order, bounds for \(\chi
T_\pm[c]\) are uniform even with no angular derivative control. In the kernel of
the product with its adjoint we can integrate in \(z\). On compact sets the phase gradient
is bounded below by a constant times the separation of the two output points
\((\kappa,b)\), and higher base derivatives of the phase difference are bounded by a
constant times that separation. The bound \(C_N h^{-2}(1+{\rm dist}/h)^{-N}\) gives the
assertion by Schur's estimate. If in addition each output derivative costs at most
\(h^{-\rho}\), \(\rho<1\), smooth base factors can be moved between the two sides of a
pairing as in \eqref{eq:E8} at cost \(O(h^{1-\rho})\). More generally a smooth
two-base-variable factor vanishing on the diagonal has that cost. Off the diagonal
integrate in the output variables as above. Near it write the factor as a sum of base
differences times smooth factors. A base difference times the exponential is \(h\) times
a smooth linear combination of output derivatives of the exponential, by invertibility
of the averaged mixed derivative. Integrate once by parts. The remaining amplitudes have
uniformly bounded base derivatives after removing \(h^{1-\rho}\). A joint amplitude in
both base variables with those bounds has bounded operator norm in this paired kernel by
Fourier expanding in the two base variables on slightly larger boxes. The coefficients
decay summably uniformly in the output variables, and each term is a product of the two
bounded transforms with a bounded multiplier between them. This proves the claimed
movement rule, including when the factor has bounded base derivatives but output
derivatives costing \(h^{-\rho}\), by the same argument.

\item For the short observations take symbols with all \(j\)-th derivatives
\(O_j(h^{-j\rho})\) for a fixed \(\rho<1/2\), compactly supported inside fixed
coordinate and frequency sets. The ordinary \(S_\rho\) calculus gives bounded operators
and the principal product, adjoint, coordinate-change and two-point amplitude reduction
rules with \(O(h^{1-2\rho})\) norm errors. In particular \eqref{eq:E8} has this version
by the same change of variables, with off-diagonal errors negligible by repeated
integration. For clarity, in the reduction to a left symbol each successive term costs
at worst \(h^{1-2\rho}\) since one derivative in each of two variables accompanies each
\(h\). Uniform boundedness follows by rescaling both coordinates by \(h^\rho\) and using
the bounded-derivative \(L^2\) theorem with parameter \(h^{1-2\rho}\). This also gives
uniform bounds on the transforms from their squares.
\end{enumerate}

Here is the short-time norm consequence in the precise form we use. Suppose \(v\) is
obtained by a fixed microlocal cutoff in a compact base chart on a bounded input. For a
short-time amplitude \(q(z,\kappa,b)\), write \(q_\sigma(z,\xi)\) for its pullback by
\(\xi=\sigma\kappa dB_b(z)\), with smooth compact cutoffs on the base and away from zero
frequency, equal to one on the patch at energies in \({\rm supp}\,\chi\). Then
\[
              \|\chi T_\sigma[q]v-\chi T_\sigma {\rm Op}_h(q_\sigma)v\|
                       =o(1). \tag{E8a}\label{eq:E8a}
\]
One may take a fixed base cutoff on the output of \({\rm Op}_h\) inside the lift. Expand
the squared norm. By \eqref{eq:E8} and the short-time rules for products, the principal
symbol is \(\chi^2|q-q_\sigma|^2\) after expressing both in the same coordinates,
including the fixed cutoffs. It vanishes on the original patch. Composing on both sides
with the operator that defines the input and its adjoint thus gives \(o(1)\). Uniform
boundedness just proved permits successive applications of the two-factor product rule.
This argument avoids converting a pointwise asymptotic on individual plane waves to an
operator norm bound.

\subsection{The profile laws}

To keep the two endpoint arcs separated we use a finite real smooth
squared partition \(\sum c_i^2=1\) near \(X\) in the cotangent bundle by
small phase patches with compact frequency support. Each projects
into a base chart lifting isometrically, with its two endpoint arcs compactly separated
in the lift. Let \(v_i={\rm Op}_h(c_i)u_h\) in this lift with a fixed compact base
cutoff equal to one on the symbol support. The two direct sums are
\[
              V=(\chi T_+v_i)_i,\qquad W=(\chi T_-v_i)_i=SV. \tag{E9}\label{eq:E9}
\]
Both norms tend to one by \eqref{eq:E8}. The masses outside the specified slightly
enlarged arcs tend to zero, by \eqref{eq:E8} with fixed multipliers. We can ignore those
tails at \(o(1)\) cost. We retain the exact unitary in \eqref{eq:E9}.

For either sign form the probability law of the profile using these squared output
norms, normalizing by \(\|V\|^2\). For each chart take the ray for \eqref{eq:E4} from a
fixed origin of that lift. Pass to weak limits of the two laws, denoted \(\pi_y,\pi_x\)
on the compact profile cube. We need the following three properties.

\begin{itemize}
\item For a step other than the last, the expected increment is at most
\(d(H(\mu)+\epsilon)\), and its expected positive excess above \(ad\) is at most
\(d(q_a+\epsilon)\), for either law. Add \(\theta\) to the upper bounds at the last
step.
\item Strings of consecutive steps omitting the last have a law independent of position
on each side.
\item For grid lengths \(l,m'\) with \(l+m'\le9/20\), use a backward prefix of length
\(l\) and a forward prefix of length \(m'\). Their \emph{physical law} is obtained
from a forward string of length \(l+m'\) under \(\pi_y\) by splitting it at
\(l\) and reversing the order of the steps in the first piece only. For
continuous real multipliers \(g,F\) of the respective prefixes,
\[
 \begin{split}
 \|V\|^{-2}\langle gW,S F V\rangle&\longrightarrow {\bf E}_{\rm phys}(g F),\\
 \|V\|^{-2}\|F S^*gW\|^2,\quad
 \|V\|^{-2}\|g S F V\|^2&\longrightarrow {\bf E}_{\rm phys}(g^2 F^2).
 \end{split} \tag{E10}\label{eq:E10}
\]
\end{itemize}
The reversed statement uses the other sign as forward. At this stage each notation
\(\pi_x,\pi_y\) refers to a fixed grid. A length \(l\) stands for \(l/d\) steps.

For the proof take a smooth function \(a_h\) on the shell and express it in the frame \(
(z,\pm dB_b(z))\). Suppose base derivatives at fixed endpoint are bounded and angular
derivatives cost \(h^{-\rho}\) each with \(\rho<1\). Define a global functional
\(J_\pm(a_h)\) by summing the pairings in \eqref{eq:E8} on \(u_h\) with factors
\(\psi_i(z)\) on one side and \(\psi_i(z)a_h\) on the other for a smooth squared
\emph{base} partition. In formulas, using compact lifts denoted by tildes on the
supports of the cutoffs, this is
\[
 J_\sigma(a_h)=\sum_i
 \langle\chi T_\sigma[\psi_i]\widetilde u_h,\,
      \chi T_\sigma[\psi_i a_h(z,\sigma dB_b(z))]\widetilde u_h\rangle .
\]
This is independent of the partition and lifts up to \(O(h^{1-\rho})\). In overlapping
lifts a change of isometry adds an endpoint-only term to the Busemann function, its
exponential phase cancels in the pairing, and the two half-density factors cancel the
boundary Jacobian. This also works for orientation reversing maps. To change the base
partition insert the other partition on the diagonal and use the movement rule,
subdividing overlaps into common charts and discarding kernels off the diagonal. The
same proof works for finite sums of local amplitudes whose diagonal sum is zero.

In \(J_\pm\) we may use the phase partition of \eqref{eq:E9} instead with error
\(O(h^{1-\rho})\) for \(a_h\) independent of \(\kappa\). Indeed composing a fixed base
pseudodifferential cutoff with the transform inserts \(c_i(z,\pm\kappa dB_b)\) with
error \(O(h)\) in transform norm. This follows by setting \(z'=z+hq\) in the fixed
kernel, expanding the phase to first order, and using the rapid decay in \(q\) for the
remainder and its fixed-endpoint base derivatives. Apply the first transform bound
above. Move factors to the diagonal and sum. One chooses \(\chi\) supported inside the
shell neighborhood of the squared partition. For the ray integrals defining profiles,
replacing the origin by the actual base point \(z\) while keeping the endpoint changes
each normalized integral by \(O(1/L)\) uniformly. Rays to the same endpoint from a
compact set agree after bounded time shifts up to \(O(e^{-t})\) in the frame metric.
This is immediate after taking the endpoint to infinity, where they are vertical with
heights \(y e^t\). For output-only multipliers the uniform error bounds the pairing by
\eqref{eq:E9}. For the base-dependent replacement the first transform bound applies
since the difference of the normalized integrals has all positive order base derivatives
\(O(1/L)\). In the vertical model initial height differentiation is time differentiation
up to a bounded coefficient, and initial horizontal differentiation costs \(e^{-t}\).
Integrating time derivatives gives bounded endpoint terms. The same reasoning applies to
higher base derivatives and to the reversed frames. Thus the law of smooth tests of the
uncapped integrals is given by \(J_\pm\) up to \(o(1)\). Continuous tests, including
capping, follow by uniform approximation on a fixed compact cube of possible integrals.

To shift an entire string of observations we need a stationarity error
that remains small after integration over a logarithmic time.
If \(Z_\pm\) is motion towards the indicated endpoint on these frames (\(G^t\) or
\(G^{-t}\)), then
\[
                  J_\pm(Z_\pm a_h)=O(h^{1-\rho})+o(1/L), \tag{E11}\label{eq:E11}
\]
where \(Z_\pm\) denotes also its generator. We use it with the same derivative bounds on
\(Z_\pm a_h\). To prove it apply \(P_h/(2h)\) to the argument \(u_h\) on the right of
the pairing for \(J_\pm\) and subtract the analogous pairing with this operator on the
left. Its tested expectation is \(o(1/L)\) by the residual and uniform operator bounds.
The two plane eigenvalues cancel. By the identity following \eqref{eq:E5}, the
differentiated factors on the two sides add, since the first entry of the pairing is
conjugated. With \(z',z\) the respective base variables the first-order part of the
difference has amplitude
\[
 \sigma i\kappa(D_{b,z'}+D_{b,z})
     \left(\psi_i(z')\psi_i(z)a_h(z,\sigma dB_b(z))\right).
\]
The remainders have a factor \(h\) and bounded base derivatives. Move the factors to the
diagonal as above. The partition derivative cancels by \(\sum Z_\pm(\psi_i^2)=0\),
leaving the stated derivative with factor \(\kappa\). To remove this factor with
\(O(h)+o(h/L)\) error, insert \((\kappa^2-1)/(\kappa+1)\) for its difference from one,
apply the plane equation on the input side, and integrate \(P_h\) onto the input.
Differentiated amplitudes cost \(O(h)\) by the first transform bound. This proves
\eqref{eq:E11}.

For shifted smooth fixed observables or smooth functions of normalized integrals along
one side up to time \((1-\theta)L\), the bounds hold uniformly with \(\rho=1-\theta/2\).
Indeed a derivative of order \(j\) in the endpoint costs \(O_j(e^{jt})\) at time \(t\),
also with fixed-endpoint base derivatives. To see the mixed derivative statement, choose
local smoothly endpoint-dependent isometries taking the endpoint to infinity. Before
mapping back the motion is vertical, with horizontal derivatives contracted and
log-height derivatives bounded. Differentiating the isometries back on the moving frame
costs at most \(C e^t\) per derivative, as is seen by conjugating their infinitesimal
matrices by \({\rm diag}(e^{t/2},e^{-t/2})\). Further base derivatives have the same
bound on each such coefficient since the starting frames stay in a compact set. The
estimates apply to fixed smooth tests by compactness downstairs. Integration of
\eqref{eq:E11} over shifts of length at most \(L\) costs \(o(1)\). Hence the expectation
of a single shifted \(f\) is \(\mu(f)+o(1)\) uniformly, by \eqref{eq:E8} at time zero.
Integrate, cap from above and use \eqref{eq:E3} to get the first property. For the
excess use convexity on each step and the same expectation rule for smooth majorants of
\((f-a)_+\) with arbitrarily small uniform error. In the terminal step first put the
missing part of the integral equal to zero, then add \(\theta\). Shifting a whole list
of integrals gives the second property.

\subsection{The short joint identity}

The shift in \eqref{eq:E10} must carry the product across the time origin.
We start with smooth functions of the raw integrals on both sides, before
capping. As before the two output multipliers can be replaced in their
respective vectors by amplitudes using the actual base point, at \(o(1)\) cost in norm.
Denote the resulting shell symbols for the backward and forward lists by \(a_-,a_+\),
respectively. These are real. All derivatives of total order \(j\) cost
\(O_j(h^{-j\rho})\), even when the whole time interval \([-lL,m'L]\) is shifted by any
\(r\in[0,lL]\). Indeed \(\rho=23/50\) suffices: the largest time magnitude is at most \(9L/20\),
and derivatives of the lifted flow cost \(O_j(e^{j|t|})\) by conjugation of the local
frame displacement by the diagonal matrix. This estimate also holds in finitely many
local quotient charts.

Applying \eqref{eq:E8a} on both sides of \eqref{eq:E10} brings the two symbols
back to the same base chart. For each \(i\) the pairing before
normalization now equals, up to \(o(1)\),
\[
 \langle\chi T_-{\rm Op}_h(a_-)v_i,\,
                   \chi T_-{\rm Op}_h(a_+)v_i\rangle .
\]
Here we used \(S\chi T_+=\chi T_-\) on the entire second base field. The symbols on the
base lift have the auxiliary cutoffs of \eqref{eq:E8a}. By \eqref{eq:E8}, summation and
the short-time product rule, the resulting expectation on \(u_h\) has ordinary principal
symbol \(\chi(|\xi|)^2 a_- a_+\) with the shell arguments extended by \(\xi/|\xi|\).

For the squared norms, first convert \(S^*gW\) into the direct sum of \(\chi T_+{\rm
Op}_h(a_-)v_i\) up to \(o(1)\), using the exact transform identity and \eqref{eq:E8a}.
Multiplication by \(F\) now gives \(\chi T_+{\rm Op}_h(a_+){\rm Op}_h(a_-)v_i\) up to
\(o(1)\). Indeed the origin replacement has small transform norm on all bounded inputs
supported in the compact base patch. The squared-norm proof of \eqref{eq:E8a} works on
these inputs using a base cutoff equal to one on their support. Enlarge the patch
slightly for each of these finitely many compositions, with right and left cutoffs as
needed. Reversing the roles handles \(g S F V\). The squared tests have principal symbol
\(\chi^2 a_-^2a_+^2\) after summation.

To shift the product, write \(a_r=(a_-a_+)\circ G^r\) on the shell and
\(b_r=\chi(|\xi|)^2 a_r(z,\xi/|\xi|)\) for \(0\le r\le lL\). The same argument applies
to the squared product. Differentiating normalized integrals in \(r\) gives differences
of endpoint values divided by \(L\), so \(\partial_r b_r\) has the same \(S_\rho\)
bounds. We use
\[
 \frac{i}{2h}[P_h,{\rm Op}_h(b_r)]
     ={\rm Op}_h(|\xi|\partial_r b_r)+O(h^{1-2\rho}).
\]
Here one commutes in local left quantizations of \(\psi_j^2 b_r\) with fixed right
cutoffs equal to one near the base supports. The principal Hamilton derivative is that
for \(|\xi|^2/2\). The other factor in the product expansion is the fixed differential
operator. Thus terms of order \(k\ge2\) before division by \(h\) cost
\(O(h^{k(1-\rho)})\), since only one symbol loses derivatives. Equivalently, expand the
smooth differential coefficients on the right and transfer each displacement to a
frequency derivative, taking sufficiently many terms for the remainder by kernel
integration by parts. The order-\(h\) differential symbol contributes only
\(O(h^{1-\rho})\) after commutation and division. Partition derivative terms sum to zero
to principal order, with the stated coordinate-change error. No quantization error is
commuted after division by \(h\).

The expectation on the left is \(o(1/L)\) by the residual. Replacing \(|\xi|\) on the
right by one costs \(O(h^{1-2\rho})+o(h/L)\) in expectation, by composing the symbol
\(\partial_r b_r/(|\xi|+1)\) with \(P_h\) on the right. Integrating over \(r\) therefore
changes the test by \(o(1)\). At \(r=lL\) the integrals form one forward string, the
backward steps in reverse order followed by the designated forward steps. Its
expectation equals the forward test by \eqref{eq:E8} and \eqref{eq:E8a}. All these
arguments work with the time direction reversed. Uniform approximation on compact cubes
of raw integrals now proves \eqref{eq:E10} including capping.

\section{Interval estimates for the boundary transform}\label{sec:profile-trees}

We now set aside the origin of the endpoint sets and ask what their
covering numbers alone imply for the norm. In \eqref{eq:E7} on two fixed
disjoint coordinate intervals, write \(E\) for the input
set with bounds \eqref{eq:E4} for \(y\), \(F\) for the output set with those bounds for
\(x\), and \(T=1_F S 1_E\) in these coordinates, allowing the fixed changes of density.
We only use length, covering and the phase in this part. In particular the two profiles
may label arbitrary sets satisfying the upper bounds. The estimates hold uniformly over
the compact \(\kappa\) interval.

The first bounds are
\[
 \|T\|^2\le C h^{1-x_*-y_*},\qquad
 \|T\|^2\le C h^{t-x_t-y[1-t,1]} \tag{E12}\label{eq:E12}
\]
for every grid point \(t\), and with the two profiles exchanged. The first is
Hilbert--Schmidt. For the second cover \(F\) by \(O(h^{-x_t})\) intervals of length
\(h^t\) with smooth enlargements. In the squared norm on one interval the kernel on
\(E\times E\) is bounded by
\[
              C_N h^{t-1}(1+|a-a'|/h^{1-t})^{-N}.
\]
Indeed the first derivative in \(b\) of the phase difference is bounded below in
absolute value by \(c|a-a'|\) and all fixed higher derivatives are \(O(|a-a'|)\).
Rescale the interval and integrate by parts. By \eqref{eq:E4}, \(E\) has length
\(O(h^{1-y[1-t,1]})\) on every interval of length \(h^{1-t}\). Schur's test and
summation of squared norms give \eqref{eq:E12}. The transpose satisfies the same
estimate.

\subsection{The restrictions to be proved}\label{sec:profile-restrictions}

We use a limiting version of \eqref{eq:E4}. Along a sequence of rectangles and
parameters \(h\to0\), say \(N\lesssim_{*} h^{-c}\) if \(\limsup L^{-1}\log N\le c\),
allowing zero counts. We also write \(h^{-c+o(1)}\) for counts with a limit \(c\) of
this logarithmic ratio. Suppose \eqref{eq:E4} holds in the upper-exponent sense with
limiting nondecreasing 1-Lipschitz profiles \(x,y\), zero at 0. This means the upper
bound on the exponent holds at all resolutions \(0\le u\le v\le1\), including sequences
of exponents tending to \(u,v\). It suffices to have the bounds on grids with mesh
tending to zero, uniformly convergent profiles and \(h^{-o(1)}\) losses, by rounding the
window out and the resolution finer. We allow fixed dilations of the windows and
resolutions. Suppose
\(\|1_F S1_E\|\ge h^{o(1)}\)
in the sense that the norm has no positive power decay along the sequence. Put
\[
 D=x_*+y_*-1,\qquad A_s(y,x)=y_s+x[1-s,1]-s .
\]
By \eqref{eq:E12}, \(D\ge0\) and \(A_s(y,x),A_s(x,y)\ge0\).

For any \(1/2\le a\le2/3\) write \(\sigma=2-2a\) and
\[
 \begin{split}
 T_\sigma(x,s)&=\min_{0\le u\le s}\{x_u+\sigma(s-u)\},\\
 W_y^a(t)&=y_t-at,\qquad m_y^a(s)=\min_{0\le u\le s}W_y^a(u),\\
 G_a(y,x;s)&=\tfrac12 T_\sigma(x,s)-W_y^a(s)+3m_y^a(s).
 \end{split} \tag{E13}\label{eq:E13}
\]
The symbol \(W_y^a\) here denotes a centered cost, independent of the notation \(W\) for
a wave. We will prove
\[
 \begin{split}
 G_a(y,x;s)&\le2D\qquad (0\le s\le 1/2),\\
 G_a(y,x;1/2)+G_a(x,y;1/2)&\le3D ,
 \end{split} \tag{E14}\label{eq:E14}
\]
also with the sides interchanged. In the first line one can replace \(G_a\) by its
positive part.

\subsection{Selecting two trees and two vectors}\label{sec:profile-selection}

An upper cover does not tell us which intervals carry the pairing.
We therefore select by wave mass at the finest scale and by branching
at coarser scales, on both sides of the operator.

We may first split the arcs into finitely many interval pairs, with diameters small
compared with their separation, and retain one pair by the triangle inequality and
subsequence extraction. This only restricts the covers, and works also with a power
lower bound. Thus on either ordering, in the incidence calculation, a common affine
change (possibly reflecting) can place the input in \([0,1]\) and the output in
\([2,3]\): send the two centers to \(1/2,5/2\). This changes scales and reciprocal
tolerances by fixed factors only.

Inside fixed intervals containing the coordinate arcs with room to spare,
we use dyadic subdivisions at levels of mesh comparable to \(h^{j/n}\), \(0\le j\le
n\), including a final level of length comparable to \(h\). One may let \(n\) tend to
infinity arbitrarily slowly, for instance with \(n\log(2+L)=o(L)\). The uniform exponent
hypothesis above applies also on this grid.

In Lebesgue half-densities let unit vectors on \(E,F\) give a pairing at least
half the norm in absolute value. On each side we discard final cells on which the
local \(L^2\) norm is below \(h^2\). There are \(O(h^{-1})\) cells and the discarded
norm is \(O(h^{3/2})\). We group the remaining cells by dyadic size of that norm
and, within each class, the parents by the dyadic number of their occupied
children. The same grouping proceeds up to the root. At each stage within
an existing class all the retained children of each parent are assigned together to one
new class, according to their count. Passing further up never splits the retained
descendants of a node in that class. There are at most \((C(1+L))^{n+1}=h^{-o(1)}\)
classes. By the triangle inequality some two classes still give a pairing of magnitude
at least \(h^{o(1)}\). Denote the restricted vectors by \(g\) on the input and \(k\) on
the output. Their norms are at most one. Both restrictions and the discards use the
bounded original transform.

If a selected tree has child counts in \([b_j,2b_j)\) at level \(j\), sum \(L^{-1}\log
b_j\) cumulatively. The resulting interpolated profiles have subsequential uniform
limits \(\tilde y,\tilde x\), since geometric subdivision gives the 1-Lipschitz bound up
to \(O(n/L)\) in any interval. Products of the \(b_j\) give lower counts inside
\emph{each} occupied parent, and products of the \(2b_j\) give upper counts. The latter
loss \(2^n\) is subpower. Every original occupied leaf meets the original set. Counting
occupied descendants, which a comparable interval meets only boundedly many at the level
in question, now gives
\[
  0\le \tilde y[u,v]\le y[u,v],\qquad
  0\le \tilde x[u,v]\le x[u,v] . \tag{E15}\label{eq:E15}
\]
The unions of the selected \emph{whole} leaves satisfy the upper covering bounds with
the tilded profiles, by the same products and rounding at the two ends. In particular
\eqref{eq:E12} applies in exponent form to those unions, so \(\tilde D,\tilde A_s\) are
nonnegative. This use of whole leaves does not increase the original pairing we have to
estimate, which still uses \(g,k\).

For the remainder of Sections~\ref{sec:profile-trees}--\ref{sec:profile-incidence} and
the first part of \sect{profile-norm} \emph{omit tildes} and work with the two selected
trees. On each input leaf the \(L^2\) norm of \(g\) is at most \(h^{y_*/2+o(1)}\) by the
common dyadic size and leaf count. Consequently on a window \(I\) of length \(O(h^s)\),
\[
          \int_I |g|\ \lesssim_{*}\
                h^{(1-y_*)/2+y_s}. \tag{E16}\label{eq:E16}
\]
Indeed each leaf costs at most \(O(h^{1/2})\) times its \(L^2\) norm and there are at
most \(h^{-y[s,1]+o(1)}\) such leaves in the upper-bound sense. The analogous assertion
holds for \(k\). The use of a local \(L^2\) norm avoids any assumption on pointwise
amplitude within a leaf.

\section{An incidence estimate for varying profiles}\label{sec:profile-incidence}

The fourth moment counts near coincidences between sums of two
reciprocals. In suitable coordinates each pair of poles determines a
line, even when the poles coincide. The difficulty is that a bound on
the number of pairs in a rectangle gives no lower bound on the size of
the family. We first prove a line estimate that allows for this sparsity.

\subsection{A line estimate with absolute counting bounds}\label{sec:profile-lines}

In this subsection use mesh \(\delta\) dyadic, \(\beta=2a\), \(1\le\beta\le4/3\),
\(\sigma=2-\beta\). Write lines as \(f(X)=mX+c\), with parameters in a fixed bounded
box, and use \(0\le X<1\). A shading is a set of marked dyadic \(\delta\)-columns on a
line. Each mark determines the square at the graph height at the column center. Let \(\mathcal
P_0\) be the union of these squares, \(n=|\mathcal F|\) the number of line labels
(repetitions allowed), \(I\) the number of marks, \(k=I/n\), and \(\mathfrak
m=I/|\mathcal P_0|\). Omit empty configurations. Suppose:

\begin{itemize}
\item Each rectangle in the parameter plane, of arbitrary orientation and sides
\(A,B\ge\delta\), contains at most \(C_1(AB/\delta^2)^a\) labels.
\item On each line an interval of length \(r\ge\delta\) contains at most
\(C_2(r/\delta)^\sigma\) marks, counted by centers.
\end{itemize}

For \(C_i\ge1\) and any \(\zeta>0\) we claim, uniformly in the constants,
\[
 I\ \lesssim_\zeta\ C_1^{2/3}C_2^{1/3}\delta^{-2a/3-\zeta}
                       |\mathcal P_0|^{2/3} n^{1/3}. \tag{E17}\label{eq:E17}
\]
Equivalently we need \(\mathfrak m\sqrt{k/C_2}/C_1\le\delta^{-a-o(1)}\). Fixed changes
of units, bounded translations, and moving each marked point by \(O(\delta)\) are
harmless: square counts change by bounded factors, and a fixed invertible linear map
takes a rectangle into a rectangle of comparable ordered sides (align the longer vector
first). The same applies to incidence lists with bounded repetition per line and column:
merge such marks, using boundedly many neighbors of the given union. When normalizing to
the unit horizontal interval one may replace a mesh by a comparable dyadic mesh. We use
a fixed parameter box, say \([-4,4]^2\), throughout; any other fixed bound reduces to it
by vertical scaling. In particular all constants in these conventions are independent of
the intermediate scales.

The main difficulty is that \(n\) and \(k\) can both be much smaller than their upper
bounds. We first handle sparse line parameters with relatively spread marks, then sparse
marks as well. In each argument we suppose a worst exponent is too large and split at a
supporting line of a branching profile. In a dense patch a normalized theorem counts
fine squares. Expanding the coarse marks to the columns of the patch lets us combine
that count with an estimate at a coarser mesh. The possible expansion factor cancels in
\eqref{eq:E17d}. The final argument also needs a second bound when the two meshes are
nearly the same.

\subsubsection{The normalized input and exponent conventions}

The planar Furstenberg estimate of Ren and Wang~\cite[Theorem~4.1]{RW}
enters only in the following normalized form. At dyadic mesh \(d\),
suppose the occupied line-parameter squares have \emph{relative} ball counts at most
\(d^{-o(1)}r^b\), \(d\le r\le1\), \(0<b\le2\). This means the number in a ball divided
by the total number. For each square take a line from it, with \(M\) marks up to
subpower factors and \emph{relative} interval counts at most \(d^{-o(1)}r^\alpha\),
\(0<\alpha\le1\). Then the graph square union has size at least
\[
       M d^{-F(b,\alpha)+o(1)},\qquad
       F(b,\alpha)=\min\{b,(b+\alpha)/2,1\}. \tag{E17a}\label{eq:E17a}
\]
Indeed their points are the parameter cells \((m,c)\); a graph sample \((X,Y)\) gives
the dual tube of the parameter cell of \((-X,Y)\), containing \(c=-Xm+Y\) at the
generating parameter. Half-open cells or boundedly many neighbors suffice. Horizontal
spacing gives the tube-set bound since projection to the first tube coordinate is
Lipschitz. A translation and scalar contraction of the point plane into the unit square
changes the intercept of the dual line by the corresponding affine rule, preserving
covering counts up to fixed factors. One can bin after this normalization, retaining one
representative per cell, losing only a fixed factor. Pigeonhole the mark counts
dyadically to make them comparable, retaining a subpower fraction of parameter cells;
this preserves relative counts up to subpowers. For any fixed conclusion loss the
theorem allows \(d^{-\eta}\) in the two relative hypotheses for some fixed \(\eta>0\);
then let the loss decrease. This explains \eqref{eq:E17a} and the order of quantifiers.
\emph{An absolute ball or interval bound alone is not this hypothesis.}

During the proof write \([N]\) for the exponent \(\log N/\log(1/\delta)\) in the limit,
taking subsequences as needed. Equalities and inequalities of exponents allow \(o(1)\);
an upper or lower bound needs only the corresponding one-sided limit. All families below
with subpower counting constants have polynomial size. A retained subpower fraction
means a fraction at least \(\delta^{o(1)}\). Statements uniform over cells follow by
taking a worst sequence. At mesh \(\delta^{v+o(1)}\), \(v>0\), an exponent there is
multiplied by \(v\) in our units. At \(v=0\) we use elementary counts, not a small-mesh
theorem.

Two features of the branching profiles will let us pass from absolute
counts to these relative hypotheses.

\begin{enumerate}
\item \emph{Uniform trees.} The child-count selection of \sect{profile-selection} works
for a set of dyadic cells in dimension one or two, without the wave-mass step. With \(j\)
roughly equally spaced levels in log scale, \(j\to\infty\),
\(j\log(2+|\log\delta|)=o(|\log\delta|)\), a subpower fraction has a common branching
profile \(p\), nondecreasing, Lipschitz with constant the ambient dimension, starting at
0. Between depths \(x\le y\) (mesh \(\delta^x\) to \(\delta^y\)) every occupied parent
has descendant count of exponent \(p(y)-p(x)\). At intermediate depths
we round to dyadic levels in both directions, using an occupied finer cell for
the lower bound. The factor per selected level is at most two, and geometric subdivision
bounds the cost of skipped end levels by \(o(1)\) in exponent. Pass to a uniformly
converging subsequence of the interpolants. For many trees one can retain a common
profile by grouping by the list of dyadic counts, of which there are only
\((C(1+|\log\delta|))^{j+1}\), retaining a subpower fraction of the \emph{total} leaves.
If the leaves have comparable multiplicities, this works also for their weights;
otherwise first group polynomially bounded positive multiplicities dyadically. For a
shading on each label denote the common profile by \(g\); thus \([k]=g(1)\). For its
best absolute interval constant,
\[
 [C_2]=g(1)-T(1),\qquad T(u)=\min_{x\le u,\ x\ge0}\{g(x)+\sigma(u-x)\}.
\]
This follows by counting descendants and by covering intervals by boundedly many
comparable dyadic intervals. In particular the occupied columns at depth \(u\) have
absolute constant of exponent \(g(u)-T(u)\). Arbitrary further deletions preserve the
upper bounds, not necessarily the lower ones.

\item \emph{Terminal slopes.} For a nondecreasing Lipschitz function \(p\) starting at 0
put \(r_* =\sup_{x<1}(p(1)-p(x))/(1-x)\). If \(0<r<r_*\), choose a minimum \(v\) of
\(p(x)-rx\). Then \(v<1\) and
\[
 \begin{aligned}
 p(v)-p(x)&\le r(v-x) && (x\le v),\\
 p(x)-p(v)&\ge r(x-v) && (x\ge v),\\
 p(1)-p(v)&\le r_*(1-v).
 \end{aligned}
\]
This is just the minimizing property and the definition of the supremum. The scales
chosen this way are fixed \emph{after} the limiting profile is taken. We always take
dyadic meshes by rounding depths to integer levels, taking depth zero to mean mesh one.
Subsequent selections of whole subtrees or labels only use previously obtained lower
counts inside trees that have not been cut, or explicitly keep a subpower fraction.
\end{enumerate}

\subsubsection{A patch counting argument}

Both inductions compare fine and coarse counts within a patch of lines.
The lines are indistinguishable at the coarse scale over one horizontal
interval, but their shadings may occupy different columns.
Put \(R=\delta^{u+o(1)}\),
\(D_0=\delta^{v+o(1)}\), \(0\le u\le v<1\), \(w=v-u\), \(\ell=1-v>0\); take nested
dyadic scales. Within a horizontal \(R\)-interval \(J\), assume the marked line labels
in a patch have slope spread \(O(D_0/R)\) and height spread \(O(D_0)\) at its center.
Each label contributes its whole shading inside \(J\), of exponent \(g(1)-g(u)\), with
the uniform tree counts just described. Suppose
\[
             g(x)-g(u)\ge\alpha(x-u)\qquad (u\le x\le1). \tag{E17b}\label{eq:E17b}
\]
Subtract a central line and scale horizontally by \(1/R\), vertically by \(1/D_0\).
Assume the resulting parameter cells at mesh \(d=\delta/D_0\) have relative ball counts
\(\le\delta^{-o(1)}r^b\) for \(d\le r\le1\), and their label multiplicities are
comparable up to subpowers. One may instead impose these hypotheses on the original
parameter bins if they have comparable diameter and meet only boundedly many mesh cells,
and conversely each mesh cell meets only boundedly many bins. This comparison preserves
counts of occupied cells up to constants, not individual label multiplicities: a shifted
boundary can split one bin unevenly. The transformation uses the line's value at the
center as second parameter, an equivalent coordinate after rescaling.

In each patch there is a collection of horizontal \(D_0\)-columns, of count exponent
\(z\), with the following two properties:

\begin{itemize}
\item Relative to \(J\), their interval proportions are at most
\(\delta^{-o(1)}r^\alpha\) for \(D_0/R\le r\le1\).
\item \emph{Each} such column contains at least the following exponent of distinct
original marked squares from the patch:
\[
                g(1)-g(u)+F(b,\alpha)\ell-z . \tag{E17c}\label{eq:E17c}
\]
\end{itemize}

To prove this, group the occupied \(D_0\)-columns dyadically by \emph{both} their
numbers of marks (with line labels) and their numbers of distinct original squares.
Some class carries a subpower fraction of the marks. Let its column count have
exponent \(z\). The first property follows from \eqref{eq:E17b} by summing the original
interval proportions over labels and using comparability of the retained mark counts per
column. In testing centers, enlarge the testing interval by two column widths.

For the second property retain labels with a subpower fraction of their marks left,
still a subpower fraction of the labels: discard those below half the average retained
count, using comparability up to subpowers of the original counts. At normalized
horizontal mesh \(d\) there were, per label, exponent \(g(u+\ell)-g(u)\) cells, each
with exponent \(g(1)-g(u+\ell)\) original marks. The same threshold argument selects
that exponent of cells with that exponent of surviving marks. These cells satisfy the
relative \(\alpha\) bound by the uniform tree upper counts and \eqref{eq:E17b}.
Comparability of the original label multiplicities ensures that a subpower fraction of
the original bins still have surviving labels. We select one such label per retained
bin and then one representative per occupied cell of the normalized mesh. Bounded overlap
loses at most a constant factor in this last selection. Enlarging a test ball by a
constant multiple of the mesh transfers its upper count, and the denominator has lost
only a subpower factor. No comparability of the new multiplicities is required. Apply
\eqref{eq:E17a} in the scaled coordinates. It yields at least exponent
\[
             g(u+\ell)-g(u)+F(b,\alpha)\ell
\]
of distinct normalized mesh squares. Each accounts in its bounded neighborhood for
exponent at least \(g(1)-g(u+\ell)\) original squares, distinct by horizontal position.
Indeed the normalized slopes are bounded; all surviving samples of the chosen label in
that horizontal cell are within \(O(d)\). A single original square can contribute to
only boundedly many normalized squares since the shear has bounded original slope and
\(D_0\le R\). Consequently the union in the retained columns has exponent at least
\(g(1)-g(u)+F(b,\alpha)\ell\). Comparability of distinct-square counts gives
\eqref{eq:E17c}. This argument does not assume that a single line's shading fills the
projection of its patch.

For use with many patches, group them by dyadic selected column count, keeping a
subpower fraction with respect to any specified positive weights. Then \(z\) is common
after subsequence extraction. Mark \emph{all} the selected columns on any member of the
corresponding patch at mesh \(D_0\), even if they were not its own marks. Each resulting
coarse graph square is within boundedly many neighbors of a square containing the count
in \eqref{eq:E17c}, up to a fixed factor: across \(J\) the patch heights differ by
\(O(D_0)\). Hence, writing \(P_D\) for the coarse union, we have
\[
 [|\mathcal P_0|]\ \ge\ [|P_D|]+g(1)-g(u)+F(b,\alpha)\ell-z. \tag{E17d}\label{eq:E17d}
\]
For example sum the fine counts in the bounded neighborhoods of the \emph{distinct}
coarse squares; each fine square is used only boundedly often. This explains the
cancellation of the possibly enlarged column count.

\subsubsection{Absolute ball counts with relative shadings}

Fix \(0<\alpha\le\sigma\). First suppose there are at most
\(\delta^{-o(1)}(r/\delta)^\beta\) line labels in every parameter ball of radius
\(r\ge\delta\), and each shading has relative interval counts
\(\le\delta^{-o(1)}r^\alpha\). We claim
\[
                        [\mathfrak m]\le (\beta-\alpha)/2. \tag{E17e}\label{eq:E17e}
\]
Let \(K_0\) be the supremum of limiting multiplicity exponents over such sequences. It
is finite since \(\mathfrak m\le n\), and realized by a sequence: take a diagonal choice
with mesh tending to zero, errors in the hypotheses tending to zero in exponent, and
multiplicity exponent tending to the supremum. Thus every admissible sequence at any
shrinking mesh satisfies the corresponding limsup bound. We will also use this argument
for a second supremum below.

Regularize an extremizing sequence, first the shadings and then the parameter tree. For
shadings first group by total size and keep a class carrying a subpower fraction of
marks. The tree selection keeps the relative bounds on each retained label by discarding
labels below half the retained average if needed (the common child lists already give
comparable sizes up to subpowers). Parameter cells of side \(\delta\) have subpower
multiplicities; one label per cell suffices. These operations retain a subpower fraction
of marks and can only shrink the square union. We still realize \(K_0\). Let \(p,g\) be
the profiles. We have \(g(x)\ge\alpha x\), and \(p(1)-p(x)\le\beta(1-x)\).

Suppose \(K_0>(\beta-\alpha)/2\); then \(p(1)>0\). We can choose \(0<b<r_*\le\beta\)
so close to the terminal slope of \(p\) that \(r_*-b<K_0-(\beta-\alpha)/2\).
At the minimizing depth \(v<1\) for slope \(b\) we apply the patch argument with \(u=0\), one
patch per parameter cell at depth \(v\). The suffix inequality gives relative \(b\)
counts there, and at the rescaled final mesh the multiplicities are bounded up to
subpowers. Of the patches, whose number has exponent \(p(v)\), a subpower fraction
have common \(z\). Here \emph{one} coarse label per retained patch, with the expanded
shading, suffices. The prefix inequality gives absolute ball counts at mesh \(D_0\) of exponent at
most \(b(v-x)\le\beta(v-x)\) in balls of radius \(\delta^x\), \(x\le v\). Hence by the
definition of \(K_0\),
\[
                    [|P_D|]\ge p(v)+z-K_0v .
\]
If \(v=0\) this follows from the subpower number of patches. Inserting into
\eqref{eq:E17d} gives
\[
 K_0\le K_0v+p(1)-p(v)-F(b,\alpha)(1-v)
     \le K_0v+\big(r_*-F(b,\alpha)\big)(1-v).
\]
But \(b-F(b,\alpha)=\max(0,(b-\alpha)/2)\le(\beta-\alpha)/2\), since \(b+\alpha\le2\).
This contradicts the choice of \(b\), proving \eqref{eq:E17e}.

\subsubsection{Absolute bounds on both sides}

The marks may now be sparse as well. We keep their contribution to
the multiplicity bound by normalizing the mean shading size by its
absolute interval constant. Let \(K\) be the supremum of the limiting values of
\[
             [\mathfrak m]+\tfrac12[k/C_2]-a
\]
for sequences with rectangular constant \(C_1=\delta^{-o(1)}\), taking the best \(C_2\).
It is finite by the total counts. Before showing \(K\le0\), observe that at mesh \(d\)
for \emph{arbitrary} constants we already have
\[
 |\mathcal P_0|\ \ge\ d^{a+K+o(1)}\frac{I^{3/2}}{C_1\sqrt{n C_2}} . \tag{E17f}\label{eq:E17f}
\]
Indeed group labels by dyadic shading size and keep a class carrying \(\gtrsim
I/(1+|\log d|)\) marks. If its size is \(N\), retain at least a fixed multiple of
\(N/C_1\) labels with subpower rectangular constant. For \(N<C_1\) one label suffices.
Otherwise sample independently with probability \(1/C_1\). The total is at least half
its mean with probability bounded below by a positive constant, by the second moment
inequality. A rectangle test of area factor \(A_0=(AB/d^2)^a\ge1\) has mean at most \(C
A_0\) even with fixed enlargements. For \(j=\lceil C'(1+|\log d|) A_0\rceil\) the chance
of \(j\) hits is at most \((e C A_0/j)^j\) by counting subsets. There are only
polynomially many required tests: clip side lengths to a fixed large bound by
recentering on the bounded parameter range, use a \(d\)-net for centers, lengths
\emph{and angles}, and enlarge by \(O(d)\). The union bound proves the assertion.
Sampling costs at most \(C_1\) up to subpowers in the total marks; the new average
shading size is at least the original average up to subpowers, and the interval constant
does not increase. The definition of \(K\) proves \eqref{eq:E17f}, uniformly by the
sequence criterion. In summing \eqref{eq:E17f} for disjoint label groups with common
constant bounds we use \(\sum I_i^{3/2}/\sqrt{n_i}\ge (\sum I_i)^{3/2}/\sqrt{\sum n_i}\)
by H\"older.

Suppose \(K>0\), fix \(\epsilon=\min(K/2,K^2/8)\), and take an extremizing sequence.
Uniformize the shadings as before, preserving extremality. Write \(N_0=[n]\). Then
\[
                  [\mathfrak m]=a+K-T(1)/2 . \tag{E17g}\label{eq:E17g}
\]
At a given square the incident parameters are in a strip of width \(O(\delta)\) and
bounded length, so \([\mathfrak m]\le a\). In particular \(g(1)>0\). We can therefore
find \(0<\alpha\le\sigma\) and \(u<1\) with \eqref{eq:E17b} and
\[
                    T(1)\le T(u)+(\alpha+\epsilon)(1-u). \tag{E17h}\label{eq:E17h}
\]
In fact take the terminal supremum \(r_*\) for \(g\). If \(r_*>\sigma\), take
\(\alpha=\sigma\); otherwise take \(0<\alpha<r_*\) with \(r_*-\alpha<\epsilon\). At a
minimizing \(u\) for this slope the prefix inequality gives \(T(u)=g(u)\).
Now \(T(1)\le T(u)+\sigma(1-u)\) suffices in the first case and \(T(1)\le g(1)\) in the second.

\paragraph{Segment multiplicity.} Set \(R\) at depth \(u\). For each occupied pair
\((f,J)\) of a line and an \(R\)-column, put it in the \(R\)-square \(Q\) of its center
sample. In coordinates dividing both axes of \(Q\) by \(R\), bin the line by slope and
normalized height at the column center, to mesh \(\delta/R\). Call such a bin in its
\(Q\) a segment. Pigeonhole by number of labels per segment, then uniformize the
\emph{distinct} segments' parameter trees within the squares, keeping common lists as
above. Retain a subpower fraction of all pairs; every kept pair retains its entire
shading within \(J\). There are still exponent \(N_0+g(u)\) pairs. Write \(B_0\) for the
exponent of the common segment multiplicity and \(p\) for the common distinct-segment
profile, in original exponent units on \([0,1-u]\). Thus the mesh at depth \(x\) in this
tree is \(\delta^{x+o(1)}\) in the normalized parameters. Bounded parameter ranges may
be covered by fixed starting boxes.

We claim
\[
                  B_0\le(a+K)u-T(u)/2. \tag{E17i}\label{eq:E17i}
\]
Split the \emph{original} line parameters into boxes of side \(\delta/R\). In each box
subtract a central line and divide heights by \(\delta/R\), leaving horizontal positions
unchanged. The resulting parameters at mesh \(R\) have subpower rectangular constant, by
homothety. Mark the kept columns \(J\); the interval constant has exponent at most
\(g(u)-T(u)\). Within one segment the original slope spread is \(O(\delta/R)\) and
center-height spread \(O(\delta)\), so it meets only boundedly many original parameter
boxes and contributes to only boundedly many marked \(R\)-squares after these
normalizations. The sum of the unions over boxes therefore has upper exponent
\(N_0+g(u)-B_0\). Its lower exponent by \eqref{eq:E17f} and H\"older is at least
\(N_0+g(u)+T(u)/2-(a+K)u\). This proves \eqref{eq:E17i}; for \(u=0\) the same conclusion
follows directly from the subpower count in a parameter cell of side \(O(\delta)\),
taking \(R=1\).

Let \(w\) minimize \(p(x)-\beta x\) on \([0,1-u]\), and set \(v=u+w\). Whether
there is room for a finer patch depends on where this minimum occurs.

\begin{itemize}
\item If \(w=1-u\), the whole segment tree in each \(Q\) has absolute ball counts of
exponent at most \(\beta(1-u-x)\) at radius \(\delta^x\). We retain one actual
label per segment with its shading inside \(J\). At mesh \(\delta/R\) in normalized coordinates the
shadings have relative \(\alpha\) counts by \eqref{eq:E17b}. Apply \eqref{eq:E17e}
within each \(Q\); the resulting fine unions lie in fixed enlargements of \(Q\), with
bounded overlap. The selected marks have total exponent \(N_0+g(1)-B_0\). Thus
\[
 [\mathfrak m]\le B_0+(\beta-\alpha)(1-u)/2
      \le a+Ku-\tfrac12\{T(u)+\alpha(1-u)\}.
\]
Together with \eqref{eq:E17g}--\eqref{eq:E17h} this forces \(K(1-u)\le\epsilon(1-u)/2\),
impossible.

\item If \(w<1-u\), take patches in each \(Q\) at depth \(w\) of the segment tree, so
the slope spread is \(O(D_0/R)\) and the center-height spread \(O(D_0)\). Here \(D_0\)
is at depth \(v\), \(\ell=1-v>0\). After scaling the patch as above the final parameter
bins are the segments. Their multiplicities are comparable, and their relative ball
counts have exponent at most \(-\beta(x-w)\) at relative radius \(\delta^{x-w}\), \(w\le
x\le1-u\), by minimality. Apply \eqref{eq:E17d} with \(b=\beta\), keeping common \(z\)
with weights equal to the numbers of pairs. Mark the selected columns on \emph{every
original label} of each retained patch. There is at most one retained patch per label
and \(J\). This gives coarse marks of total exponent \(N_0+g(u)+z\), on at most the
original \(n\) labels. Their constants at mesh \(D_0\) satisfy
\[
 [C_{1,D}]\le\beta\ell,\qquad
 [C_{2,D}]\le g(u)+z-T(u)-\alpha w.
\]
The first is the original rectangle inequality with the mesh changed, including
repetitions. For a test interval at depth \(x\le u\) the coarse mark count per label has
exponent at most \(g(u)-g(x)+z\); subtract \(\sigma(v-x)\) and use \(\sigma\ge\alpha\).
For \(u\le x\le v\) the exponent is at most \(z-\alpha(x-u)\) by the first patch
property, giving the same bound after subtraction. Consequently \eqref{eq:E17f} at
\(D_0\) gives
\[
 [|P_D|]\ge N_0+g(u)+z+\tfrac12(T(u)+\alpha w)-\beta\ell-(a+K)v.
\]
For \(v=0\) this holds by the total parameter bound \(N_0\le\beta\), with \(u=w=z=0\).
Substitution in \eqref{eq:E17d}, using \(F(\beta,\alpha)=(\beta+\alpha)/2\), yields
\[
 [\mathfrak m]\le a+Kv-\tfrac12\{T(u)+\alpha(1-u)\}. \tag{E17j}\label{eq:E17j}
\]
\end{itemize}

If no chord attains the terminal slope, the last patch may be very short.
The saving in \eqref{eq:E17j} is only \(K\ell\), not \(K(1-u)\).
For small \(\ell\) it is cheaper to discard segments than to use the patch
estimate. In each \(Q\) we retain \emph{one segment per depth-\(w\) cell} and one
of its labels. The number of segments per such cell has exponent at most \(2\ell\) by
packing. At mesh \(\delta/R\) the chosen labels have absolute \(\beta\) ball counts up
to subpowers: down to depth \(w\) use \(p(w)-p(x)\le\beta(w-x)\), and below that depth
use bounded occupancy. Their shadings satisfy \eqref{eq:E17b}. Repeating the first case
with this extra deletion gives
\[
 [\mathfrak m]\le a+Ku-\tfrac12\{T(u)+\alpha(1-u)\}+2\ell. \tag{E17k}\label{eq:E17k}
\]
No choice needs to be uniform in the fixed \(\alpha\). Now
\eqref{eq:E17g}--\eqref{eq:E17h}, \eqref{eq:E17j}, \eqref{eq:E17k} would imply
\[
 K\ell\le\tfrac12\epsilon(1-u),\qquad
 K(1-u)\le\tfrac12\epsilon(1-u)+2\ell .
\]
The first gives \(2\ell\le K(1-u)/8\); the second is impossible. This proves \(K\le0\),
and \eqref{eq:E17f} proves \eqref{eq:E17}. In particular no positive dimension cutoff
for terminal intervals, or uniformity of \eqref{eq:E17a} as a dimension tends to zero,
has been assumed.

\subsection{Straightening and counting the pole pairs}\label{sec:profile-poles}

We return to the boundary transform with \(0<s\le1/2\) and \(r\asymp h^s\) dyadic.
One sample in each occupied \(r\)-cell of the selected input and output trees
gives the sets \(Y_0,X_0\). Fixed changes of
mesh cost bounded multiplicity. Write \(Y=y_s,\ X_s=x_s\), and \(\phi_b(v)=1/(b-v)\). We
claim the number of tuples in \(X_0\times Y_0^4\) satisfying
\[
        |\phi_b(v_1)+\phi_b(v_2)-\phi_b(v_3)-\phi_b(v_4)|\le C r
\]
has the upper bound
\[
                     \lesssim_* h^{-X_s-3Y+G_a(y,x;s)} . \tag{E18}\label{eq:E18}
\]
The bound \(\lesssim_* h^{-X_s-3Y}\) is automatic by fixing the first four entries,
since \(\phi_b\) is uniformly bi-Lipschitz in the pole. We use the normalization of
\sect{profile-selection}, including for the reversed order.

\subsubsection{Exact change of coordinates}

For \(v,w\in[0,1]\), \(b\in[2,3]\) put \(U=(b-v)^{-1},\ V=(b-w)^{-1}\), \(f_{v,w}=U+V\).
Set
\[
          p=v+w,\quad q=vw,\qquad
          \tau=b-1/z,\qquad \omega=2b/z-b^2.
\]
Then the two identities are
\[
 \omega-q+\tau p=\frac{2b-p}{z}-(b^2-bp+q),\qquad
 \det\begin{pmatrix}1&z^{-2}\\ 2/z-2b&-2b/z^2\end{pmatrix}=-2/z^3.
\]
Thus \(z=f_{v,w}(b)\) is equivalent on this domain to the straight line \(\omega=q-\tau
p\), \emph{including} \(v=w\). The map is rational but not birational:
on the branch in question its inverse uses the positive square root,
\[
     D'=\omega+\tau^2=1/z^2,\qquad b=\tau+\sqrt{D'},\quad z=1/\sqrt{D'}.
\]
On the rectangle \(2\le b\le3,\ 1/2\le z\le3\), including a collar of \(2/3\le f\le2\),
the forward Lipschitz constant in sup norm is at most 30 by the two row sums (at most
\(1+4,\ 6+24\)). On its image \(|\tau|\le3\), \(D'\ge1/9\); differences of \(D'\) cost
at most 7 times the distance. Taking square roots costs at most \(3/2\), then
reciprocals at most 9. Thus the inverse Lipschitz constant is at most 95, without
assuming convexity of the image. Moreover on a graph
\[
             \frac{d\tau}{db}=\frac{2UV}{(U+V)^2}\in[3/8,1/2]
\]
since \(1/3\le U,V\le1\). A further fixed horizontal scaling \(X=\tau/4\) puts the
images in the unit interval. We will use the line-parameter coordinates \((p,q)\) before
this fixed linear change.

Sort pole pairs at cost at most two. Group by dyadic separation down to \(\sqrt r\),
putting all smaller separations in a single last class. Write \(d_0\) for the class
scale, using \(\sqrt r\) in the last class. Along a subsequence \(d_0=h^{t+o(1)}\),
\(0\le t\le s/2\). The same scales apply to \(|U-V|\) up to fixed factors. By the tree
bounds there are at most exponent \(2Y-y_t\) pairs (fix one pole, then count in its
\(O(d_0)\)-neighborhood). Bin \((p,q)\) in \(r\)-squares and use an actual pair per
occupied bin as representative. Group bins dyadically by their number of pairs, in
\([M,2M)\). The size of a group is at most
\[
                         M^{-1}h^{-2Y+y_t+o(1)}. \tag{E19}\label{eq:E19}
\]
Represented graphs stay within \(O(r)\) of their representatives since
\(f=(2b-p)/(b^2-bp+q)\) with denominator at least one. Their first jets are also within
\(O(r)\) by differentiation. No inverse Lipschitz estimate for ordered poles near
coincidence is used.

\subsubsection{Rotated rectangles in parameter and jet coordinates}

We prove the count directly in the two coordinate systems. A general smooth change of
parameters need not preserve thin rectangles. In variables \((u_1,u_2)=(v,w)\) or
\((U,V)\), respectively, consider
\[
     (S,H)=(u_1+u_2,u_1u_2)\qquad\text{or}\qquad
     (S,H)=(u_1+u_2,-u_1^2-u_2^2).
\]
The latter is the original first jet at any fixed \(b\). In either case use \(u_1\le
u_2\), and interval counts in either variable are those of the input up to fixed
dilations. Fix any rectangle of sides \(L_0\ge\ell_0\ge r\) and unit short normal
\((A,B)\). We may assume bounded sides. The range of \(S\) has length \(O(L_0)\); the
range of \(N=AS+BH\) has length \(O(\ell_0)\).

In the last class the projection to one variable has length \(O(L_0+d_0)\), since
\(|u_1-u_2|=O(d_0)\). For that variable fixed the other has range \(O(\min(L_0,d_0))\).
The product is \(O(L_0 d_0)=O(L_0\ell_0/d_0)\) since \(d_0^2=r\).

Otherwise group dyadically by \(\gamma\asymp\max_i |\partial_i N|\), splitting according
to which derivative is largest. For the jet these derivatives are \(A-2Bu_i\); for the
parameters they are \(A+Bu_{3-i}\). Thus \(\gamma\gtrsim d_0\): if \(|B|\ge1/8\)
subtract the derivatives, and otherwise both are bounded away from zero. There are
\(O(1+|\log r|)\) groups. Suppose the first derivative is the large one. The projection
length in \(u_2\) and the fiber length in \(u_1\) for fixed \(u_2\), respectively, are
bounded by constants times
\[
          \frac{\ell_0+\gamma L_0}{d_0},\qquad
          \min(L_0,\ell_0/\gamma). \tag{E19a}\label{eq:E19a}
\]
Indeed for two members of the group the exact difference of \(N\) is the dot product of
the difference of the variables with the \emph{average of the two gradients}, since it
is quadratic. Both averaged entries are \(O(\gamma)\). For \(|B|\ge1/8\) their
difference is \(\gtrsim d_0\) in absolute value by the ordering, so solve with the
difference of \(S\). For small \(|B|\) use instead the range \(O(L_0)\) of the squared
separation, which is \(S^2-4H\) or \(-2H-S^2\); ordering gives \(O(L_0/d_0)\) and
\(\gamma\asymp1\). For the fiber split into the two signs of the first derivative, use
its average on that branch and the range of \(S\). Swapping the variables handles the
other group. The product in \eqref{eq:E19a} is at most \(2 L_0\ell_0/d_0\) by bounding
the two summands separately. In particular no short-side constraint alone is claimed for
a tangent fiber.

Write the two length bounds after clipping to \([r,1]\) as \(h^{i+o(1)},h^{j+o(1)}\),
and \(\ell_0=h^{I+o(1)}, L_0=h^{J+o(1)}\). Both original bounds are at least constant
multiples of \(r\), so \(i+j\ge I+J-t\). With \(W=W_y^a,\ m_0=m_y^a(s)\), the exponent
of the number of pairs, less the allowed rectangular exponent, is bounded by
\[
 2Y-y_i-y_j-a(2s-I-J)
      \le 2(W(s)-m_0)+at=:B_{\rm pair}. \tag{E19b}\label{eq:E19b}
\]
Here the count of projected points is multiplied by the uniform bound
for a fiber. Explicitly the slack
in \eqref{eq:E19b} is \((W(i)-m_0)+(W(j)-m_0)+a(i+j+t-I-J)\). In exponent units, if
\(\gamma=h^{k+o(1)}\), the two lengths in \eqref{eq:E19a} have exponents
\((\min(I,J+k)-t)_+\) and \(\max(J,I-k)\); before subtracting \(t\) and clipping, their
sum is \(I+J\). For the last class the sum is \(J+t\) with \(2t=s\). The subpower
grouping does not affect \eqref{eq:E19b}. Uniformity follows also by extracting limiting
exponents for a worst sequence of rectangles. Fixed enlargements, in particular by
\(O(r)\), preserve the estimate. Each representative stands for at least \(M\) pairs in
such an enlargement, so in \eqref{eq:E17} one may take
\[
                   C_1\lesssim_* M^{-1}h^{-B_{\rm pair}} .
\]
A nonempty group allows a constant at least one on this scale by testing a square of
side comparable to \(r\). In \sect{profile-rich} write \(B=B_{\rm pair}\).

\subsubsection{Marked squares}

In the original \(r\)-columns meeting \(X_0\), we mark heights within a fixed multiple of
\(r\) of each representative. We may restrict to any subset of these incidences.
We transform the square centers by \((b,z)\mapsto(\tau/4,\omega)\), using a bounded
enlargement or actual graph samples for end columns. Each incidence lands within
\(O(r)\) of its line. The transformed union occupies at most a bounded multiple of the
number of original squares. On any one line the transformed marks have bounded
multiplicity per column, and those in an interval of length \(R\ge r\) arise from an
original interval of length \(O(R)\), by the graph derivative above. Merging duplicates
and rounding to line samples therefore allows \eqref{eq:E17} with the original union
size as upper bound up to a fixed factor. The output tree supplies
\[
              C_2\lesssim_* h^{-B_x},\qquad B_x=X_s-T_\sigma(x,s),
\]
by maximizing \(x[u,s]-\sigma(s-u)\) over \(0\le u\le s\). No common horizontal grid for
the transformed shadings of different lines is needed beyond rounding to the mesh.

\subsection{Rich squares}\label{sec:profile-rich}

The incidence estimate is useful where many graphs meet; elsewhere
the total number of marks gives a better bound. For the present group
let \(\mathcal P_N\) consist of squares lying near at least \(N\) and at most \(2N\)
representative graphs, \(N\) dyadic. The multiplicity-weighted second moment on this
class has the two bounds
\[
 \begin{split}
 (MN)^2|\mathcal P_N|&\lesssim_{*} MN\, h^{-X_s-2Y+y_t},\\
 (MN)^2|\mathcal P_N|&\lesssim_{*} (MN)^{-1}
                     h^{-2B-B_x-2as-2Y+y_t}.
 \end{split} \tag{E20}\label{eq:E20}
\]
In expressions with \(M,N\) use upper exponent bounds after dividing out the displayed
factors. For the first line count incidences using \eqref{eq:E19} and at most
\(O(|X_0|)\) squares per graph. For the second, compare \(N|\mathcal P_N|\) with
\eqref{eq:E17}, cube and use \eqref{eq:E19}, letting \(\zeta\downarrow0\) in the
exponent. The geometric mean has a gain over \(h^{-X_s-3Y}\) of at least
\[
 \tfrac12 T_\sigma(x,s)+Y+y_t-B-as
       =\tfrac12 T_\sigma(x,s)-W(s)+2m_0+W(t)\ \ge\ G_a(y,x;s).
\]
The original collision count is bounded by a fixed multiple of the sum of squared pair
counts per square, using neighboring height cells for the tolerance. Moving curves to
representatives is covered by the fixed thickening. Cauchy--Schwarz over the dyadic
separation and multiplicity groups, then summing the dyadic richness classes, costs only
powers of \(1+L\). This proves \eqref{eq:E18}. If the tolerance is \(O(h^{s-\zeta})\)
instead, the additional loss in exponent is at most \(\zeta\), since at each horizontal
sample the sum of the products of cell counts at any fixed vertical offset is bounded by
the zero-offset sum of squares. One can use cells centered at each actual sample height
on the same vertical mesh, with a fixed enlargement for the graph count above.

\section{From incidences to a norm restriction}\label{sec:profile-norm}

We now compare the fourth moment forced by the pairing with the one
allowed by the incidence count. Both comparisons must use the same
selected trees of \sect{profile-trees}, for which we still omit tildes.
Denote the output leaf union by \(F'\). Cauchy--Schwarz with \(k\), followed by H\"older on \(F'\), gives
\[
                     \int_{F'}|Sg|^4\ \ge\ h^{-1+x_*+o(1)} \tag{E21}\label{eq:E21}
\]
as a lower exponent estimate, since \(|F'|\le h^{1-x_*+o(1)}\) and the pairing has no
power decay. For the upper bound cover \(F'\) by mesh cells of length \(R=h^{1-s}\) with
smooth majorants supported in fixed dilations of the cells. The restriction
\(0<s\le1/2\) keeps the quadratic phase error bounded. Expanding
on a cell with center \(b\) gives a kernel of size \(O(h^{-2}R)\) on input quadruples.
For any fixed small \(\zeta>0\) this integrated kernel is \(O(h^A)\) for every fixed
\(A\) outside
\[
           |\phi_b(v_1)+\phi_b(v_2)-\phi_b(v_3)-\phi_b(v_4)|
                          \le C h^{s-\zeta}.
\]
Indeed in the rescaled cell the phase derivative divided by \(h\) then has size
\(\gtrsim h^{-\zeta}\). Its variation and all derivatives of order at least two of the
rescaled phase divided by \(h\) are \(O_j(R^2/h)=O_j(1)\). Integration by parts gives
the assertion, uniformly in \(\kappa\) near one. The separate phases in \eqref{eq:E7}
cancel on output and may be included in the input.

Round inputs and output centers to representatives at scale \(h^s\), at cost \(O(h^s)\)
in this tolerance. There are at most \(h^{-x[s,1-s]+o(1)}\) fine output centers per such
coarse cell, allowing a bounded number of neighboring cells. Each input integral costs
at most \eqref{eq:E16}. Combining the better of the two bounds in the proof of
\eqref{eq:E18} with these estimates and letting \(\zeta\downarrow0\), we obtain,
with \(G=G_a(y,x;s)\),
\[
 \begin{split}
 \int_{F'}|Sg|^4
 &\lesssim_{*} h^{-2+1-s}\,
       h^{-x[s,1-s]}\,
       h^{-x_s-3y_s+G_+}\,
       h^{2(1-y_*)+4y_s}\\
 &= h^{1-s-x_{1-s}+y_s-2y_*+G_+}.
 \end{split}
\]
Comparing with \eqref{eq:E21} gives
\[
                 G_a(y,x;s)_+ + A_s(y,x)\le 2D . \tag{E22}\label{eq:E22}
\]
The same two selected trees work for the adjoint pairing. The sign of the phase changes
but all collision tests are unchanged. Thus we have \eqref{eq:E22} with both orders, and
\(A_{1/2}(y,x)+A_{1/2}(x,y)=D\). This proves \eqref{eq:E14} for the \emph{selected}
profiles, with positive parts in both lines.

Now restore tildes on those profiles. Let \(b_y=y_*-\tilde y_*\), \(b_x=x_*-\tilde
x_*\). By \eqref{eq:E15}, \(y_t-\tilde y_t\) is nonnegative nondecreasing. At scale
\(s\) denote its value by \(b_y(s)\). The minimum of \(W_y^a\) on \([0,s]\) falls by at
most \(b_y(s)\) under this reduction, and the term \(-W_y^a(s)\) increases by exactly
\(b_y(s)\). The minimum \(T_\sigma\) falls by at most \(b_x\). Consequently
\[
 G_a(y,x;s)_+\le G_a(\tilde y,\tilde x;s)_++2b_y+\tfrac12 b_x.
\]
But \(D=\tilde D+b_x+b_y\). The first line of \eqref{eq:E14} absorbs the error, and for
the sum the loss is at most \(\tfrac52(b_x+b_y)\le3(b_x+b_y)\). This proves
\eqref{eq:E14} for the original profiles. All estimates hold for any fixed \(s,a\),
hence simultaneously by continuity. The case \(s=0\) is immediate.

\subsection{A power version and a check for linear profiles}

There is a quantitative form of the second line of \eqref{eq:E14}. For the same limiting
covers and a subsequence with \(\|1_F S1_E\|\ge h^{\beta+o(1)}\), \(0\le\beta<1\), the
sum of the two positive parts at \(1/2\) is at most \(3D+8\beta\). Indeed the cell
discards in \sect{profile-selection} still cost \(o(h^{\beta+o(1)})\). After selection
the absolute pairing is at least \(h^{\beta+o(1)}\). The lower exponent on the right of
\eqref{eq:E21} therefore gains the summand \(4\beta\), which adds \(4\beta\) to the
right of each \eqref{eq:E22}. Add the two estimates before eliminating the tildes. Only
the identity for the sum of the two \(A_{1/2}\)'s is used here. In particular one does
not need nonnegative \(\tilde D\) at this stage. The loss on restoring profiles is still
at most \(\tfrac52(b_x+b_y)\), completing the proof.

For example, with covers \(x_t=y_t=\alpha t\), \(1/2\le\alpha<6/11\), take \(a=\alpha\).
This gives
\[
           \|1_F S1_E\| \ \le\ C_\zeta h^{(6-11\alpha)/16-\zeta}
                \quad\text{for every fixed }\zeta>0
\]
along the given sequence. Otherwise pass to a subsequence with exponent below
\((6-11\alpha)/16\) and use \(\alpha/2\le3(2\alpha-1)+8\beta\). The argument uses just
upper local counts and separated arcs. This version makes explicit the role of selecting
by the sizes of both input and output before estimating the fourth moment.

\section{Couplings and comparisons on the original vector}\label{sec:profile-laws}

The norm estimates tell us which pairs of histories can carry mass.
They do not specify a joint distribution for the two observations.
We shall use a coupling only to compare tails, and return to the
original vector to study consecutive increments.

\subsection{A coupling}

We let the grid spacing \(d\downarrow0\), for example with \(d=1/j!\), set
\(\theta=d^2\), and let the error in \eqref{eq:E3} tend to zero. For each grid
we use the limiting laws of \sect{profile-boundary} along a subsequence defining \(\mu\).
We partition their increment cubes into finitely many rectangles with null internal boundaries and
total increment error tending to zero (the sum of all coordinate widths tends to zero).
The upper increments on each rectangle give covers by \eqref{eq:E4}. Two cells are adjacent if the
corresponding restricted direct-sum operator in \eqref{eq:E9}, between the designated
arcs and with \(\kappa\) in the fixed cutoff range, has positive limsup norm. For any
collection of output cells, its limiting probability is at most that of its input
neighbors. The nonneighbors contribute \(o(1)\) in norm, since this graph is finite, the
discarded arc tails on the original wave tend to zero and the operator norm is at most
one. There is therefore a coupling of the finite laws using only edges. To see
sufficiency, maximize total routed mass under the vertex capacities. Starting at
unfilled outputs, traverse all edges to inputs and return on edges carrying positive
mass. A reachable unfilled input would permit augmentation. Otherwise the reached
outputs have demand exceeding the capacity of all their neighbors, a contradiction.

Distribute each paired cell mass by the product of the two conditional laws there. Pass
to a weakly convergent subsequence in the compact space of pairs of nondecreasing
1-Lipschitz profiles starting at zero. Denote the limit by \(\Pi\) and its marginals by
\(\pi_x,\pi_y\), now for continuous time in units of \(L\). Every point of the support
is a limit of pairs from edges. For those edges one can choose \(h\) arbitrarily small
at each fixed grid, a chart and a frequency in the direct integral realizing at least a
fixed fraction of the positive limsup for that edge. We choose \(h\) small enough that these
lower bounds are \(h^{o(1)}\) and the constants in all the finitely many grid covering
estimates are \(h^{-o(1)}\). Pass to a single chart. The limiting hypotheses of
\sect{profile-trees} now hold by grid rounding and the total increment error. Hence on
\(\Pi\)
\[
 D\ge0,\qquad A_s(y,x),A_s(x,y)\ge0\quad(0\le s\le1),
 \qquad\text{and \eqref{eq:E14} holds}. \tag{E23}\label{eq:E23}
\]
This diagonal choice proves a statement about support. It does not change the measures
used for the vector comparisons below.

Under either marginal the process has stationary increments within \([0,1]\), in the
sense of equality of laws of entire translated lists of increments. This follows from
\sect{profile-boundary} by approximating all the times by grid points, avoiding the last
step, and using the uniform Lipschitz bound. The two processes on intervals of length
\(\le9/20\) agree in law after reversing the order of increments by \eqref{eq:E10}. In
particular the common mean profile is \(ct\) by additivity. Write
\[
           \Delta=2c-1={\bf E}_\Pi D\ge0,\qquad c\le H(\mu).
\]
For \(p=x,y\) we have
\[
               {\bf E}\int_I (p'(t)-a)_+\,dt\le |I|q_a \tag{E24}\label{eq:E24}
\]
for each interval \(I\). For any finite subdivision this estimate for the sum of
positive excesses of increments follows from the step estimate of
\sect{profile-boundary} by subadditivity of positive parts and passage to the limit.
Refine by repeated bisection and apply differentiation and bounded convergence. In
particular no pointwise convergence of the successive grid slopes is assumed.

\subsection{Projection comparisons}

The coupling compares a backward prefix with the end of a long forward
history. To replace this comparison by one across the time origin, we
measure the discrepancy between two projections of the same vector.
Let \(l+S_0\le9/20\), using here \(S_0\) for a time length, and put
\[
                  A=x_l,\qquad Z=l-y[1-l,1].
\]
They have values in \([0,l]\), \(A\ge Z\) in \eqref{eq:E23}, and
\({\bf E}_\Pi(A-Z)=l\Delta\).
For a Borel event \(B\) in the \emph{first} \(S_0\) of \(y\), use \({\Pr}_{\rm phys}\)
for the short law of \sect{profile-boundary}, so \(A\) there is the sum in the preceding
length \(l\). We claim for almost every \(v\in(0,l)\)
\[
 \begin{split}
 \sqrt{{\Pr}_{\rm phys}(A>v,B)}
 &\le\sqrt{\pi_y(Z>v,B)}
       +\sqrt{\pi_x(A>v)-\pi_y(Z>v)},\\
 {\Pr}_{\rm phys}(A\le v,B)&\le\pi_y(Z\le v,B).
 \end{split} \tag{E25}\label{eq:E25}
\]
These inequalities, with the reverse counterparts, are where we use the particular
vector. Pairwise norm bounds alone do not yield them.

First work at a fixed grid with grid lengths, denoting the corresponding wave
multipliers by the same letters. Extend \(A\) to be \(l\) \emph{outside the designated
output arcs}. This changes \(gW\) by \(o(1)\) for bounded \(g\). Put \(P_v=1_{Z>v}\),
\(Q_v=1_{A>v}\) on the respective spaces. At continuity thresholds of both laws,
\[
 \|(1-Q_v)S P_v V\|\to0,\qquad
 \frac{\|Q_v W-S P_v V\|^2}{\|V\|^2}
    \longrightarrow\pi_x(A>v)-\pi_y(Z>v). \tag{E26}\label{eq:E26}
\]
For the first assertion initially use \(P_{v+\delta}\). The output is restricted
entirely to the arcs. On the input the tail is negligible since this projection is a
multiplier. The rectangle has \(x_l+y[1-l,1]\le l-\delta\), so subdividing into finitely
many cells with sufficiently small upper-increment error and using \eqref{eq:E12} proves
decay. Restore \(P_v\) by bounding the squared error by input probability in the
intervening strip and sending \(\delta\downarrow0\). The second assertion follows by
expanding the square and using \(\langle W,SP_v V\rangle=\|P_v V\|^2\).

For continuous \(0\le F\le1\) of the short forward list, apply \(F S^*\) to the
difference in \eqref{eq:E26} and use the triangle inequality. The limiting squared norm
of \(F S^*Q_v W\) after normalization is the physical expectation of \(F^2 1_{A>v}\) by
\eqref{eq:E10}, approximating the threshold on \(W\) in norm. This proves the first line
of \eqref{eq:E25} with weights \(F^2\). For the second, estimate \((1-Q_v)S F V\) by
splitting at \(P_v\). The part with \(P_v\) again tends to zero by the same strip
argument, and the rest costs at most \(\|(1-P_v)FV\|\). The change to the extended \(A\)
needs care in this order. For the original multiplier the squared-norm identity is
\eqref{eq:E10}. On the complement of the output arcs the vector \(S F V\) has norm
\(o(1)\) for \emph{continuous short} \(F\). Indeed, in the representation by \(\chi
T_-{\rm Op}_h(a_+)v_i\) in \sect{profile-boundary} we insert a fixed smooth angular cutoff
supported off the endpoint images of the phase patch, equal to one outside the enlarged
arcs. The principal product in \eqref{eq:E8} vanishes there, and uniform approximation
extends the assertion to continuous \(F\). For this order of tests the sharp threshold follows by weak
convergence of the \(A\)-laws weighted by \(|S F V|^2/\|V\|^2\), tested first against
continuous squares in \eqref{eq:E10}. Their limit is dominated by the physical
\(A\)-marginal, so every continuity threshold above suffices. This proves the second
line without assuming localization of an arbitrary sharply projected vector.

Pass to the grid limit for continuous \(F\) of the prefix and thresholds of continuity,
excluding a null set common to the countably many grids and the limit. One may first
take rational lengths on the factorial grids, which suffice below. Continuous prefix
tests at other lengths follow by time rescaling and the Lipschitz bound. Both limiting
laws for the short forward prefix agree by stationarity. For each allowed threshold,
\eqref{eq:E25} extends to every Borel event by approximation in \(L^2\) of this common
law. This also allows \(B\) to depend measurably on the threshold in an integral.
Reversing the roles of the two boundary descriptions gives the other direction.

\subsection{An expected bound for moving intervals}

We want to choose the end of an interval after seeing the forward
prefix. For \(a=1/2\) in \eqref{eq:E13} we have \(T_1(x,s)=x_s\),
so the restriction takes a particularly simple form. On a forward prefix define
\[
 B_y(s)=W_y^{1/2}(s)-3m_y^{1/2}(s)\ge0,\qquad
 J_{l,S_0}(y)=\min_{0\le s\le S_0}\{2B_y(s)+(l-s)_+\}.
\]
The first line of \eqref{eq:E14} gives \(x_s\le4D+2B_y(s)\). Since \(x_l\le
x_s+(l-s)_+\), on \(\Pi\)
\[
                           Z\le A\le4D+J_{l,S_0}(y).
\]
The event \(B=\{J_{l,S_0}(y)<v\}\) depends only on the short forward prefix,
so we may use it in \eqref{eq:E25}. The triangle inequality in \(L^2(dv)\)
applied to the first line, with integrated tail difference \(l\Delta\), gives
\[
 \left({\bf E}_{\rm phys}(A-J_{l,S_0})_+\right)^{1/2}
 \le \left({\bf E}_{\pi_y}(Z-J_{l,S_0})_+\right)^{1/2}+\sqrt{l\Delta}
 \le (2+\sqrt l)\sqrt{\Delta}. \tag{E27}\label{eq:E27}
\]
The first term on the middle line uses just one marginal even though its estimate used a
coupling. This avoids charging \(D\) separately for different choices of \(s\).

In one process \(y\) write \(W(t)=y_t-t/2\), \(W_p(s)=W(p+s)-W(p)\). Whenever the
interval fits, put
\[
 K_{l,S_0}(p)=\left(y[p-l,p]-
 \min_{0\le s\le S_0}
 \left\{2\left(W_p(s)-3\min_{0\le v\le s}W_p(v)\right)+(l-s)_+\right\}\right)_+.
\]
Thus by stationarity and \eqref{eq:E27},
\[
                 {\bf E}K_{l,S_0}(p)\le (2+\sqrt l)^2\Delta . \tag{E28}\label{eq:E28}
\]
This holds for the \(x\) process too. We use only lengths \(l+S_0\le9/20\). No joint law
for complete forward and backward histories is asserted.

\section{A quantitative gain without ergodicity}\label{sec:profile-gain}

If the mean cost were close to half, \eqref{eq:E28} would leave little
room for a rise followed by a fall of the centered cost. This makes
transitions out of a high block rare. The comparison across the time
origin then bounds the frequency of high blocks themselves. Put
\[
             b=\tfrac15,\qquad r=b/15=\tfrac1{75},\qquad
             v_0=b/40=\tfrac1{200}.
\]
Here \(b\) denotes time. A block of length \(b\) has centered increment
\(C=y[p,p+b]-b/2\). The three classes are high (\(C\ge r\)), low (\(C<-r\)), and middle
(\(-r\le C<r\)). Let their marginal high and low probabilities be \(p_H,p_L\). Write
\(t_0\) for the probability of a high block followed immediately by a nonhigh one. The
reverse transition from nonhigh to high has the same probability by stationarity of the
two marginals.

\subsection{A deterministic level-crossing estimate}

On a subinterval starting at \(i\), suppose \(W\) reaches a value \(M\) at
\(q\in[i,i+b]\), with \(M\) the maximum on \([i,q]\), \(W(i)\le M-R\), and \(W(j)\le
M-R\) for some \(q<j\le i+S_0\). For \(l=2R\), suppose the windows used to evaluate
\(K\) at points of \([i,i+b]\) fit inside the process. Then
\[
                     \int_i^{i+b} K_{2R,S_0}(p)\,dp\ge R^2/3 . \tag{E29}\label{eq:E29}
\]
For \(0<u<R\) choose the last point \(p\) at level \(M-u\) before \(q\) and the first
return after \(q\), at \(p+s\). Then \(W_p\ge0\) on \([0,s]\), \(W_p(s)=0\), \(s\le
S_0\). Since \(W\) is \(1/2\)-Lipschitz, \(s\ge4u\). If \(p-2R\ge i\), then
\(y[p-2R,p]=R+W(p)-W(p-2R)\ge R-u\). Otherwise \(y[p-2R,p]\ge y[i,p]\ge R-u\). Thus
\[
                    K_{2R,S_0}(p)\ge [R-u-(2R-4u)_+]_+ .
\]
The map \(u\mapsto p\) is decreasing and separates any two arguments by at least twice
their distance. The pushforward of \(du\) is consequently bounded by half Lebesgue
measure, first on intervals, then on Borel sets. Integrating gives
\[
 2\int_{R/3}^{R/2}(3u-R)\,du+2\int_{R/2}^R(R-u)\,du=R^2/3.
\]
In particular, if \(S_0=2b\), the selected points are charged only in the \emph{first}
block. We do not require the maximum over both blocks to be in that first block.

\subsection{Transition and valley probabilities}

Consider two consecutive blocks starting, for instance, at \(i=b\). On the event defining
\(t_0\) there are two ways for the second block to fail to be high. If the minimum of
\(W-W(i+b)\) in the second block is at most \(-r\), let
\(M\) be the maximum in the first block. Its rise from \(W(i)\) is at least \(r\) and the
subsequent fall is at least \(r\). Thus \eqref{eq:E29} with \(R=r,S_0=2b\)
bounds the probability of this case upon taking expectations in \eqref{eq:E28}.
Otherwise at the junction the forward \(B_y(b)\),
computed with the new origin, is at most \(4r\), since the second increment is less than
\(r\). Thus \(K_{b,b}(i+b)\ge b/2-7r\). Markov's inequality gives
\[
 t_0\le\left(\frac{3b(2+\sqrt{2r})^2}{r^2}
                +\frac{(2+\sqrt b)^2}{b/2-7r}\right)\Delta
                        <17000\Delta \tag{E30}\label{eq:E30}
\]
where a strict numerical coefficient bound is understood as a weak inequality if
\(\Delta=0\).

A valley in a block means that its minimum of \(W\) is at least \(v_0\) \emph{below both
endpoints}. Under reversal of the order of the increments the centered primitive becomes
a constant minus \(W\) in reversed time. Hence the event is a rise and fall in an
\(x\)-block, by \eqref{eq:E10} and stationarity for length \(b\). Apply \eqref{eq:E29}
in that process with \(R=v_0,S_0=b\), placing the block in the interior. Its probability
is at most
\[
                     \frac{3b(2+\sqrt{2v_0})^2}{v_0^2}\Delta
                                   \le106000\Delta. \tag{E31}\label{eq:E31}
\]
All lengths in \eqref{eq:E28} here fit since \(2b+2r<9/20\).

\subsection{High and low probabilities}

With \(l=S_0=b\), \eqref{eq:E25} relates two consecutive blocks to the
first and last of the five blocks in a full forward string. The
probability that the first is high and the fifth nonhigh is at most \(4t_0\), and
likewise with those two labels exchanged. In the physical test the preceding block and
the first forward block are consecutive. For almost every threshold
\(w\in(b/2-r,b/2+r)\), if the fifth block is high then \(Z=b-y[1-b,1]\le b/2-r\).
With \(B=\{\text{first block high}\}\) in the first line of \eqref{eq:E25}, the left side is
at least \(\sqrt{p_H-t_0}\), since two consecutive high blocks suffice. The first term
on the right is at most \(\sqrt{4t_0}\). Averaging the tail difference over this
threshold interval costs at most \(b\Delta/(2r)\) by nonnegativity and its integral over
\([0,b]\). Hence
\[
              p_H\le t_0+\left(\sqrt{4t_0}+
                                \sqrt{b\Delta/(2r)}\right)^2
                        \le87000\Delta . \tag{E32}\label{eq:E32}
\]
For the second line of \eqref{eq:E25} use \(B=\{\text{first block nonhigh}\}\) and
approach \(w=b/2-r\) from below. A low preceding block satisfies \(A<b/2-r\). On the
right \(Z\le w\) implies the fifth is high. Thus the probability of low followed by
nonhigh is at most \(4t_0\). Low followed by high costs at most \(t_0\), giving
\[
                           p_L\le5t_0\le85000\Delta . \tag{E33}\label{eq:E33}
\]
The one-sided thresholds here allow atoms at the class boundaries.

\subsection{The remaining two-block event}

The probability that two consecutive blocks are not both middle is at most
\(p_H+t_0+2p_L\), since the union of the two high events has probability \(p_H+t_0\).
When both are middle and the second has no valley, the minimum of its centered primitive
relative to the junction is at least \(\min(0,C)-v_0\), where \(C\) is its centered
increment. Then
\[
      B_y(b)\le C-3\min(0,C)+3v_0\le2r+3v_0 .
\]
The preceding cost is at least \(b/2-r\), so \(K_{b,b}\ge b/2-5r-6v_0=1/300\). This
event has probability at most \(1800\Delta\) by \eqref{eq:E28}. Combining
\eqref{eq:E30}--\eqref{eq:E33} yields
\[
 1\le(87{,}000+17{,}000+170{,}000+106{,}000+1{,}800)\Delta
   =381{,}800\Delta .
\]
In particular \(\Delta\ge1/400{,}000\). Recalling that
\(\Delta=2c-1\), we obtain the unconditional estimate \eqref{eq:E1}:
\[
 H(\mu)\ge c=\frac{1+\Delta}{2}\ge\frac12+\frac{1}{800{,}000}.
\]

\section{The component entropy inequality}\label{sec:profile-components}

For the component bound we do not need to count transitions. At the
midpoint the two orders of the fourth-moment estimate can be added,
and the excess of the slope over a prescribed level can be estimated
directly. We return to the chosen \(a\in[1/2,2/3]\) in \eqref{eq:E3},
\eqref{eq:E13} and \eqref{eq:E24}. Set \(s=1/2\). For \(p=x,y\) put
\[
             U_p=\int_0^s(a-p')_+,\qquad V_p=\int_0^s(p'-a)_+ .
\]
Since \(\sigma\ge a\), \(T_\sigma(x,s)\ge as-U_x\). We also have \(m_y^a(s)\ge-U_y\) and
\(W_y^a(s)=V_y-U_y\). The second line of \eqref{eq:E14} therefore implies
\[
 3D\ge as-\tfrac52(U_y+U_x)-(V_y+V_x).
\]
But \({\bf E}(U_y+U_x)=a-c+{\bf E}(V_y+V_x)\) and \({\bf E}(V_y+V_x)\le q_a\) by
\eqref{eq:E24}. Thus
\[
                 3(2c-1)\ge \tfrac52 c-2a-\tfrac72 q_a .
\]
Equivalently \(7(c+q_a)\ge6-4a\), which gives \eqref{eq:E2} since
\(c\le H(\mu)\). Taking \(a=6/11\) gives
\(H(\mu)+q_{6/11}\ge6/11\). For an ergodic \(\mu\) of entropy below \(6/11\), the excess
would vanish, a contradiction. The same argument gives the essential supremum assertion.
In particular if \(H(\mu)<6/11\) then
\[
    \lambda\{H(\eta)>6/11\}\ \ge\ \frac{6/11-H(\mu)}{1-6/11}.
\]
The bound \(H(\eta)\le1\) used here is recalled below.

\section{Zero-entropy mass and periodic orbits}\label{sec:profile-mass}

To turn the entropy gain into a bound on zero-entropy mass, we give the
complement the largest entropy it can carry. For completeness, we verify
directly that every invariant probability for this flow has entropy at most one. A
cover of \(X\) by at most \(C_\eta e^k\) sets of diameter \(<\eta\) over the first \(k\)
integer times is obtained in local frame coordinates. In the oriented cover write frames
as \(xg\) near \(x\) in \({\rm PSL}_2(\mathbb R)\). Relative displacement \(g\) evolves
to \(a_{-t}ga_t\), \(a_t={\rm diag}(e^{t/2},e^{-t/2})\). At every center a dynamical
ball of radius \(\eta/3\) contains the projection of a small matrix box with lower left
entry \(O_\eta(e^{-k})\) and the other two local coordinates in fixed sufficiently small
intervals, by this conjugation. Its Liouville volume is at least \(c_\eta e^{-k}\) by
the smooth density. This holds also downstairs. Packing disjoint smaller balls and
taking a maximal separated set proves the cover assertion with adjusted constants.

For a finite measurable partition with \(l\) labels take disjoint compact subsets of its
cells with total missed probability \(\epsilon\), and take \(\eta\) below their mutual
separations. The index of a covering set predicts each label, unless the trajectory at
that time misses the compacts. The entropy of \(k\) names is at most
\(\log(C_\eta e^k)+k(H_2(\epsilon)+\epsilon\log l)\) for small \(\epsilon\), by
recording error events and then labels on errors. Here \(H_2\) is binary entropy. Divide
by \(k\), let \(k\to\infty\) and then \(\epsilon\to0\).

The axes of deck transformations give only countably many periodic orbits. A finite
union with its conditional invariant probability has zero entropy since rotations on
circles have only linearly many refined intervals for interval partitions. Approximation
in measure and the same error-event inequality give this for arbitrary partitions. For a
convex combination of two invariant probabilities, recording the component costs at most
\(\log2\) in total, so the entropy rate is at most the corresponding average of their
entropies. Applying this first to finite unions, then increasing them to the periodic
set, gives \(h_{\rm KS}(\mu)\le1-a(\mu)\), proving the stated periodic bound. The same
argument with any invariant zero-entropy submeasure gives \(z(\mu)\le1/2-1/800{,}000\).

Here \(a(\mu)\) denotes total periodic mass, \(z(\mu)\) the supremum of masses of
invariant submeasures with zero entropy after normalization, and \(p(\mu)=\max\{p:\mu\ge
p m\}\). By affinity and ergodic decomposition, \(z(\mu)\) is the mass of the
zero-entropy components. Indeed the decomposition of any positive invariant submeasure,
rescaled back to its mass, is dominated by that of \(\mu\) by decomposing the complement
and using uniqueness.

This completes the proof of Theorem~\ref{thm:entropy}. In particular,
for any closed geodesic with oriented orbit probabilities
\(\delta_{\gamma^+},\delta_{\gamma^-}\), the measure
\[
 \tfrac12 m+\tfrac14\delta_{\gamma^+}+\tfrac14\delta_{\gamma^-}
\]
is excluded at little-\(o\) width. The transfer inequality in
Appendix~\ref{sec:transfer-app} alone would allow equality of the
periodic and Liouville weights in this example.

\section{What the estimates leave open}\label{sec:limits}

The upper and lower bounds have exponential decay in the scaled width,
but they do not determine the exponent. More precisely, the relative
entropy and filter estimates give
\[
 1\le\liminf_{b\to\infty}\frac{-\log\mathcal H_M(b)}b
 \le\limsup_{b\to\infty}\frac{-\log\mathcal H_M(b)}b
 \le\frac{2\pi}{\mathfrak p}<\frac{8\pi}{5}.
\]
Does this rate have a limit, and if so, is it independent of \(M\)?

Theorem~\ref{thm:entropy} leaves open the Rudnick--Sarnak quantum
unique ergodicity conjecture \cite{RS}. On a connected surface
Brooks's stronger conjecture for quasimodes
\cite[Conjecture~2 in the preprint]{Bro} would imply, by
Theorem~\ref{thm:structure}, that every flow-ergodic limit in
a fixed hard window is Liouville. Indeed the narrowed windows
give residual \(o(R/\log R)\) for \(-\Delta_g-R^2\), taking
\(R\) to be the new center. This is Brooks's convention with
\(r^2+1/4=R^2\). For a nonorientable surface, apply the conjecture
to normalized lifts of the narrowed states to the orientation double
cover and push the Liouville limit down.

Theorem~\ref{thm:entropy} also leaves open whether
an eigenfunction limit can give positive mass to a periodic orbit.
Indeed, if \(\mathcal P\) is the union of all periodic orbits, entropy
affinity gives \(h_\mu(g^1)\le1-\mu(\mathcal P)\). The periodic
orbits form a countable family, and the invariant restriction to their
union has entropy zero. Thus the bound proved here is
\(\mu(\mathcal P)\le z(\mu)\le1/2-1/800{,}000\).
Appendix~\ref{sec:transfer-app} relates this mass to the Liouville
weight, and Appendix~\ref{sec:obstructions} separates the limitations
of the scalar inequalities from those of the boundary kernel.
For comparison, Zhang's announcement
\cite{Zhang} treats a single closed geodesic with a universal gain,
and finite unions with a gain allowed to depend on the family.
The measure inequality stated in \cite{Rigel} for exact eigenfunctions
in its compact quotient model would give Liouville weight at least
one half. By itself it allows the equal mixture in the introduction.
Neither assertion is an input here. The fixed-width examples in \sect{packets} use
spectral superpositions and selected centers.

For the original exponential \(Z_R=R^{-H_R}\), a power-saving upper
bound at a single time beyond \(L\) for
\[
 \Tr\bigl(Z_R U(t) Z_R U(-t)\bigr)
 =\|Z_R^{1/2}U(t)Z_R^{1/2}\|_{\HS}^2
\]
remains open here. Equation~\eqref{eq:grid} allows different vectors
to have large return at different times. Equation~\eqref{eq:survival}
inserts a projection after each propagation, and
\eqref{eq:exponential} forms the exponential after compression or
averaging.

Even the infinite-time average of the displayed trace sees an order
of operations that the moving-center bound does not control. If
\(E_p\) projects onto the full eigenspace of frequency \(p\) in the
band, expansion of the finite sum gives
\[
 \lim_{T\to\infty}\frac1T\int_0^T
 \Tr(Z_R U(t)Z_R U(-t))\,dt
 =\sum_p\|E_p Z_R E_p\|_{\HS}^2 .
\]
For \(H=\operatorname{diag}(0,1)\) the unit vector
\(v=(1,1)/\sqrt2\) has \(\langle v,Hv\rangle=1/2\) and
\(\langle v,R^{-H}v\rangle=(1+R^{-1})/2\). Adding
\((2\log L/L)I\) to \(H\) makes the trace of its exponential
\(O(L^{-2})\) while retaining the discrepancy in powers of \(R\).

\clearpage
\appendix
\section{Transfer and logarithmic-width separation}\label{sec:transfer-app}

Whereas \eqref{eq:E1} bounds the total weight at entropy zero, the
following argument compares this weight to the Liouville part. It
applies also to the propagation of states with the weaker residual
\(o(h)\). No incidence estimate is used in this appendix.

\subsection{Statement, conventions and scope}\label{sec:transfer-statements}

Let \(M\) be a connected closed hyperbolic surface of curvature \(-1\), \(X=S^*M\),
\(G^t\) unit speed geodesic flow, \(m=\mu_L\) normalized Liouville measure and \(\iota\)
momentum reversal. We identify vectors and covectors by the metric.
With \(A=-\Delta_g\), \(P_h=h^2 A-1\) and \(L=\log(1/h)\), put
\[
 U_h(t)=\exp(-it P_h/(2h)),\qquad D_h=(L/h)\|P_h u_h\|_2 .
\]
The inputs are unit vectors in the domain of \(A\), complex unless specified. We use
\(h=\lambda^{-1/2}\) on an exact eigenstate. There is no arithmetic hypothesis.

For a flow-invariant probability \(\mu\) write
\[
 p(\mu)=\max\{b:\mu\ge b m\},\qquad
 z(\mu)=\sup\{\sigma(X):0\le\sigma\le\mu,\ \sigma\text{ invariant},
       \ h_{\rm KS}(\sigma/\sigma(X))=0\}.
\]
Include zero in the supremum. Entropy is for \(G^1\) and uses natural logarithms. The
absolutely continuous part of \(\mu\) is \(p(\mu)m\), by the ergodicity proved below.
Write \(a(\mu)\) for the total mass on \emph{all} closed orbits in \(X\). In particular
\(\alpha_\gamma=\mu(\gamma^+\cup\gamma^-)\) counts both directions. We have \(a(\mu)\le
z(\mu)\). There are only countably many such orbits, by lifting to axes of deck
transformations. A finite union with an invariant probability has entropy zero. On each
periodic circle the conditional measure is uniform length and any partition into
finitely many intervals has at most linearly many atoms in its \(n\)-fold refinement.
Arbitrary finite measurable partitions are approximated in measure by these. Indeed a
labeling error \(\epsilon\) for \(k\) labels costs at most the binary entropy of
\(\epsilon\) plus \(\epsilon\log k\) in conditional entropy per step, by first recording
the error event. A finite component label costs zero per step. Taking finite unions
increasing to the periodic set gives the inequality.

\begin{appthm}[Transfer]\label{thm:transfer1}
Suppose \(\|P_hu_h\|=o(h)\). On any common subsequence with measures \(\mu\) for \(u_h\)
and \(\mu_\pm\) for \(U_h(\pm L)u_h\),
\[
                  p(\mu_\pm)\ge z(\mu). \tag{A.1}\label{eq:A1}
\]
For example, if the input limit has zero entropy, both evolved limits are Liouville.
\end{appthm}

\begin{appthm}[Ordinary defect measures]\label{thm:transfer2}
For exact eigenfunctions, and even for \(D_h\to0\),
\[
             \mu\ge z(\mu)m\ge a(\mu)m. \tag{A.2}\label{eq:A2}
\]
In particular an entirely singular limit has no periodic mass. The same applies for
\(O(h^{1+\varepsilon})\) errors, with the same qualification about singularity. More
generally any limit with \(\|P_h u_h\|=o(h)\) satisfies
\[
 \liminf D_h\ \ge\
  2\big(\arcsin\sqrt{z(\mu)}-\arcsin\sqrt{p(\mu)}\big)_+. \tag{A.3}\label{eq:A3}
\]
All limits refer to the chosen sequence. These tests use ordinary measures with no
prescribed shrinking rate toward any orbit.
\end{appthm}

\begin{appthm}[Strict separation at logarithmic width]\label{thm:transfer3}
On \emph{each} such surface, for \emph{any} primitive closed geodesic and \(0<p<a,\
a+p<1,\ 0<\epsilon<1\), there are real unit quasimodes with \(D_h\to 2\pi\) whose
ordinary limit has
\[
 \begin{split}
 \mu &= p m+\tfrac a2(\delta_{\gamma^+}+\delta_{\gamma^-})+
                       (1-a-p)\rho,\\
 \rho &\perp m,\qquad a(\rho)=0,\qquad \iota_*\rho=\rho,\qquad
 h_{\rm KS}(\mu)\ \ge\ (1-a-p)(1-\epsilon).
 \end{split} \tag{A.4}\label{eq:A4}
\]
Here \(\delta\) denotes normalized orbit length. Every such limit has full support.
\emph{None} is a limit at \(o(h/L)\), by \eqref{eq:A2}. For example \(a=1/16,\ p=1/64,\
\epsilon=1/16\) give entropy at least \(885/1024\) and a gap \(a-p=3/64\) in the joint
mass test. Letting the three parameters decrease gives counterexamples to extending
\eqref{eq:A2} with entropy lower bounds arbitrarily close to one. The separation can
also be expressed by the single statistic \(a(\mu)-p(\mu)\), always nonpositive at
little-\(o\) width. No lower bound on \(a\) relative to an entropy deficit is needed to
apply \eqref{eq:A2}.
\end{appthm}

\begin{appthm}[A single fixed observable]\label{thm:transfer4}
There is a real smooth reversal-even \(f:X\to[-1,1]\), fixed independently of \(h\),
such that
\[
 \begin{split}
 \limsup_{h\downarrow0}\ \sup_{\|u\|=1,\ L\|P_hu\|/h\le1/10}
      \langle u,{\rm Op}_h(f)u\rangle &\le 21/400,\\
 \lim_{h\to0}\langle v_h,{\rm Op}_h(f)v_h\rangle
                                      &\ge 3/16 .
 \end{split} \tag{A.S}\label{eq:AS}
\]
Here use self-adjoint quantization with a smooth compact extension near the shell,
ignore empty constraint sets, and take \(v_h\) in the second line to be the
\emph{examples} from \eqref{eq:A4} with \(a=1/5,\ p=1/100,\ \epsilon=1/25\). Their
entropy is at least \(474/625>3/4\). The gap is at least \(27/200>1/8\). In particular
the upper bound covers the largest eigenvalue of the compression to each exact Laplace
eigenspace in the high energy limit. Both inequalities are for an ordinary fixed test.
Even with \emph{hard spectral support} \(|P_h|\le512\pi h/L\) about actual eigenvalue
centers the examples can achieve a gap at least \(407/3200>1/8\), full support, positive
periodic mass and entropy above \(3/4\) (\sect{transfer-observable}).
\end{appthm}

The joint restriction on periodic and absolutely continuous weights is independent of
the entropy argument in Theorem~\ref{thm:entropy}.

\subsubsection{Normal coordinates and the choice of flux}

The normal metric around a geodesic is \(dr^2+\cosh^2 r\,ds^2\), by the normal Jacobi
field. Thus the mode equation is
\[
 -u_{rr}-\tanh r\,u_r+(k^2\operatorname{sech}^2r-\lambda)u=0.
\]
At \(k=8,\lambda=64,\ u(0)=1,\ u_r(0)=1+2i\) it gives \(u_{rr}(0)=0,\
u_{rrr}(0)=-1-2i\). The \(r^2\) coefficient in \(|u|^2\cosh r\) is \(11/2\). The
conserved signed current \(h\cosh r\,\operatorname{Im}(\bar u u_r)\) is \(1/4\). The sum
of outward signed currents is zero. A mass formula with the signed flux in the
denominator and coefficient \(1/\pi\) is therefore not well defined. With total incoming
intensity as in \sect{transfer-packets} the coefficient at bounded crest detuning is
one.

\subsubsection{Two transverse scales in the transfer argument}

A small patch of an incoming defect measure supplies an outgoing solution in polar
coordinates on the cover, with its angular amplitudes extracted from the actual state.
We follow it by a time \(L-\log K\), where \(K\) is fixed as \(h\to0\). The propagation
error is small even after summing over sheets. At the other end, a transverse width much
smaller than \(1/K\) makes the angular envelope almost constant along the expanding
horocycles. Transverse gaps much larger than \(1/K\) make distinct lifts oscillate
relative to one another. Zero entropy supplies \emph{both} scales for almost all the
mass of the chosen submeasure. This use of angular phases and of one specified input is
important. The proof does not replace the input by all vectors in a fixed logarithmic
spectral window.

\subsection{Basic analytic and geometric facts}\label{sec:transfer-calculus}

The transfer argument will produce a measure invariant under expanding
horocycles. Averaging by the geodesic flow preserves this symmetry and
determines the measure up to its mass. We give the dynamical and
semiclassical facts needed for this argument independently of the strict
entropy bound.

For a finite measurable partition \(\mathcal Q\), its \(n\)-step names record the cells
visited at times \(0,\ldots,n-1\). The partition entropy is \(-\sum_i b_i\log b_i\) for
cell probabilities \(b_i\), with zero summands at zero. The name entropy divided by
\(n\) converges for an invariant probability by subadditivity. Indeed the chain rule
bounds the entropy of two consecutive blocks by the sum of the two separate entropies,
and division into blocks of any fixed length shows that the limiting upper ratio is at
most the infimum of the ratios. The supremum of the resulting rates over finite
partitions is \(h_{\rm KS}\).

On an oriented surface identify \(X=\Gamma\backslash{\rm PSL}_2(\mathbb R)\) by the
image of the upward vector at \(i\). This follows from simple transitivity on unit
frames. Right translation by \(a_t=\operatorname{diag}(e^{t/2},e^{-t/2})\) is \(G^t\).
Liouville volume is Haar by isometry invariance (the group is unimodular, also seen from
the determinant of its adjoint action). For a geodesic-invariant function in \(L^2(m)\),
the norm of its difference from a unipotent translate is unchanged by conjugating the
unipotent by any \(a_t\). Upper and lower unipotents each contract to the identity in
one time direction. Strong continuity, first on continuous functions and then by
density, makes the differences zero. The two subgroups generate by elimination.
Invariance by the group implies constancy, for example by smoothing by group
convolution. This proves ergodicity, and applying it to truncations of invariant
densities proves the assertion about \(p\).

We may prove \eqref{eq:A1} on the orientation double cover in the nonorientable case.
Lift a unit input with the factor \(1/\sqrt2\). The measures lift with uniform fibers,
by local isometry and deck symmetry, and so do invariant submeasures. Such a lift
preserves zero entropy. To see this, label the two sheets measurably, project a finite
partition by recording its two fiber labels on the base, and record also the permutation
of the sheets at the next unit step. The names upstairs are determined by these base
names and the initial sheet, costing at most \(\log 2\) extra in total. Project the
resulting domination back down. The examples in \sect{transfer-approximation} will be
constructed also for this case.

On the oriented cover the two invariances determine the transverse
measure through the Poisson kernel.

\begin{applemma}\label{lem:horocycle}
A finite positive measure on \(X\) invariant by \(G^t\) and the expanding horocycle
group is a multiple of \(m\).
\end{applemma}

On lifting the measure locally and periodically to \(S^*\mathbb H^2\),
we use coordinates \((z,b)\) consisting of the base point and the
\emph{past} endpoint on the circle. In the disk let
\[
                  H(z,b)=\frac{1-|z|^2}{|z-b|^2}.
\]
The two flows preserve \(b\), are divergence free for Haar and span the two-dimensional
leaf at fixed \(b\). In these coordinates Haar is proportional to \(H(z,b)\,d{\rm
vol}(z)\,db\) for uniform boundary probability \(db\). This follows by differentiating
the disk isometry taking \(z\) to the origin on the boundary. Invariance thus gives the
local form
\(H(z,b)\,d{\rm vol}(z)\,d\kappa(b)\).
In detail, divide the measure as a coordinate distribution by the smooth Haar density.
Its distributional derivatives along the two fields vanish by the divergence identities.
Smooth linear combinations give zero coordinate derivatives in both base directions. A
distribution with those derivatives zero is constant in the base variables, by local
convolution, and the resulting transverse distribution is positive. Patching on the
connected disk gives one \(\kappa\), finite by local finiteness over a compact disk and
compactness of the circle. The base density \(\int H(z,b)d\kappa(b)\) is harmonic, by
the Poisson kernel formula or its geometric series, and descends to a compact surface.
It is constant by integration by parts. Expanding the kernel on circles about zero then
shows every nonconstant Fourier coefficient of \(\kappa\) vanishes. This proves the
lemma.

\subsubsection{Fixed-scale calculus used here}

In coordinates conjugate by the square root of the volume density. For a smooth compact
symbol use the local kernel
\[
 (2\pi h)^{-2}\int e^{i(x-y)\cdot\xi/h} b(x,\xi)\,d\xi
\]
with interior cutoffs and a squared partition of unity. We recall the justifications to
specify the precision used. Integration by parts bounds the kernel, also for smooth
compact amplitudes depending on \(y\), by \(C_Nh^{-2}(1+|x-y|/h)^{-N}\). Its absolute
moments of order \(k\) cost \(O(h^k)\) on either side. Schur's inequality gives uniform
norm bounds and replacement of smooth amplitudes by their diagonal at cost \(O(h)\). A
coordinate change factors the difference of coordinates into the averaged Jacobian times
\(x-y\). Change the covector by its transpose and take the diagonal, where the density
and Jacobian factors cancel. The part off a small diagonal is negligible by the kernel
bound. Freezing the second base variable of a product at the first and using Fourier
inversion gives the product symbol with \(O(h)\) error. The adjoint has the conjugate
symbol by the same diagonal rule.

For \(p_0=|\xi|_x^2\), composing with \(h^2 A\) gives principal symbol \(p_0 b\), and
the commutator \([h^2 A,{\rm Op}_h b]\) gives
\((h/i)(\partial_\xi p_0\,\partial_x b-\partial_x p_0\,\partial_\xi b)+O(h^2)\).
Indeed differentiation of the left kernel gives the first correction from the amplitude.
On the right expand each differential coefficient at \(x\) and integrate \(y-x\) by
parts in frequency to give the second correction. The order-\(h\) differential symbol
cancels. Quadratic Taylor remainders cost \(O(h^2)\) by the same kernel moments,
including derivatives of the differences since each lost factor comes with \(h\). The
cutoffs recombine by the product rule.

Subsequence limits on a countable dense collection of tests are measures by positivity
on squares, approximation of nonnegative tests by cutoff squares using
\(\sqrt{b+\epsilon}\), and the kernel bounds in smooth seminorms. The \(h\nabla\) bound
from the equation and Plancherel give an \(O(R^{-2})\) bound on squared mass at
\(|hD|>R\) in each localized chart. This proves tightness and identifies base marginals.
For \(o(h)\) errors composition gives the unit shell, and the commutator gives
invariance by integration along the flow. These facts apply to \(U_h(t_h)u_h\) since the
residual norm is preserved. Conjugation reverses momentum. Tests on a fixed bounded
region on the cover use the locally lifted measure, by subdivision. We will also use
bounded smooth angular multipliers in a compact annulus. Fourier series multipliers of
the form \(\beta(hD_\theta)\), \(D_\theta=-i\partial_\theta\), have the same local
calculus in \(\theta\), by periodizing the one-dimensional kernel. A bounded symbol with
compact angular frequency support and no radial frequency dependence can be used there
by cutting radial frequencies off at \(R\) and then using tightness. For terms
containing one \(hD_r\) on the input we will use the local bound on two scaled
derivatives. It follows on compact interior charts from the equation, or in the angular
bands below directly from the radial equation, which bounds \(h^2\partial_r^2\) there.
This justifies the same cutoff removal for quadratic expressions in the first
derivatives.

\subsection{Polar coordinates and extraction from one input}\label{sec:transfer-extraction}

To follow a piece of the given state we must first isolate its outgoing
part without changing its angular phases. On the universal cover we use
polar coordinates \((r,\theta)\) about a point \(o\) with a
marked direction \(\theta=0\). All polar centers used below are chosen at a fixed small
distance \(r_*>0\) behind the middle of a source segment. We work on a fixed compact
annulus about \(r_*\), inside \(r>r_*/2\), allowing slightly larger annuli for cutoffs.
The metric is \(dr^2+\sinh^2 r\,d\theta^2\). Write \(s=\sinh r,\ j=hn\) for
\(n\in\mathbb Z\), and take the orthonormal basis \(e_n=e^{in\theta}/\sqrt{2\pi}\) for
the angular variable. The coefficients \(v_n\) of \(s^{1/2}u_h\) solve
\[
 (-h^2\partial_r^2-q^2+h^2 V)v_n=f_n,\qquad
 q=q(r,j)=\sqrt{1-j^2/s^2},\quad V(r)=(1-s^{-2})/4, \tag{A.5}\label{eq:A5}
\]
where \(f_n\) are the coefficients of \(s^{1/2}P_hu_h\). This is direct conjugation of
the polar divergence formula. For sufficiently small \(j_0>0\), \(q\) is bounded below uniformly
for \(r\ge r_*/2,\ |j|\le j_0\). We use only this band. Define
\[
 \begin{split}
 S(r,j)&=r+\int_r^\infty(1-q(v,j))\,dv,\\
 y(r,j)&=r-\int_r^\infty(q(v,j)^{-1}-1)\,dv,\qquad
 \vartheta=\theta+S_j(r,j).
 \end{split} \tag{A.6}\label{eq:A6}
\]
In particular \(S_r=q,\ y_r=1/q,\ S_{jr}=-j/(q s^2)\). On the outgoing unit shell the
coordinates \((y,\vartheta,j)\) are flow coordinates, since \(\dot r=q,\
\dot\theta=j/s^2,\ \dot j=0\). The three functions in \eqref{eq:A6} differ from
\(r,r,\theta\), respectively, by \(O(e^{-2r})\) at infinity, also with any fixed number
of derivatives. Shrink \(j_0\) and the chosen \(y\)-interval about \(r_*\) so that the
inverse radius for its closure lies strictly inside the initial annulus. We use this
interval for all longitudinal cutoffs.

\begin{applemma}[Angular data]\label{lem:angular-data}
There are bounded \(\ell^2\) arrays \(c_n,d_n\), extended by zero outside the band, such
that on the initial annulus
\[
 v_n=q^{-1/2}\big(c_n e^{iS/h}+d_n e^{-iS/h}\big)+o(1), \tag{A.7}\label{eq:A7}
\]
where the error and its \(h\partial_r\) derivative tend to zero in the square-integrated
\(\ell^2\) norm in \(r\) within the band. Write \(c(\theta)=\sum c_n e_n(\theta)\). For
every smooth \(B(\vartheta,j)\) supported strictly inside the band and every smooth
longitudinal cutoff \(g\) compactly supported as above,
\[
 \left(\int g(y)\,dy\right)\lim_{h\to0}
     \langle c,B(\theta,hD_\theta)c\rangle
       =\int_{\rm out} g(y) B(\vartheta,j)\,d\widetilde\mu. \tag{A.8}\label{eq:A8}
\]
The tilde denotes local lifting of the input measure to the cover. The integral is on
the annulus with positive radial momentum and is zero outside the indicated supports.
Inner products are linear in their second entry.
\end{applemma}

To prove \eqref{eq:A7}, use the two columns \(q^{-1/2}e^{\pm iS/h}\) with their
\(h\partial_r\) derivatives. Their determinant is \(-2i\) and they and their inverse are
uniformly bounded. Each first row solves \eqref{eq:A5} with residual \(h^2 e^{\pm
iS/h}[-(q^{-1/2})''+V q^{-1/2}]\). Variation of coefficients gives derivative of the
coefficient vector bounded by \(C(h|(v_n,hv_n')|+|f_n|/h)\). The \(L^2\) norm over the
annulus and the band tends to zero, by bounded local multiplicity, the energy bound and
the hypothesis on the residual. Replacing the two coefficients by their radial averages
gives \eqref{eq:A7}, by the fundamental theorem of calculus. This also proves the
boundedness claimed.

For \eqref{eq:A8} project onto the outgoing term by using
\[
                    w_n=(v_n+q^{-1}hD_r v_n)/2 .
\]
On compact subbands this equals \(q^{-1/2}c_n e^{iS/h}+o(1)\) in the same \(L^2\) norm
without differentiation. Its leading multiplier on the shell is one for outgoing and
zero for incoming, since \(D_r=-i\partial_r\). Insert a smooth band cutoff equal to one
near the tests. The bound for \(h^2\partial_r^2\) on this band follows by summing
\eqref{eq:A5} in squared norm. After radial localization it implies that the norm of the
\(|hD_r|>R\) part of \(w\) is \(O(1/R)\), by applying Plancherel to one scaled
derivative of \(w\). Thus the test calculation uses only fixed compact frequency cutoffs
followed by \(R\to\infty\). Test \(w\) against the angular symbol
\(g(y(r,j))B(\theta+S_j(r,j),j)\) and integrate in \(r\). The calculus of
\sect{transfer-calculus} gives the right side of \eqref{eq:A8}. For
\(B=e^{ik\vartheta}\beta(j)\) the coefficient pairing is \(\bar c_{n+k}c_n\), and the
combined phase is
\[
 \exp\left(i\frac{S(r,j)-S(r,j+hk)}h+ikS_j(r,j)\right)=1+O_k(h).
\]
The product of the two radial amplitudes is \(q(r,j)^{-1}+O_k(h)\). Since \(dy=dr/q\),
this gives the left side before passage to the limit up to \(o(1)\). Smooth Fourier
series sum by absolute bounds, or by truncating first. Choosing one \(g\) of integral
one proves existence of the limit. This verifies \eqref{eq:A8} including its angular
sign.

\subsection{Transport by a logarithmic time}\label{sec:transfer-transport}

The angular data determine an approximate solution on the cover.
We estimate its error there before summing over sheets, since their
number grows exponentially with time.

For real smooth \(0\le \beta,\chi,g\le1\) supported respectively in the interior of the
band, a short angular interval about zero and the longitudinal interval, put
\[
 F(\theta)=\chi(\theta)\beta(hD_\theta)c,\qquad
 b=g(y)\chi(\vartheta)\beta(j)
\]
with \(b\) set to zero off the outgoing patch. The support is taken small enough to
project injectively from the cover in \(X\). We also denote the projected function by
\(b\). We discard from \(F\) the Fourier coefficients outside \(|hn|\le j_0\), writing
\(F_n^0\) for the retained array. The discarded norm is \(O_N(h^N)\) for any \(N\) by
the positive frequency margin and rapid decay of the Fourier coefficients of \(\chi\).
Our approximate solution, supported away from the center and extended by zero, is
\[
 W(t,r,\theta)=s^{-1/2}\!
        \sum_{|hn|\le j_0} e_n(\theta) e^{iS(r,hn)/h}
                  q(r,hn)^{-1/2}g(y(r,hn)-t) F_n^0 . \tag{A.9}\label{eq:A9}
\]
Only \(t\ge0\) is used. The sum over lifts of a compactly supported field \(W\) will be
written \(\mathcal P W\). It acts by summation, with no averaging factor.

The three limiting normalizations are
\[
 \begin{split}
 \lim\langle u_h,\mathcal P W(0)\rangle &=\int b\,d\mu,\\
 \lim \|F\|^2\int g^2\,dy &=\int b^2\,d\mu,\\
 \lim \|(hD_\theta)^l F\|^2\int g^2\,dy &=\int j^{2l} b^2\,d\mu
                        \quad(l=1,2,\dots).
 \end{split} \tag{A.10}\label{eq:A10}
\]
For the first, lift the pairing, use \eqref{eq:A7} and integrate. The opposite phase
costs \(O(h)\) by one integration by parts with derivative \(2q\) bounded below. The
remaining term is \((\int g)\langle c,F\rangle+o(1)\), giving the result by
\eqref{eq:A8}. For the other two, commute scaled derivatives past \(\chi\) at cost
\(O_l(h)\) on the bounded band, and commute a smooth multiplier past \(\chi^2\) at cost
\(O(h)\) by the Fourier series and the mean value theorem. Applying \eqref{eq:A8} with
\(g^2\) now gives \eqref{eq:A10} for every fixed choice of the patch. In particular
derivative estimates can be summed with the \emph{local masses} on their right sides.

Fix \(K\ge1\), independent of \(h\), and let \(T=L-\log K\). We claim
\[
 \left\|U_h(T)\mathcal P W(0)-\mathcal P V_T\right\|_2=o(1),
 \quad V_T=s^{-1/2}e^{ir/h}g(r-T)F(\theta). \tag{A.11}\label{eq:A11}
\]
Indeed \((\partial_t+q\partial_r+q_r/2)[q^{-1/2}g(y-t)]=0\). Thus in
\(i\partial_t-P_h/(2h)\) the order \(h^{-1}\) and order one terms cancel. The remaining
term has cover norm \(O(h)\) by Parseval, uniform radial derivative bounds of the
amplitudes through order two, and support in \(r=t+O(1)\). In that annulus the
multiplicity of the cover over any base point is \(O(e^t)\) since the lifts are
uniformly separated and a disk of radius \(t+O(1)\) has area \(O(e^t)\). By
Cauchy-Schwarz the norm cost of summation is at most \(C e^{t/2}\). Local isometry
commutes with the equation. Integrating the pushed error against the unitary evolution
costs \(O(h e^{T/2})=o(1)\). At time \(T\) the replacement of \eqref{eq:A9} by \(V_T\)
on the cover costs \(O(e^{-2T}/h)+O_N(h^N)\), using \eqref{eq:A6}, Parseval and the
discarded tail. After the same multiplicity bound the cost is \(O(K^{3/2}\sqrt
h)+o(1)\). This proves \eqref{eq:A11}. No long-time symbol calculus was used.

For a fixed finite collection of these patches with disjoint supports in \(X\) write
\(b_*=\sum_i b_i,\ V=\sum_i\mathcal P V_{i,T}\). As \(\|U_h(L)u_h-U_h(T)u_h\|\le (\log
K)\|P_h u_h\|/(2h)=o(1)\), unitarity, \eqref{eq:A10} and \eqref{eq:A11} give
\[
             \lim\langle U_h(L)u_h,V\rangle=\int b_*\,d\mu. \tag{A.12}\label{eq:A12}
\]
The validity for each fixed collection suffices. We now analyze the interference in
\(V\).

\subsection{Interference and the limiting horocycle symmetry}\label{sec:transfer-symmetry}

Separation of sources will control the cross terms, whereas the width
of each source will control the variation along a horocycle. These
two estimates must be uniform in the number of sources.
Here and in \sect{transfer-patches} we use a fixed finite collection of small flow
boxes, with smaller closed boxes inside injective charts. The longitudinal cutoffs
\(g_i\) in \eqref{eq:A9} come from a fixed finite list of nonzero functions, one per
box. The transverse cutoffs can vary. Suppose the lifted source supports,
\emph{including their different deck translates}, are pairwise at distance at least
\(d>0\) in the unit bundle of the cover, using the Sasaki metric. It suffices to have
this for their radial parts \(j=0\) with \(\theta\in{\rm supp}\,\chi_i\) and \(r\in{\rm
supp}\,g_i\). We arrange \(\beta_i(0)=1\). Suppose also that \({\rm
supp}\,\beta_i\subset[-\delta,\delta]\), with \(K\delta\le1\).

Write \(V\) in an injective coordinate chart as the sum of terms \(e^{ir_\ell/h}A_\ell\)
over all contributing sheets, with
\[
 A_\ell=(\sinh r_\ell)^{-1/2}g_i(r_\ell-T)F_i(\theta_\ell).
\]
View \(|A_\ell|^2\,d{\rm vol}\) on the graph \((x,dr_\ell)\) and add over sheets. This
defines a positive measure \(\nu_h\) on \(X\), independently of charts. It has total
mass tending to \(B=\int b_*^2d\mu\) by \eqref{eq:A10} and disjointness. We prove two
estimates. For fixed smooth test symbol \(a\) compactly supported in the cotangent
bundle, and also for the identity,
\[
 \limsup_h\left|\langle V,{\rm Op}_h(a)V\rangle-\nu_h(a)\right|
                      \le C_a(Kd)^{-3} B. \tag{A.13}\label{eq:A13}
\]
If \(Y\) is the generator of an expanding horocycle translation, normalized as below,
then
\[
                   \limsup_h |\nu_h(Ya)|\le C_a K\delta B. \tag{A.14}\label{eq:A14}
\]
Constants may depend on the fixed boxes, their longitudinal cutoffs and the test but are
independent of the transverse cutoffs, their number, \(K,d,\delta\). The limit in \(h\)
always comes first.

\paragraph{Angular separation of the sheets.} A contributing radial vector \((x,dr_\ell)\)
followed backward by \(T\) reaches exactly the radial source with coordinates \(r_\ell-T,\theta_\ell\).
In particular any two distinct sheets meeting at \(x\) give distinct separated lifted
sources. The Lipschitz constant of \(G^{-T}\) in the Sasaki metric is at most \(C e^T\)
by the equations for normal Jacobi fields \(J''=J\) and the longitudinal flow direction.
Thus at any overlap
\[
             |dr_\ell-dr_k|\ \ge\ c\,d e^{-T}=c\,d K h. \tag{A.15}\label{eq:A15}
\]
Metric norms or uniformly comparable chart norms give the same estimate. All derivatives
of \(r_\ell\) of fixed positive order are bounded there, and
\[
     |\partial^\alpha(r_\ell-r_k)|\le C_\alpha |dr_\ell-dr_k|,
                               \qquad |\alpha|\ge1. \tag{A.16}\label{eq:A16}
\]
Indeed the Hessian of distance is \(\coth r\,(\mathrm{metric}-dr\otimes dr)\) by the
polar metric. Its higher derivatives are obtained by differentiation, with all
derivatives of \(\coth r-1\) of size \(O(e^{-2T})\). Differences of the resulting smooth
expressions are \(O_\alpha(|dr_\ell-dr_k|+e^{-2T})\). For fixed parameters the second
term is absorbed by \eqref{eq:A15} for sufficiently small \(h\). This is one reason for
the order of limits.

\paragraph{Summing the amplitude derivatives.} For each fixed integer \(k\), in a finite base atlas, with
smooth localizations understood,
\[
 \limsup_h\sum_\ell\sum_{|\alpha|\le k}\|\partial^\alpha A_\ell\|_2^2
                       \le C_k B. \tag{A.17}\label{eq:A17}
\]
Indeed in the polar orthonormal frame \(\partial_r,(\sinh r)^{-1}\partial_\theta\) the
connection coefficients and their derivatives are bounded at these radii. Each angular
derivative of \(F_i\) costs a factor \(C e^{-T}=CKh\) in front of the unscaled
derivative. Radial derivatives land on \(g_i\) or the powers of \(\sinh r\), with
bounded relative coefficients for the latter. Summing squared norms over lifts
integrates on the cover. Each term is bounded by a constant times
\(K^{2l}\|(hD_\theta)^l F_i\|^2\int g_i^2\)
for some \(l\le k\), with constants allowing the fixed ratios of the derivative norms of
\(g_i\) to its norm. Equation \eqref{eq:A10} and \(K\delta\le1\) give \eqref{eq:A17}.

\paragraph{Cancellation between distinct sheets.} In a chart \({\rm Op}_h(a)\) on one such wave can be
replaced by multiplication by \(a(x,dr_\ell)\) up to an \(L^2\) error \(C_a
h\|A_\ell\|_{H^1}\) on a slightly larger chart, with smooth cutoffs. For this assertion
insert the kernel from \sect{transfer-calculus}. Linearize the phase about \(x\),
costing \(C|x-y|^2/h\) inside the integrand, and replace the amplitude at \(y\) by its
value at \(x\) using the \(L^2\) translation estimate. The two costs are \(O(h)\) by the
kernel moments. Local cutoffs permit the calculation with bounded phase derivatives
throughout an enlarged chart since the radius there is \(T+O(1)\). There are \(O_{\rm
fixed}(e^T)\) terms for the fixed collection, by disk packing. Thus the norm of the
summed error tends to zero by \eqref{eq:A17} and Cauchy-Schwarz. The bound
\(\|V\|=O(1)\) follows first by the following cross term calculation with the identity.

For two distinct sheets integrate the cross product against \(e^{i(r_\ell-r_k)/h}\)
three times by parts, with vector field
\((h/i)\nabla(r_\ell-r_k)/|\nabla(r_\ell-r_k)|^2\)
in chart coordinates. On the support, \eqref{eq:A16} bounds derivatives of the
coefficient with \(h\) removed by \(C/|dr_\ell-dr_k|\) through each needed order. The
vector field can be used just on an open neighborhood of the joint support, by
\eqref{eq:A15}. Derivatives of \(a(x,dr_\ell)\), volume and chart cutoffs are bounded.
This bounds the absolute integral by
\[
 C_a\int (h/|dr_\ell-dr_k|)^3
       \Big(\sum_{|\alpha|\le3}|\partial^\alpha A_\ell|\Big)
       \Big(\sum_{|\alpha|\le3}|\partial^\alpha A_k|\Big)\,dx
\]
on the overlap. At each point the participating directions lie on a unit circle with
spacing \eqref{eq:A15}. The row sum of the first factor over other sheets is bounded by
\(C(Kd)^{-3}\sum_{j\ge1}j^{-3}\), by ordering along each half-circle. Using \(2xy\le
x^2+y^2\) and \eqref{eq:A17} proves \eqref{eq:A13}. This argument keeps the complex
interference in \eqref{eq:A12}, even for a large collection of sources.

\paragraph{Variation along a horocycle.} In the connection splitting we normalize
the expanding field \(Y\) so that its horizontal and vertical components both
equal the positive unit normal to the velocity. Its Jacobi data are \((J,J')=(1,1)\), so
it expands by \(e^t\) under geodesic flow. In the frame model it is a constant multiple
of the lower unipotent generator, since that is the expanding line for the derivative of
right translation by \(a_t\). The lifted angular derivative on each graph, divided by
\(\sinh r\), has data \((1,\coth r)\). Thus \(Ya\) there differs by \(O_a(e^{-2T})\)
from this derivative of the pulled test. In polar variables the measure on the graph is
\(|g_i(r-T)|^2|F_i(\theta)|^2dr\,d\theta\). Integrate in \(\theta\) by parts on the
whole circle, using the lifted test. The cost is at most
\[
 C_a K\sum_i \|g_i\|_2^2\|F_i\|_2\|hD_\theta F_i\|_2 .
\]
Equation \eqref{eq:A10} proves \eqref{eq:A14}.

\subsection{Why zero entropy supplies separated patches}\label{sec:transfer-patches}

Fix a nonzero invariant \(\sigma\le\mu\) with \(h_{\rm KS}(\sigma/\sigma(X))=0\), and a
tolerance \(\epsilon>0\). We show how to arrange the preceding construction with fixed
boxes and longitudinal cutoffs, and a sequence of finite patch collections satisfying
\[
 \int b_*^2\,d\mu\ge \sigma(X)-\epsilon,\qquad
        Kd\longrightarrow\infty,\qquad K\delta\longrightarrow0. \tag{A.18}\label{eq:A18}
\]

We first isolate disjoint, compactly separated small flow boxes capturing all but
an arbitrarily small \(\sigma\)-mass, with room in larger injective charts. A box has coordinates
\((t,w)\) given by flowing a small transversal \(w\in\mathbb R^2\) for times \(t\) in a
short interval about zero. To justify the choice, cover by finitely many such charts,
assign points successively to the first chart and take disjoint compact subsets of these
assignments losing arbitrarily little mass by regularity. In disjoint neighborhoods of
the compacts subdivide in the respective coordinates into small rectangles, choosing
boundaries of zero mass by moving grid origins. Shrink the finitely many relevant
rectangles a little for positive margins and separation. Recenter the times. The boxes
can have any required small maximum diameter. Work with slightly smaller compact
rectangles inside them still losing arbitrarily little mass. All selections below count
the measure restricted to these inner rectangles.

For a center point on a transversal set \(o\) by following that frame back by \(r_*\),
and aim its polar zero angle at the point. Around this segment the coordinates of
\sect{transfer-extraction} are smooth, with the central segment
\((y,\vartheta,j)=(r_*+t,0,0)\). This follows directly from the formulas and
\(y_r=1/q\). Transitions between the two sets of flow coordinates have transverse part
independent of \(t\) and time component \(y=r_*+t+O(|w-w_{\rm center}|)\), with uniform
local bi-Lipschitz bounds for the transverse change by compactness. We fix \(g\) supported
inside the available time interval shifted by \(r_*\), equal to one on a neighborhood of
the inner time interval. A square of transverse diameter \(u\)
about the selected point can be covered on the inner rectangle by
\(\chi(\vartheta)\beta(j)=1\), with support in \(|\vartheta|,|j|\le C u\), and hence
within \(C' u\) in the initial transversal. This holds for all sufficiently small \(u\).
The support stays within the larger boxes by the margins, with \(\beta(0)=1\). The polar
image used here is just the short radial interval and angular patch in one lift.

We detail the entropy and packing argument. For each positive-mass inner rectangle let
\(\lambda\) be its normalized transverse marginal of \(\sigma\). For the square grid
\({\cal Q}_n\) of side \(2^{-n}\) in this transversal, with \emph{any} translation, the
Shannon entropy satisfies
\[
                        H_\lambda({\cal Q}_n)=o(n) \tag{A.19}\label{eq:A19}
\]
uniformly over translations. Indeed, for a finite measurable partition of \(X\) of sufficiently
small diameter, the names from \(-m_1\) to \(m_1\), \(m_1=\lceil n\log2\rceil\), have
entropy \(o(n)\) by invariance and the definition of zero entropy. Conditioning on the
rectangle multiplies the upper bound by at most the reciprocal of its probability, since
average conditional entropy is at most unconditional entropy. Each name within the
rectangle has transverse diameter \(O(e^{-m_1})\). Indeed two such trajectories lift
consistently close over the interval. Starting with close lifts at time zero, we have a
uniform derivative bound for flow times of magnitude at most one. At each next integer,
smallness of the partition diameter and the positive injectivity radius force the close
lift to be the one obtained by continuation. With the lifted frames written \(x,xg\),
the matrices \(a_{-k}ga_k\) stay near the identity at integers \(|k|\le m_1\). Both
off-diagonal entries of \(g\) are \(O(e^{-m_1})\), using the two endpoints, so \(g\) is
within \(O(e^{-m_1})\) of a small diagonal translation. This changes the transverse
coordinate by at most \(C e^{-m_1}\) in an enlarged flow box. Thus any name meets
boundedly many grid cells independently of the shift. The chain rule for finite entropy
proves \eqref{eq:A19}. The entropy rules used here follow by writing each joint
probability as marginal times conditional probability, and by concavity of \(-x\log x\).

We shall discard a boundary strip of small fixed relative width \(\kappa>0\).
For an integer \(m_2\) to be made large, the grids in each chart have the
same translation at all levels. For a coarse side \(s_0=2^{-n}\)
the refinement to side \(2^{-m_2}s_0\) has conditional entropy
\[
                  H_\lambda({\cal Q}_{n+m_2})-H_\lambda({\cal Q}_n).
\]
Averaged over \(n=N,\ldots,2N-1\) it tends to zero for fixed \(m_2\), uniformly over
translations, by telescoping and \eqref{eq:A19}. In each coarse square retaining only
the heaviest fine square loses at most this conditional entropy in total. Indeed a
probability vector with maximum \(b\) has entropy at least \(-\log b\ge1-b\). Also
discard points within \(\kappa s_0\) of coarse grid lines. A uniform shift in the unit
square has mean discarded mass at most \(4\kappa\) in each chart, by the two coordinate
strips. Average the two losses together over translations and \(n\), weighting by the
original masses of the rectangles. This gives a common \(n\), arbitrarily large, and
translations for which the loss is bounded by \(4\kappa\sigma(X)+o(1)\). Boundary atoms
cause no issue with half-open cells.

In each retained nonempty piece take one transverse center there. Distinct centers in
one chart are separated by at least \(2\kappa s_0\). The cutoffs above with
\(u=\sqrt2\,2^{-m_2}s_0\) therefore have, for large \(m_2\), disjoint supports separated
by \(c\kappa s_0\) in the unit bundle. This uses the Lipschitz transverse projection on
a neighborhood of the closed box. Different boxes have fixed positive gaps, and
different lifts of the same small closed box are uniformly separated by injectivity with
margin. Thus take
\[
       d=c\kappa s_0,\qquad \delta=C2^{-m_2}s_0,\qquad
       K=2^{m_2/2}/s_0 .
\]
The cutoffs are one on the retained pieces. First make the box losses and \(\kappa\)
small for the given tolerance. Then let \(m_2\to\infty\), taking \(N\) sufficiently
large at each step. This proves \eqref{eq:A18}, with the finite list of longitudinal
functions unchanged.

\subsection{Proof of the transfer and defect-measure bounds}\label{sec:transfer-proof}

Fix \(\sigma,\epsilon\) and take the collections in \eqref{eq:A18}. Pass to a
subsequence of collections for which
\[
      \int b_*\,d\mu\longrightarrow C,\qquad
      \int b_*^2\,d\mu\longrightarrow B,\qquad 1\ge C\ge B\ge\sigma(X)-\epsilon.
\]
For each collection first let \(h\to0\) on the subsequence defining \(\mu,\mu_+\). In
more detail, extract a limit of the positive measures \(\nu_h\) of
\sect{transfer-symmetry} for this collection and then a weak limit \(\nu\) of those
limits as the collections vary. It has mass \(B\). Equations \eqref{eq:A13},
\eqref{eq:A14} and \eqref{eq:A18} give a diagonal choice of \(h\)'s on which
\[
 \|V\|^2\to B,\quad
 \langle V,{\rm Op}_h(a)V\rangle\to\nu(a),\quad
 \langle U_h(L)u_h,V\rangle\to C,\quad \nu(Ya)=0 . \tag{A.20}\label{eq:A20}
\]
For the pairing use \eqref{eq:A12}. One may take a countable smooth dense family first
and then use the bounded norms and kernel estimates. Since the measures on the graphs
are on \(X\) and the norms have the same limit, all of the mass is accounted for.
Integrating the derivative identity gives invariance of \(\nu\) by the expanding
horocycle translations.

To recover the mass of the absolutely continuous part we retain the
pairing with the specified input. For smooth \(0\le f\le1\) on
\(X\),
\[
 |C|\le
  \sqrt{\mu_+(f)\nu(f)}+
  \sqrt{\mu_+(1-f)\nu(1-f)}. \tag{A.21}\label{eq:A21}
\]
Indeed, Cauchy--Schwarz applies to the two localized pairings with symbols \(\sqrt
f,\sqrt{1-f}\), first for values strictly between zero and one and with a common
frequency cutoff equal to one near the shell. The product rule and \eqref{eq:A20}
justify removal of the cutoff since the complement has asymptotically zero norm on both
vectors. Approximate the endpoints. This argument does not identify an unknown cross
measure by its diagonal.

With \(f\circ G^t\) in \eqref{eq:A21}, we average in time. Invariance keeps
the \(\mu_+\) factors fixed, and concavity of the square root allows us to
replace \(\nu\) by any weak
limit of its long geodesic time averages. These are invariant by the geodesic flow by
endpoint cancellation and by the horocycle group since the geodesic flow normalizes it.
Lemma~\ref{lem:horocycle} makes them \(Bm\). To isolate the absolutely continuous part
of \(\mu_+\), take smooth \(f\) tending to one in \(L^1(m)\) and zero in \(L^1\) of its
singular part. Such tests follow from compact approximation of a singular carrier and
open neighborhoods of small \(m\)-measure. Consequently
\[
                   C^2\le B p(\mu_+).
\]
If \(B>0\), \(p(\mu_+)\ge B\). Let \(\epsilon\) decrease to zero and take the supremum
over \(\sigma\). Complex conjugation changes \(U_h(L)\) to \(U_h(-L)\) and reverses the
shell. The entropy of an invertible map and its inverse agree by invariance applied to
the reversed names. This proves both signs of \eqref{eq:A1}.

Since \(\|U_h(L)u_h-u_h\|\le D_h/2\), \eqref{eq:A2} follows. For \eqref{eq:A3}, pass to
a subsequence attaining a finite lower limit \(D\) and extract the forward limit. The
unit sphere path \(U_h(t)u_h,\ 0\le t\le L\) has length \(D_h/2\). Hence
\(\arccos|\langle u_h,U_h(L)u_h\rangle|\le D_h/2\). For instance differentiate the real
scalar product with the initial unit vector, using orthogonality of the velocity to the
current vector in the real Hilbert space to bound its derivative by speed times the
square root of one minus the squared real scalar product. Integrate, or regularize the
endpoints by multiplying the scalar product by \(1-\epsilon\) before differentiating.
Applying the two-cutoff argument of \eqref{eq:A21} to these two states and isolating the
absolutely continuous parts simultaneously bounds the limiting upper absolute inner
product by
\[
 \sqrt{p(\mu)p(\mu_+)}+\sqrt{(1-p(\mu))(1-p(\mu_+))}.
\]
This is the cosine of the difference of the corresponding arcsines of square roots.
The lower bound \eqref{eq:A1} and monotonicity now give \eqref{eq:A3}.

\subsection{An invariant singular high-entropy remainder}\label{sec:transfer-singular}

We give a construction to make the separation test independent of any external
assertions about which invariant measures are realizable. We need a reversal-invariant
probability \(\rho\) singular to \(m\), giving no mass to any closed orbit, with entropy
at least \(1-\epsilon\), which is a weak limit of finite mixtures of
reversal-symmetrized periodic measures.

We work on the oriented surface or its oriented double cover. Write \(G={\rm PSL}_2(\mathbb
R)\), \(o=i\), \(v_*\) the upward vector there, with forward and backward endpoints
\(\infty,0\) on the projective circle. Equip the circle with a smooth angular metric
seen from \(o\). Let \(I_+,I_-\) be disjoint small closed arcs around the two endpoints
with the endpoints in their interiors. A small relatively compact open neighborhood
\(B_0\) of the identity in \(G\) projects injectively to the frame quotient. For
unbounded positive real times \(T_0\) there are \(\gg e^{T_0}\) distinct deck
transformations of the form
\[
                     \gamma=b_1 a_{T_0} b_2^{-1},
                         \qquad b_1,b_2\in B_0 . \tag{A.22}\label{eq:A22}
\]
To see this, the mean of \(m(B_0\cap G^{-t}B_0)\) over \(0\le t\le T'\) tends to
\(m(B_0)^2>0\). Time averages converge in \(L^2\) to the invariant projection, since
they converge to zero on differences of translates by endpoint cancellation, and those
differences span a dense subspace of the orthogonal complement of invariants.
By ergodicity (\sect{transfer-calculus}) the projection is onto the constants.
Thus along unbounded times the intersection has
measure bounded below. For a fixed \(\gamma\) the corresponding \(b_1\)'s have measure
\(O(e^{-T_0})\). If \(b_1^*\) is one choice, both \(g=(b_1^*)^{-1}b_1\) and
\(a_{-T_0}ga_{T_0}\) belong to \(B_0^{-1}B_0\). The lower left entry of \(g\) is
\(O(e^{-T_0})\) in a smooth matrix chart with bounded Haar density. This proves
\eqref{eq:A22}.

For small fixed \(B_0\) and all sufficiently large \(T_0\), the maps \(\gamma\) send
\(I_+\) strictly inside \(I_+\), and \(\gamma^{-1}\) send \(I_-\) strictly inside
\(I_-\). Absolute angular derivatives on the respective arcs are between \(c e^{-T_0}\)
and \(C e^{-T_0}\), for fixed \(0<c<1<C\). Indeed in coordinate \(1/x\) at infinity
\(a_{T_0}\) acts by \(e^{-T_0}\), and in coordinate \(x\) at zero \(a_{-T_0}\) does the
same. The small \(b\)'s have uniformly bounded derivatives and inverses there.

After thinning by a constant factor, the images in \emph{each} family are pairwise
separated by at least \(e^{-T_0}\). For the forward images their centers are within
\(O(e^{-T_0})\) of \(b_1\infty\), and \(\gamma o\) is within bounded distance of the
point at time \(T_0\) on the unit ray from \(o\) to \(b_1\infty\). Indeed \(b_2^{-1}o\)
is boundedly close to \(o\), and rays with the same endpoint from boundedly close
initial points remain boundedly close at equal times, as seen using vertical rays in the
half plane. Rays from \(o\) at angular distance \(O(e^{-T_0})\) are boundedly close at
time \(T_0\) by the polar metric. Thus each conflicting image forces \(\gamma' o\) into
a bounded ball about \(\gamma o\), giving boundedly many conflicts by discrete orbit
packing. Apply the same reasoning to the inverses. Greedily keeping one element and
deleting its conflicts in both families proves the claim.

To obtain a singular measure with entropy close to one, we fix
\(0<\eta<\epsilon\) and retain \(N=\lfloor e^{(1-\eta)T_0}\rfloor\) elements
\(\gamma_1,\ldots,\gamma_N\) for sufficiently large \(T_0\). For a two-sided
sequence \(\omega\) on \(N\) letters take the nested forward images under
\(\gamma_{\omega_0}\cdots\gamma_{\omega_{k-1}}\) of \(I_+\), and the nested backward
images under
\(\gamma_{\omega_{-1}}^{-1}\cdots\gamma_{\omega_{-k}}^{-1}\) of \(I_-\).
Their intersections are single points \(b_+,b_-\) depending continuously on \(\omega\)
by contraction. For left shift \(S_0\), the endpoint pair at \(\omega\) is the image by
\(\gamma_{\omega_0}\) of the pair at \(S_0\omega\). Let \(v(\omega)\) be the frame on
the geodesic from \(b_-\) to \(b_+\) at the closest point to \(o\). These frames stay in
a compact neighborhood of \(v_*\), by continuity for disjoint small arcs. There is a
continuous positive time \(r(\omega)\) with
\[
       G^{r(\omega)}v(\omega)=\gamma_{\omega_0}v(S_0\omega),
                       \qquad |r(\omega)-T_0|\le C_0. \tag{A.23}\label{eq:A23}
\]
The absolute distance estimate follows by the triangle inequality since the two base
points are within bounded distances of \(o,\gamma_{\omega_0}o\). For the sign, the
latter point tends toward the forward arc uniformly by \eqref{eq:A22}. The negative rays
from the compact family of initial frames converge uniformly toward the disjoint
backward arc. This follows, for example, by applying the compact family of frame
isometries to the downward vertical ray in the disk compactification. Hence the large
displacement is positive. Continuity follows from the geodesic parametrization.

Integrate the projected frames \(G^t v(\omega)\) with \(0\le t<r(\omega)\) against
\(dt\) times the independent uniform product probability on the symbols and divide by
the mean of \(r\). Equation \eqref{eq:A23} and shift invariance give an invariant
probability \(\rho_0\). Explicitly the integral of a flow derivative is the difference
of the two equal endpoint integrals. Projection may be all the way to the original
surface even for an orientation cover.

It is singular. The forward endpoint set is covered at level \(k\) by \(N^k\) arcs of
lengths bounded by \(C'(C e^{-T_0})^k\). For large \(T_0\), \(NC e^{-T_0}<1\), so the
set has zero length. A countable union of deck translates still has zero length, which
gives zero Liouville measure in the frame bundle by the angular density in
\sect{transfer-calculus}. Moreover each forward endpoint has product probability zero by
separation of the images. The countable set of lifted closed-orbit endpoints thus gives
no mass, also after weighting by the bounded roof times.

Here is a direct entropy lower bound, avoiding any assumption that the projected coding
is one-to-one. We use a finite partition on the original \(X\) of sufficiently small
diameter. Frames with the same \(k\)-step name lift consistently close up to time
\(k-1\), as in \sect{transfer-patches}. Their forward endpoints, in lifts starting in a
fixed compact set, then differ by at most \(C_{T_0} e^{-k}\). In fact if two initial
lifts are \(x,xg\), the lower left entry of \(g\) is \(O(e^{-k})\) by the positive time
endpoint condition. The projective coordinates \(g\infty,\infty\) differ by that order
near infinity. The same estimate follows in reversed frame charts on a nonorientable
quotient by using the common local orientation of the close lifts. All starting
representatives \(G^t v(\omega)\) lie in a compact set for fixed \(T_0\). Only boundedly
many deck choices are needed to make them close to any one representative there, by
proper discontinuity. If orientation is reversed these boundary actions are still smooth
diffeomorphisms. Thus the forward endpoints coding one name lie in a bounded number of
intervals of length \(O_{T_0}(e^{-k})\).

Two distinct forward words of length \(l\) have image gaps at least
\(e^{-T_0}(c e^{-T_0})^{l-1}\)
by first divergence and the derivative lower bound on the shared prefix. For
\(l=\lfloor k/(T_0-\log c)\rfloor-O_{T_0}(1)\), choosing the subtracted constant
sufficiently large, any one of the short intervals meets at most one such word.
Consequently every name has probability at most \(C'_{T_0}N^{-l}\), allowing also the
bounded time weight. Its partition entropy per step has limiting lower bound
\(\log N/(T_0-\log c)\), which exceeds \(1-\epsilon\) for \(T_0\) sufficiently large.
The argument applies to the reversed measure by exchanging forward and backward, or
using the time reverse of the partition. A common refinement and concavity give the same
bound for \(\rho=(\rho_0+\iota_*\rho_0)/2\).

Finally the independent product probability is the weak limit of uniform choices of
words of length \(k\) repeated periodically on both sides. Each fixed finite consecutive
block is exactly uniform for large \(k\). Continuous functions on the sequence space are
uniformly approximated by functions of such blocks. The roof \(r\) and the integrals of
continuous frame tests over the roof are continuous. The resulting measures therefore
converge and are finite convex combinations of periodic orbit laws by \eqref{eq:A23},
with weights proportional to the total times on the symbolic cycles. Symmetrize to
obtain the promised approximation of \(\rho\).

\subsection{Exact cylinder normalization and real periodic packets}\label{sec:transfer-packets}

The radial mass near a closed geodesic grows logarithmically. Its
coefficient is fixed by the total incoming intensity, even for a real
solution whose signed current vanishes. Put \(x=\sinh r,\ H=1+x^2\) in
\emph{normal} coordinates along a primitive geodesic of length \(\ell\), with base
volume \(ds\,dx\). The cylinder is locally isometric and may be immersed.
We use orthonormal tangential modes of frequencies \(2\pi n/\ell\). For a one-sided curve work
on the period-\(2\ell\) cylinder modulo \((s,x)\mapsto(s+\ell,-x)\), with half the
volume upstairs. Even radial solutions times a cosine of frequency \(2\pi n/\ell\)
descend and their tangential normalization is unchanged with that convention. The exact
radial mode with frequency \(k\) obeys
\[
 hH u'=v,\qquad hH v'=-Q u,\qquad Q=x^2+d_0,\quad d_0=1-h^2 k^2 .
\]
These are the first-order equations for the normal ODE of \sect{transfer-statements}.
Equivalently the gauge \(\sqrt{\cosh r}\,u\) has potential
\((k^2+1/4)\operatorname{sech}^2 r\) and energy \(h^{-2}-1/4\). The crest is a maximum.
In \(y_0=\tanh r\) the gauge solves the associated Legendre equation with degree
\(-1/2+ik\) and order \(i\sqrt{h^{-2}-1/4}\), by substitution.

Suppose \(|d_0|\le C h\), with \(0<a_0<1/2\) fixed. At \(\pm a_0\) we use incoming and outgoing
data \((Q^{1/4}u\ \pm i Q^{-1/4}v_{\rm out})/2\), respectively, with \(v_{\rm out}\) the
appropriately signed \(v\). Outgoing minus incoming squares give the outward signed
current. Put \(I=(Q|u|^2+|v|^2)/\sqrt Q\) in the allowed region. Conservation makes the
total incoming intensity equal to
\[
                    F_0=(I(a_0)+I(-a_0))/4.
\]
For \(0<b_0\le a_0\),
\[
 \int_{-b_0}^{b_0}|u|^2 dx
       = F_0[\log(b_0^2/h)]_++O(F_0). \tag{A.24}\label{eq:A24}
\]
For a fixed shell \(b_0\le |x|\le a_0\) the corresponding expression is
\(F_0(2\log(a_0/b_0)+O_{a_0,b_0,C}(h))\).

To prove the mass formula we reflect each side to \(x>0\), reversing \(v\) on the negative side. Write
\(B_0=\operatorname{Re}(\bar u v)\). Differentiation gives
\[
 hH B_0'=|v|^2-Q|u|^2,\quad
 I'=-hHx Q^{-3/2} B_0',\quad
 |u|^2=I/(2\sqrt Q)-hH B_0'/(2Q).
\]
On \(x\ge X_0=C_1\sqrt h\) with \(C_1\) sufficiently large, \(Q\asymp x^2,\ |B_0|\le
I/2\), and the two coefficients of \(B_0'\) are \(O(h/x^2)\) including their total
variations between \(x\) and \(a_0\), since their derivatives are \(O(h/x^3)\).
Integrating the second identity by parts bounds \(|I(x)-I(a_0)|\) by \(C'h x^{-2}\sup
I\) there. Absorb at \(X_0\) by choosing \(C_1\) large. Thus
\(I(x)=I(a_0)(1+O(h/x^2))\). The third identity integrated by parts gives the side mass
from \(X_0\) to \(b_0\ge X_0\) as \(I(a_0)\log(b_0/X_0)/2+O(I(a_0))\), since \(1/\sqrt
Q-1/x=O(h/x^3)\). This also gives the stated smaller shell error away from zero. On
\([-X_0,X_0]\), in variable \(x/\sqrt h\), the system for \((u,v/\sqrt h)\) has
uniformly bounded coefficients on a bounded interval, with squared initial size
\(O(F_0/\sqrt h)\) at \(X_0\). Integration of the norm differential inequality gives
mass \(O(F_0)\) there. Adding the sides proves \eqref{eq:A24}. In particular at radii
\(\varepsilon,2\varepsilon\) the inner mass divided by incoming intensity at the inner
radius is \(L+O_\varepsilon(1)\), and divided by the shell mass it is
\[
                \frac{L}{2\log(2\cosh\varepsilon)}+O_\varepsilon(1).
\]
The estimates on fixed allowed intervals extend to any fixed outer radius by the same
differentiation. The ratio thus measures the local radial concentration
relative to the shell. It does not determine the fraction of the total
mass carried by the orbit.

We now construct real unit packets converging to
\(m_\gamma=(\delta_{\gamma^+}+\delta_{\gamma^-})/2\) for arbitrary \(h\to0\).
Taking \(k\) to be the lattice frequency nearest \(1/h\) gives precisely the
bounded detuning used above. We normalize the real even solution by \(l F_0=1\)
with \(l=\log(a_0^2/h)\). It
exists by linearity and nonzero end data. Put
\[
 \tau(x)=\min(1,2\log(a_0/|x|)/l)
\]
with value one at zero. Restrict the radial mass to \(|x|\le a_0\). By \eqref{eq:A24}
the pushforward under \(\tau\) of \(1_{|x|\le a_0}|u|^2dx\) tends to uniform probability
on \([0,1]\), since its tail from \(\tau=t\) is \(1-t+O(1/l)\). Multiply by \(g(\tau)\),
for real smooth \(g\) of norm one on \([0,1]\), vanishing near zero and constant near
one, and by the normalized real cosine. Extend this packet by zero outside the indicated
region; the cutoff vanishes on a neighborhood of its boundary. The packet has norm
tending to one, is supported in \(|x|=o(1)\), and its radial residual with
\(G(x)=g(\tau(x))\) is
\[
                  -h^2(HG')'u+\frac{4h}{l x}g'(\tau)v .
\]
On derivative support \(h/x^2\to0\) uniformly, \(|(HG')'|\le C_g/(l x^2)\), and
\(Q/x^2\to1\). In integration against \(|g'(\tau)|^2\), \(|v|^2/x^2\) can be replaced by
\(|u|^2\) up to \(o(1)\). Indeed integrate \(hH B_0'/x^2\) by parts there, using
\(|B_0|\le C F_0\), the \(O(1/(l|x|))\) cutoff derivative, and the bound on \(h/x^2\).
Thus the scaled residual norm tends to \(4\|g'\|_2\).

Summing the packet over the local sheets and extending by zero introduces
cross terms only near intersections. Distinct branches of the same
primitive curve intersect transversely, and there are finitely many crossings. Equal
tangents would violate primitivity, opposite tangents on the same parametrization would
contradict uniqueness and reversal at the midpoint of the intervening arc. Local
injectivity removes the diagonal and transversality gives finiteness by compactness.
Distinct unoriented geodesics also have only finitely many transverse crossings. First
merge repeated copies of each unoriented geodesic, adding their weights in the target
measure. Consider a fixed finite family of packets on pairwise distinct underlying
unoriented primitive geodesics, with widths at most \(b_h\to0\). For these packets the
overlapping images restrict \(s\) on each participating sheet to intervals of total
length \(O(b_h)\) by transversality. Both the packet and its scaled residual have
squared mass \(O(b_h)\) on these overlaps, by their product form and the uniform cosine
bound. Thus their squared norms add up to \(o(1)\) error, also under any fixed linear
combination with the corresponding squared weights. The local isometries commute with
the equation.

Each normalized packet has invariant defect measures supported over its base curve. Any
geodesic distinct from the oriented orbits intersects the curve only at transverse
encounters and spends zero time there. Invariance and integration in time rule out any
mass on nontangent visits. Reality gives equal orientation weights. For a finite family
the limiting measure is the corresponding mixture. For instance the cross tests vanish
by the product rule and Cauchy-Schwarz with smooth cutoffs separating the disjoint
lifted orbits in \(X\).

Approximate \(g_*(t)=\sqrt2\sin(\pi t/2)\) in \(H^1\) by the indicated functions, by
approximating the derivative with smooth interior cutoffs, integrating from zero and
normalizing. A slow diagonal choice gives limiting scaled residual \(4\|g_*'\|=2\pi\).
Using each fixed finite family first, this proves that \emph{any weak limit of finite
convex combinations of \(m_\gamma\)} is realizable by real unit quasimodes with
\(D_h\to2\pi\). In detail take square roots of the mixture coefficients, merge identical
unoriented curves, and for the \(j\)-th mixture choose \(h\) small enough to approximate
its norm, error and first \(j\) tests within \(1/j\) on a countable dense family.
Normalize the resulting vector. No uniform control in the length of the approximating
geodesics is being assumed.

\subsection{Liouville approximation and conclusion of the separation}\label{sec:transfer-approximation}

To complete the mixture it remains to approximate \(m\) by \(m_\gamma\).
On the oriented surface we close a long orbit segment whose averages
are already close to the Liouville averages. For a fixed finite list of continuous tests and tolerance tending to zero,
choose a small frame neighborhood \(B_0\) of the identity as in
\sect{transfer-singular}. Along arbitrarily large times \(T_0\), a positive measure of
initial frames in \(B_0\) return to \(B_0\) by the mean argument for \eqref{eq:A22}. The
\(L^2\) mean ergodic argument there also ensures that outside a set of measure tending
to zero their time averages of the finite list approximate the \(m\)-integrals.
Some returning frame therefore has these approximations. Its lift is \(b_1\) with \(b_1 a_{T_0}=\gamma
b_2\), \(b_i\in B_0\).

Here are details of closing the segment. In coordinates of \(b_1\), the returning
element is \(a_{T_0}b\) with \(b=b_2^{-1}b_1\) within \(O(\zeta)\) of the identity for
neighborhood size \(\zeta\). Its attracting endpoint in coordinate \(1/x\) is \(O(\zeta
e^{-T_0})\), and its repelling endpoint in coordinate \(x\) is \(O(\zeta)\). Indeed it
contracts a fixed small forward interval by \(O(e^{-T_0})\) and sends its central
coordinate to \(O(\zeta e^{-T_0})\). Its inverse has the backward contraction and sends
zero to \(O(\zeta)\). These statements follow from the same coordinate maps as in
\sect{transfer-singular}. A matrix \(D\) sending \(\infty,0\) to these fixed points is
obtained with diagonal entries one and the respective lower left and upper right entries
those two small coordinates, followed by scalar normalization to determinant one. Thus
\(a_{-t} D a_t\) is \(O(\zeta)\)-close to identity for the whole interval \(0\le t\le
T_0\). The axis frame \(b_1 D\) follows the chosen segment within \(O(\zeta)\). Its
period for this element is \(T_0+O(\zeta+e^{-T_0})\), by the trace identity
\(2\cosh(\text{period}/2)=|\operatorname{tr}(a_{T_0}b)|\)
obtained by diagonalizing at the fixed endpoints. The translating direction is forward
by attraction. Hence the averages along the period approximate the chosen finite list by
uniform continuity. A repeated period gives the same law as its primitive orbit. Let the
neighborhood size and tolerances tend to zero and use a countable dense family.
Projection from the oriented cover preserves the approximation, and reversal
symmetrization preserves its limit \(m\).

Together with \sect{transfer-singular}, this gives a periodic approximation
to the whole measure in \eqref{eq:A4}. The real packets of \sect{transfer-packets}
therefore realize it. The entropy estimate follows already from the
\(\rho\) component by concavity on each finite name partition and taking the entropy
rate. The periodic and singular nonperiodic parts have zero \(m\)-absolutely continuous
weight, while \(m\) and \(\rho\) have zero weight on closed orbits. Consequently
\(p(\mu)=p,\ a(\mu)=a\). Equation \eqref{eq:A3} gives the explicit necessary scaled cost
at least \(2(\arcsin\sqrt a-\arcsin\sqrt p)>0\) for these ordinary measures. This proves
Theorem~\ref{thm:transfer3}. The construction in \sect{transfer-packets} also works for
the bidirectional half-orbit half-Liouville mixture by \sect{transfer-approximation}.
Inequality \eqref{eq:A2} of this appendix allows equality of these two weights. In
contrast, \eqref{eq:E1} excludes this mixture at little-\(o\) width.

\subsection{Separation by one fixed smooth test}\label{sec:transfer-observable}

We prove a general version of \eqref{eq:AS}. Let \(\omega\) be a chosen measure
\eqref{eq:A4}, \(0\le D\le\pi\), and \(\eta>0\). There is a single real smooth
reversal-even \(f\) of sup norm at most one with
\[
 \omega(f)\ge a-p-\eta,\qquad
 \limsup_{h\downarrow0}\sup_{\|u\|=1,\ L\|P_hu\|/h\le D}
      \langle u,{\rm Op}_h(f)u\rangle\le\sin(D/2)+\eta. \tag{A.25}\label{eq:A25}
\]
In particular these bounds compare full eigenspaces with quasimodes at a common sequence
of energies if desired. In \sect{transfer-packets} the successive \(h\)'s can be chosen
from inverse square roots of actual eigenvalues.

Let \(\mathcal K_D\) be the set of all limit measures under the upper constraint. It is
compact. For closedness, given converging measures in this set, for the \(j\)-th measure
take a vector from its defining sequence at \(h<1/j\) within \(1/j\) on the first \(j\)
tests of a smooth countable dense family. The extracted measure is their limit by
\sect{transfer-calculus}. For \(\nu\in\mathcal K_D\), \eqref{eq:A3} implies
\[
                    \alpha_\gamma(\nu)-p(\nu)\le\sin(D/2).
\]
Indeed for nonnegative difference let \(x=\arcsin\sqrt{\alpha_\gamma(\nu)},\
y=\arcsin\sqrt{p(\nu)}\). Then \(0\le x-y\le D/2\) and
\(\sin^2x-\sin^2y=\sin(x+y)\sin(x-y)\).

As in \sect{transfer-proof}, a smooth cutoff \(0\le b\le1\) with
\(m(b)>1-\eta/3,\ \omega(b)\le p+\eta/3\) is obtained by removing a compact
part of the singular carrier of \(\omega\). Averaging with its reverse preserves
the two estimates. For the orbit pair we use decreasing smooth reversal-even
cutoffs \(0\le\chi_j\le1\) equal to one on the pair and tending pointwise to its
indicator, constructed from squared distance in small tubular neighborhoods in \(X\). For each
\(\nu\in\mathcal K_D\),
\[
      \nu(\chi_j-b)\downarrow\alpha_\gamma(\nu)-\nu(b)
                    \le \sin(D/2)+\eta/3 .
\]
The open sets where \(\nu(\chi_j-b)<\sin(D/2)+2\eta/3\) increase to cover the compact
set. Thus one \(j\) works for all its members. Fix \(f=\chi_j-b\). We have
\(\omega(f)\ge a-p-\eta/3\). Taking a maximizing subsequence in the other test and
extracting its measure proves \eqref{eq:A25}. The choice of the symbol is existential
and can depend on \(M,\gamma,\omega,D,\eta\). Its scale is fixed before the frequency
limit.

With the parameters of Theorem~\ref{thm:transfer4} take \(\eta=1/400,\ D=1/10\) and use
\(\sin(1/20)\le1/20\). This yields \eqref{eq:AS}. The entropy lower bound is
\((79/100)(24/25)=474/625\). For any threshold closer to one the parameters of
\eqref{eq:A4} may instead be decreased, using \(D=0\) and \(\eta<(a-p)/2\) in
\eqref{eq:A25}.

\paragraph{Hard spectral support.} With \(h^{-2}\in{\rm Spec}(A)\) as just described,
we project \(v_h\) onto \(|P_h|\le512\pi h/L\) and normalize to a real unit vector
\(v'_h\). By the spectral theorem the discarded norm is at most
\((2\pi+o(1))/(512\pi)=1/256+o(1)\). Pass to a limit \(\omega'\) for \(v'_h\). The
probability distance \(\sup_E|\omega'(E)-\omega(E)|\) is at most \(1/256\). Indeed the
absolute inner product of the states is the square root of one minus the squared
discarded norm. For any smooth \(0\le b\le1\), the two-cutoff inequality \eqref{eq:A21}
bounds its limiting upper value by the cosine of the difference of
\(\arcsin\sqrt{\omega'(b)}\) and \(\arcsin\sqrt{\omega(b)}\). The sine of the absolute
difference thus bounds the difference of the two masses from above and is at most
\(1/256\). Regular approximation gives the claim for Borel sets. The bound for signed
\(f\) of sup norm one is \(2/256\) by applying the positive bound to \((1+f)/2\). Thus
the gap in \eqref{eq:AS} decreases by at most \(2/256\), leaving \(407/3200\).

The common measure of \(\omega,\omega'\), formed by taking the minimum of their
densities relative to their sum, is invariant and loses at most \(1/256\) of the first
probability. Hence \(p(\omega')\ge1/100-1/256>0\) by ergodicity of \(m\), and
\(\alpha_\gamma(\omega')\ge1/5-1/256\). On the singular nonperiodic part of \(\omega\)
the common measure has mass at least \(79/100-1/256\). This restriction is invariant
since it is obtained by removing the absolutely continuous and the periodic parts. After
normalization it is bounded by a constant times \(\rho\), so the same exponential upper
bound on name probabilities in \sect{transfer-singular}, with the common refined
partition, gives entropy at least \(24/25\). Concavity now gives
\[
                 h_{\rm KS}(\omega')\ge
                 (79/100-1/256)(24/25)=15093/20000>3/4 .
\]
The hard cutoff preserves reality. The resulting observable inequality separates two
actual spectral spaces at the same eigenvalue centers, as the smaller one \(|P_h|\le
h/(10L)\) lies in the upper constraint of \eqref{eq:AS}.

\section{What the boundary tests leave open}\label{sec:obstructions}

We distinguish two obstructions on a connected surface. In the first we
retain scalar consequences of the incidence calculation. In the second
we keep the actual boundary transform, allow arbitrary locations for the
sets and impose stationary observations on a single vector. Neither
construction gives Laplace eigenfunctions. Section~\ref{sec:return-test}
gives an equivalent condition for quantum unique ergodicity (QUE) in
terms of returns at arbitrarily many logarithmic times.

\subsection{The sharp scalar threshold for constant profiles}\label{sec:scalar-tests}

How far could one push the argument using just the scalar inequalities?
We retain the ordered restrictions \eqref{eq:E12}, \eqref{eq:E14}, even \eqref{eq:E22} with
no losses of branching, the mean and excess tests \eqref{eq:E24}, the physical
comparison \eqref{eq:E25}, and the entire short joint law. Consider the one-point
probability space with
\[
                  x_t=y_t=ct,\qquad H(\mu)=c ,
\]
with a single entropy value \(c\) in the component distribution. The set of
\(c\in[0,1]\) allowed by these tests is \emph{exactly} \([6/11,1]\).

Indeed \(D=2c-1\) and \(A_s=(2c-1)s\). Values below \(1/2\) fail the volume test. If
\(1/2\le c<6/11\), take \(a=c\), giving \(G_a(y,x;1/2)=c/4\). The summed restriction
forces \(c/2\le3(2c-1)\), a contradiction. Conversely
\[
 G_a(y,x;s)=s\left(\tfrac12\min(c,2-2a)
                   -(c-a)+3\min(0,c-a)\right)\le cs/2 .
\]
For \(c\ge6/11\) and \(s\le1/2\),
\(cs/2+s(2c-1)\le2(2c-1)\), so both orders of \eqref{eq:E22} hold. With zero tree losses
this verifies the scalar restrictions including the stronger positive parts. The
exponent gain before replacing \(W(t)\) by its minimum in \sect{profile-incidence} can
also use the worst separation \(t=0\) when \(a\le c\), and \(t=s/2\) when \(a>c\). Its
bound then still does not exceed \(cs/2\). The excess integral per unit time is
\((c-a)_+\), and \(Z=l(1-c)\le lc=A\). On a one-dimensional Hilbert space take the
identity unitary and these constant labels. Then all short multiplier tests, projections
and stationarity hold exactly. This assertion is about the listed \emph{inequalities}.
It makes no assertion of an incidence extremizer or of boundary sets realizing the
constant rate.

For \(0<c<1\) the underlying entropy values occur among classical full-support,
singular, reversal-invariant ergodic measures. Here are details, using the standard
Bowen--Ruelle equilibrium-state theorem for transitive Anosov flows and H\"older
potentials~\cite{BR}. In that theorem an equilibrium probability is the unique invariant
maximizer of entropy plus the integral of the potential, is ergodic and has full
support. The compact geodesic flow here is Anosov by the Jacobi fields, and transitive
by Liouville ergodicity and full support (\sect{transfer-calculus}). Let
\(f\) be smooth, nonpositive and reversal-even, vanishing exactly on a pair of directed periodic orbits.
It can be constructed from squared distance in disjoint tubular neighborhoods and a
constant negative value outside, then averaged with the reverse. Write \(\eta_t\) for
the equilibrium law of \(t f\), \(t\ge0\). Uniqueness gives reversal symmetry since
reversal inverts the flow and preserves entropy.

For clarity, entropy is upper semicontinuous on the invariant probabilities here. A
partition of sufficiently small diameter computes entropy for every invariant
probability. Indeed any one of its \(k\)-names can be covered by a bounded number
\(C_\delta\) of sets of dynamical diameter \(<\delta\) over those \(k\) integer times,
for each fixed \(\delta>0\). Relative to a representative frame the close lifts have
displacement matrices \(g\) near the identity with lower left coordinate \(O(e^{-k})\)
by continuation up to time \(k-1\), as in \sect{transfer-patches}. Divide that
coordinate into intervals of length \(c\delta e^{-k}\), the upper right and one diagonal
coordinate into intervals of length \(c\delta\). Under all conjugations \(a_{-j}ga_j\),
\(0\le j<k\), each resulting box has diameter \(O(c\delta)\) by the matrix entries,
including the other diagonal entry by the determinant equation. This local argument also
works in an oriented lift. Predict another partition using separated compact cores as in
\sect{profile-mass}. Given the first name the extra cost is at most \(\log
C_\delta+k(H_2(\epsilon)+\epsilon\log l)\), with arbitrarily small missed probability
\(\epsilon\) by choosing \(\delta\) small. This proves the assertion about partition
rates. At a prospective limit choose this small partition with null boundaries for that
limit. Its finite block entropies are continuous there, and its rate is their normalized
infimum, proving upper semicontinuity.

Consequently \(t\mapsto\eta_t\) is weakly continuous by compactness and uniqueness, and
\(H(\eta_t)\) is continuous by subtracting \(t\eta_t(f)\) from the maximal value, which
is Lipschitz in \(t\). At zero the entropy is one. Indeed \(m\) gives each sufficiently
small \(k\)-name probability \(O(e^{-k})\) by the frame box estimate and smooth density,
and \sect{profile-mass} gives the upper bound. As \(t\to\infty\) comparison with the
periodic law gives \(0\le-\eta_t(f)\le1/t\). Every limiting measure has entropy zero by
its support, so upper semicontinuity gives \(H(\eta_t)\to0\). This realizes any
\(0<c<1\). At entropy less than one these ergodic laws are singular to \(m\), so they
have \(p=z=0\) for positive \(c<1\). The classical example and the constant scalar law
identify a limitation of tests based on entropy and branching bounds. They do not
identify the quantum boundary distributions of an equilibrium law.

\subsection{The interval obstruction for the boundary kernel}\label{sec:interval-tests}

For profiles on the full unit interval one can omit terminal padding, take the
\emph{endpoint density \(1/3\)} and have limiting stationarity under \emph{every} real
shift, with all packets on a single unit vector per \(h\). We use upper covering
exponents as in \sect{profile-restrictions}, so subpower losses are allowed. They are
useful at phases where one interval exponent is exactly one.

\subsubsection{The interval class}

Let \(Z_0\) be a periodic measurable set in \(\mathbb R\) and use uniform phase \(p\)
over a period. The rate \(c=1-1_{Z_0}\) gives the profiles with derivatives \(c(p+t)\)
forward and \(c(p-t)\) backward on \([0,1]\). Define \(r_\pm(p)\) as the essential
suprema of the respective times of rate zero in this interval, with empty value zero. We
ask whether there exist exponents \(a_\pm\) and intervals of lengths \(h^{a_\pm+o(1)}\)
in separated compact coordinate arcs that obey the upper covers of these histories on
all scales and permit nonvanishing restricted norm. For each phase the criterion for
such a choice is
\[
                            r_+(p)+r_-(p)\le1. \tag{B.1}\label{eq:B1}
\]
In fact \(a_\pm\ge r_\pm\) is necessary. Otherwise a scale interval \([s,t]\) strictly
beyond \(a_\pm\) with a positive length of zero rates would impose a cost less than
\(t-s\) on a full window of length \(h^s\) inside the interval. It is also sufficient
for the covers, since the exponent required geometrically is at most
\((t-\max(s,a_\pm))_+\). For prescribed exponents one must additionally have
\(a_++a_-\le1\). Indeed, the kernel is \(O(h^{-1/2})\) on separated arcs
by \eqref{eq:E6}, so the Hilbert--Schmidt norm of the restriction is
\(O(h^{(a_++a_--1)/2+o(1)})\). Thus
\eqref{eq:B1} asserts existence, not sufficiency for every pair of lengths. When
\eqref{eq:B1} holds one can take \(a_+=\lambda\), \(a_-=1-\lambda\) with
\(r_+\le\lambda\le1-r_-\). The construction below realizes this choice up to subpower
changes of length, with simultaneous norm concentration.

Condition \eqref{eq:B1} for almost every phase is equivalent to no two density points of
\(Z_0\) at distance in \((1,2)\). Two such points permit a positive-length set of
intervening phases within distance strictly below one of both, and at each phase the two
suprema sum to more than one. Conversely a strict failure yields such density points on
either side. Thus \(Z_0\) has length at most one in each interval of length three.
Indeed project a compact subset \(K\) of its density points in such an interval to the
circle of circumference three. Its difference set lies in \([-1,1]\) modulo three
whereas
\(|K-K|\ge\min(3,2|K|)\).
For the latter inequality divide the circle into \(q\) equal cells for increasing primes
\(q\). The index set meeting \(K\) has size at least \(q|K|/3\). Cauchy--Davenport
bounds its difference set below by the smaller of \(q\) and twice that size minus one.
The corresponding cells lie in a shrinking neighborhood of the compact difference set.
Pass to the limit. Inner regularity and long-interval averaging give the density bound
\(1/3\).

For completeness, for nonempty subsets \(A,B\) of the prime field of sizes \(m,n\), if
\(m+n>q\) every translate of \(B\) meets \(A\). Otherwise, if \(A-B\) lies in a set
\(C\) of size \(m+n-2\), the polynomial \(\prod_{c\in C}(X-Y-c)\) vanishes on \(A\times
B\). Its coefficient of \(X^{m-1}Y^{n-1}\) is \((-1)^{n-1}\binom{m+n-2}{m-1}\ne0\). But
reduction by the two monic vanishing polynomials of \(A,B\) preserves this coefficient
since any reduction lowers total degree, and the reduced polynomial is zero by
interpolation in each variable. This proves the finite difference inequality.

Equality is attained by \(Z_0=[0,1]+3\mathbb Z\). The only times of zero rate on opposite
sides with positive measure come from the same interval, establishing \eqref{eq:B1}. The
scalar component distribution with weights \(1/3,2/3\) at \(0,1\) has precisely the mean
cost and all mean excess bounds \eqref{eq:E24}. The comparison measure
\(2m/3+(\delta_{\gamma^+}+\delta_{\gamma^-})/6\) has these component entropies,
satisfies \(p\ge z\), and has positive periodic mass.

\subsubsection{One vector and a continuous stationary limit}

In projective coordinates write \(\Phi(b,a)=-2\log|b-a|\), taking \(\kappa=1\). After
removing the separate phases in \eqref{eq:E7}, the kernel in Lebesgue half-densities
between the arcs is, up to a unit scalar,
\[
        (2\pi h)^{-1/2}\sqrt{\tanh(\pi/h)}\,
        |\Phi_{ba}(b,a)|^{1/2}e^{i\Phi(b,a)/h}.
\]
This follows from \eqref{eq:E6} by the change of density \(2/(1+a^2)\) and its output
analogue, with \(|\Phi_{ba}|=2/|b-a|^2\). The separate phases are implemented by unitary
multiplications, extended arbitrarily with modulus one off these arcs.

For \(n\ge 8\) we sample \(n\) equally spaced phases over the period, assigning to each
centers \(a_0,b_0\) in the two arcs, distinct on both sides. To keep both packets
localized even at the extreme exponents, we clip a choice of
\(\lambda\in[r_+,1-r_-]\) to \([2/n,1-2/n]\), writing \(\lambda_n\) for the result.
The corresponding input packet is
\[
 h^{-\lambda_n/2}\psi((a-a_0)/h^{\lambda_n})
        e^{-i\Phi(b_0,a)/h},
 \qquad \psi\in C^\infty_c((-1,1)),\quad\|\psi\|_2=1 .
\]
Label input and output intervals of radii \(h^{\lambda_n-1/n}\) and
\(h^{1-\lambda_n-1/n}\) by the corresponding profiles. Each exponent is at least the
required \(r_\pm-3/n\). On the complements use rate one everywhere.

For each fixed \(n\) the image has norm tending to one inside its assigned interval. Set
\(b=b_0+h^{1-\lambda_n}z\), use the corresponding unitary dilation and remove the phase
from the value at \(a_0\). On bounded \(z\)-sets the image converges up to a unit scalar
to
\[
     (2\pi)^{-1/2}|\Phi_{ba}(b_0,a_0)|^{1/2}
          \int e^{i\Phi_{ba}(b_0,a_0)zu}\psi(u)\,du.
\]
Indeed the mixed Taylor error is \(O(h^{\lambda_n}+h^{1-\lambda_n})\) by integrating the
mixed derivative. The limit on the line has norm one by Plancherel. Unitarity of the
original operator and then expansion of the bounded \(z\)-sets prove concentration.

We can thus choose \(h=h_n\) small enough for disjoint intervals on each side,
individual output errors in norm below \(n^{-3}\), and \(\log n/\log(1/h_n)\to0\). The normalized equal
sum of the packets has disjoint input supports. On each summand any bounded input
profile multiplier acts as its prescribed scalar. The same holds up to \(O(n^{-3})\) for
each output multiplier of norm at most one conjugated by the \emph{same} unitary.
Telescoping gives the limiting joint rule on the sum for any fixed word of such
multipliers, with total norm error \(O(\sqrt n\, n^{-3})\) times the word length. The
upper covers for classes defined by upper increments follow by finite union with loss at
most \(O(n)h_n^{-3/n}\) in counts at any pair of scales. If the all-one label is
accepted, all specified upper bounds are geometric. The phase-to-profile map is
continuous in uniform norm by translation continuity in \(L^1\). The phase sums thus
approach the uniform continuous law for continuous tests. It is stationary under all
time shifts and gives the required reversal of the preceding increments, even for
strings longer than those in \eqref{eq:E10}.

This construction realizes the limiting kernel and covering tests including
\eqref{eq:E14} and \eqref{eq:E25}. The new losses are subpower in the covering
statements, with no loss in the limiting norm. The construction places intervals freely.
On a fixed quotient a boundary endpoint must realize the entire itinerary of its actual
ray. The placement and the gluing of the waves across lifts are missing. The example
gives no eigenstate and no upper bound of \(1/3\) on the actual zero-entropy mass.

\subsection{A return criterion for quantum unique ergodicity}\label{sec:return-test}

The interval construction does not test returns on the quotient. To
recover a criterion on the surface itself we keep the projection onto
the original eigenspace and allow arbitrarily many return times. For an
eigenvalue \(\Lambda=h^{-2}\) let \(P_\Lambda\) be the projection onto its entire
eigenspace. Fix a real smooth symbol \(f\), compactly extended off the shell, with
\(m(f)=0\), and a self-adjoint quantization \(A_h\) of \(f\). Write
\(U_h(s)=\exp(-isP_h/(2h))\). For any fixed \(\beta>0\) set
\[
 B_h=\frac1{\beta L}\int_0^{\beta L} U_h(-s) A_h U_h(s)\,ds,\qquad
 R_{h,k}=P_\Lambda B_h\,\frac{U_h(kL)+U_h(-kL)}2\,B_h P_\Lambda .
\]
With the largest eigenvalue taken on the input eigenspace, full non-Hecke QUE is
equivalent to the following condition for each such \(f\), for one fixed \(\beta>0\),
\[
         \limsup_{\substack{k\to\infty\\k\in\mathbb N}}\;
         \limsup_{\substack{\Lambda\to\infty\\\Lambda\in{\rm Spec}(A)}}\;
                  \lambda_{\max}(R_{h,k})\le0 . \tag{B.2}\label{eq:B2}
\]

If QUE holds, \(\|B_h P_\Lambda\|\to0\). To see this split the integral into blocks of a
fixed duration \(T\). On an eigenvector the norm of a block average is independent of
the block start by unitarity. The remainder after taking full blocks costs \(O(T/L)\).
By fixed-time Egorov and the product rule, the limsup of the squared norms of the
\(T\)-averages over unit eigenvectors is at most
\(\int |T^{-1}\int_0^T f\circ G^s\,ds|^2\,dm\).
This follows uniformly by taking a maximizing sequence and applying QUE. The latter
quantity tends to zero by mean ergodicity. This proves \eqref{eq:B2} uniformly in \(k\).

Conversely, a non-Liouville limit supplies a fixed \(f\), unit eigenvectors \(u_h\) and
\(\delta>0\) with \(|\langle u_h,B_hu_h\rangle|=|\langle u_h,A_hu_h\rangle|\ge\delta\)
on a subsequence. Put \(v_h=B_hu_h\). For arbitrary integers \(K,N\ge1\), all the
vectors \(U_h(jKL)v_h\) have this same projection onto \(u_h\). Consequently
\[
 N^2\delta^2
 \le \left\|\sum_{j=0}^{N-1}U_h(jKL)v_h\right\|^2
 =N\|v_h\|^2+2\sum_{j=1}^{N-1}(N-j)\langle u_h,R_{h,jK}u_h\rangle.
\]
Under \eqref{eq:B2} fix \(K\) so large that every inner limsup at \(k\ge K\) is less
than \(\delta^2/2\). Taking the limit superior first for each finite \(N\) and
then letting \(N\) increase gives a contradiction. In fact failure of QUE forces the outer limsup in
\eqref{eq:B2} to be at least \(\delta^2\).

This criterion retains the central spectral block. Deleting it would invalidate the
projection argument. The transfer bound of Appendix~\ref{sec:transfer-app} uses the zero
entropy of the transferred submeasure; it gives no such vanishing for a general
positive-entropy singular component. A bound at only one separation, even with both
signs of the propagator, does not establish \eqref{eq:B2}. We obtain no estimate of
\eqref{eq:B2} at arbitrarily large integer multiples.

\section*{Scope of the finite checks}
\addcontentsline{toc}{section}{Scope of the finite checks}
The accompanying Python program tests the constants at rational
parameters, the row and column counts on finite examples, and selected
interpolation and filtering inequalities. It also checks the balance
of the time weights and the span kernels on rational grids. For piecewise linear paths
it computes translated integrals and exceptional sets in two ways.
It compares the recursion in~\eqref{eq:survival} with a direct
enumeration of short products of rational orthogonal matrices and
a rank-two projection. Further tests cover the straightening map and
its Jacobian, rotated rectangles, the two incidence inductions,
level crossings, the constants in \eqref{eq:E1}--\eqref{eq:E2} and
the separation examples. The general projection estimate, quantum
transport, the limiting identity~\eqref{eq:sampling} and the entropy
bounds are proved analytically.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}